\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,longtable,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Rank-four Iwahori Kudla--Rapoport intersections}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Rank-four Kudla--Rapoport intersections at Iwahori level: Fourier reduction and two initial values},
  pdfkeywords={Arithmetic Siegel--Weil formula, Kudla--Rapoport cycles, parahoric level, representation density, formal schemes, Fourier kernels}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\NN}{\mathcal N}
\newcommand{\VV}{\mathbb V}
\newcommand{\XX}{\mathfrak X}

\newcommand{\EE}{\mathcal E}
\newcommand{\BB}{\mathcal B}
\newcommand{\WW}{\mathscr W}
\newcommand{\II}{\mathcal I}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\eps}{\varepsilon}
\newcommand{\tensor}{\mathbin{\otimes}^{\mathbf L}}

\allowdisplaybreaks[2]
\begin{document}
\title{Rank-four Kudla--Rapoport intersections at Iwahori level: Fourier reduction and two initial values}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{December 2026}
\maketitle
\begin{abstract}
We study the conjecture of Cho--He--Lee--Zhang for the complete odd Iwahori chain over the unramified quadratic extension of $\Q_p$, $p>2$. For a fixed nondegenerate tail, we use the same finite flag count on the geometric and analytic sides to cancel the horizontal contribution pointwise. Under explicit geometric hypotheses and known maximal-parahoric results, the Fourier transform of the error vanishes at norm valuations at most $-2$. We show that this bound reduces the identity in every even rank to finitely many representatives for which the discriminant module of $pB$ is killed by $p^2$. In rank four, given three basic comparisons, finite Hermitian line sums reduce the identity at all determinant defects to two defect-one matrices. We evaluate the first by a partial curve calculation and the second by gluing the Koszul classes of a surface and two rational trees. Both values are $2$ under the stated hypotheses. The resulting rank-four arithmetic identity is conditional on the geometric comparisons specified in the introduction.
\end{abstract}


\begingroup
\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.9em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}
\subsection{The local problem and the two initial values}
Cho--He--Lee--Zhang \cite[Conjecture 4.3]{CHLZ} predict an identity between derived intersections on a unitary Rapoport--Zink space with Iwahori level and corrected derivatives of weighted representation densities. We study their complete odd chain. In rank four this chain retains types $1$ and $3$ simultaneously. We ask how many intersection numbers determine the identity once the basic comparisons and a Fourier support bound are available. We show that two explicit defect-one comparisons suffice.

The horizontal and vertical decomposition in the hyperspecial case goes back to Li--Zhang \cite{LZ}. Cho--He--Zhang \cite[Theorem 1.6 and (1.7)]{CHZmax} establish special cases at maximal parahoric level, including the single type $2$ in rank four, and give a Fourier formula for special curves. Luo \cite[Theorem 3.4.11]{Luo} treats arbitrary mixed cycles at a fixed maximal parahoric level. On the chain $(1,3)$ the short vectors impose incidence conditions on a common flag. Our first step expresses these conditions as a linear combination of single-type conditions with coefficients that also count the geometric refinements. This is the link between the maximal-parahoric results and our finite Fourier argument.

We use the weighted densities, splitting formulas and dualities of \cite{CHLZ} throughout. Their Theorem~4.2 supplies the corrected analytic duality. Their Theorem~5.2 concerns rank two with weight $(0,0)$. For the residual rank-two problem with weight $(-1,1)$ we give the comparison of normalizations with Luo in Corollary~\ref{cor:laddertwo}.

Let $F/F_0$ be unramified quadratic, with uniformizer $\pi$ and residue cardinality $q$ for $F_0$. In the principal results $F_0=\Q_p$, $\pi=p$, $q=p>2$. Set $R=\OO_{\breve F}$, $k=R/(\pi)$, and denote the fixed complementary-signature canonical source by $\EE$. The special-homomorphism space $\VV$ has Hermitian form $h$; it is not the nearby Hermitian space defining the parahoric level. We write $N=2n$ for the actual rank and $\mathbf h=(1,3,\ldots,N-1)$ for the complete odd chain. The weight is
\[
 \alpha=(-N+1,-N+3,\ldots,-1,1,\ldots,N-3,N-1).
\]
For an ordered basis $v=(v_1,\ldots,v_N)$ of $\VV$, write $B=(h(v_i,v_j))$ and $D=\pi B$. Let $D_a(v)$ denote $\mathcal Z_{-a}(v)$ for $a<0$ and $\mathcal Y_a(v)$ for $a\ge0$. In the case $a=0$ they agree. The geometric quantity is
\[
 I_N(B)=\chi\left(\bigotimes_{i=1}^N{}^{\mathbf L}\OO_{D_{\alpha_i}(v_i)}\right).
\]
We also write $\II_\alpha^{[\mathbf h]}(B)$ for this intersection with the chain indicated. For the weighted density polynomial $W_\beta(B;X)$ of \cite{CHLZ}, the parameter is $X=q^{-2r}$ for stabilization index $r$. The normalization of their conjecture is
\begin{equation}\label{eq:KR}
\begin{gathered}
 I_N(B)=\mathcal A_N(B),\qquad
 \mathcal A_N(B)=-C_N\partial_X\mathscr W_\alpha(B;1),\\
 C_{2n}=\frac{q^{6n^2-n}}{(q+1)^2(q^2-1)^{n-1}}.
\end{gathered}
\end{equation}
The rational combination $\mathscr W_\alpha$ is specified in Subsection~\ref{sec:iwahori}; $C_N=W_\alpha(A_{2n,1};1)^{-1}$. The admissible region is given by $\val B_{ij}\ge0$ for $i+j\le N+1$ and $\val B_{ij}\ge-1$ otherwise, with $\val(0)=+\infty$. The determinant defect is $d=(\val\det B+N-2)/2$. It is nonnegative in the admissible even determinant class. All elementary exponents below refer to $h$ unless we explicitly pass to $D=\pi B$.

The main problem in this article is $N=4$, $\alpha=(-3,-1,1,3)$. Write $\mathscr E(B)=I_4(B)-\mathcal A_4(B)$ and put
\[
 B_{\rm pr}=\begin{pmatrix}0&0&1&0\\0&p&0&0\\1&0&0&0\\0&0&0&p^{-1}\end{pmatrix},
 \qquad B_* = \begin{pmatrix}0&I_2\\ I_2&0\end{pmatrix}.
\]
Both matrices have determinant defect one. In contrast to isolated zero-dimensional examples, their intersection theory involves positive-dimensional supports. We use the virtual curve associated with the partial Koszul product rather than the fundamental cycle of the ordinary partial scheme. We separate the finite reduction from the geometric applications of that reduction. In particular, the arithmetic conclusion below is conditional in the precise sense specified here and in Subsection~\ref{sec:future}.

\subsection{Geometric hypotheses}
We use the standard strict, unramified, full height-zero PEL models of \cite{CHLZ}, with compatible polarizations and framings at every retained type. The following conditions specify the scope of the geometric applications in this article.
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=*]
\item \label{hyp:pel} We use the full compatible models of \cite[Definitions 3.1--3.6, Proposition 3.7]{CHLZ} and their unit splitting and duality. The relative polarized quotient descriptions, including the specified height-zero framings, are used on all nilpotent test bases. We require regularity, flatness and relative dimension $N-1$ for each chain used. For two retained types see \cite[Section 3.4]{LRZp}. For longer chains these properties are part of the present hypothesis. See also \cite{Goertz} for flatness and Theorem~\ref{thm:actualFullChainTangent} for the complete signed chain. For the natural conormal comparison we require that the obstruction on the first infinitesimal neighborhood of each special Cartier divisor be the section of the homomorphism line from the constant source Hodge line to the distinguished target Lie quotient, functorially under the signed-chain isogenies. Thus the induced map between conormals of nested divisors is the dual of the corresponding Lie map, as in Lemma~\ref{lem:conormal} and Theorem~\ref{thm:crossrestriction}.
\item \label{hyp:partial} For each fine or single-type partial support used in the flag inversion, the ordinary partial scheme is proper and $p$-adic with finite reduced generic fiber. The partial Cartier equations are a regular sequence on the generic fiber, and the symmetric algebra of the equation bundle maps isomorphically to the associated graded ideal algebra after inverting $p$, degree by degree. These are direct hypotheses in the Fourier theorem. The verification in Theorem~\ref{thm:actualPartialProper} uses Proposition~\ref{prop:partialTypeOne} and the finite flat cover of Theorem~\ref{thm:type2finite}. Theorem~\ref{thm:verticalVirtualCurve} is an algebraic deduction from these hypotheses. For the generic flag count the refinement functor must identify the actual geometric generic fibers with the finite etale polarized subgroup flags of Proposition~\ref{prop:generalSlopeGeneric}, with the same framings and no additional components.
\item \label{hyp:basic} For the rank-four application the following model-specific geometric comparisons are retained:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item On the minimal determinant stratum, the height-one source isogenies have the lattice and filtration descriptions used in the proof of Theorem~\ref{thm:extreme}, on the residue field, split dual numbers and $R/(p^2)$. In particular the common lift scheme has zero relative tangent space at its unique geometric point, and has no lift to $R/(p^2)$.
\item For a unimodular ladder, the actual unit-only common scheme is the smaller compatible chain under the integral polarized projector, with the other lift ideals restricting to the Schur-complement lift ideals, as described in Theorem~\ref{thm:ladder}. This is a statement of closed functors, before taking derived products.
\item The type-two forgetful map inserting type zero is finite locally free of degree $p+1$; the algebraic special fibers of the relevant regular charts are reduced. At a vertical height-one prime where the polarization Lie scalar vanishes, the branch with vanishing quotient Lie scalar is unique and has residue degree one. At a vertical height-one localization with positive relaxed length and zero strict length, a full balanced source $p$-torsion image on the geometric residue fiber extends as a closed immersion over the relaxed thickening and gives its unique principal quotient; a simple residue image forces the degree-one branch. The natural conormal maps of (G1) identify restricted difference equations along the branches. See Theorem~\ref{thm:type2finite}, Lemma~\ref{lem:type2branch} and Theorem~\ref{thm:type2cycle} for the arguments. These are local incidence and multiplicity comparisons, not assumptions of the desired arithmetic interpolation identity.
\end{enumerate}
\item \label{hyp:primitive} For the primitive initial value, we retain the following comparisons on the ordinary partial supports $C^{\rm part}$ and $S$ defined in Section~\ref{sec:primitiveCrossSolved}:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The covariant lattices in \eqref{eq:pairCurveLattices} give the full geometric special-fiber locus of $C^{\rm part}$ and the indicated quotient family. Its relative tangent space has dimension at most one everywhere; the polarization obstruction excludes $R/(p^2)$-lifts except at $c=0$. With (G1)--(G2) these are the inputs to the completed local-ring calculation of Proposition~\ref{prop:mixedHyperbolicCurve}. The generic degree-one statement follows separately from Lemma~\ref{lem:primitiveGenericDegree}.
\item The rank-four forgetful map $S\to C^{\rm part}$ is given by the relative polarized subgroup incidence described before Theorem~\ref{thm:crossPartialFlagCurve}. Over the finite-$c$ open the subgroup cut out by the image of $pf$ gives a section with zero relative tangent space. At infinity the central and leaf parameterizations in \eqref{eq:crossCentralLines}--\eqref{eq:crossLeafLines} identify the reduced component schemes, and the fixed-crystal deformation tests on the special fiber give at most one tangent parameter away from the junctions, with the necessary equations $tr=0$ at the main-central attachment and $sr=0$ at the central-leaf attachments modulo the cube of the maximal ideal (in the local parameters of that theorem). These equations and the component lower bounds are the inputs to the ordinary-node lemma; reducedness and complete intersection are then deductions.
\item The quotient Lie lines on the central and leaf components are, respectively, the Frobenius pullback of the tautological line and the quotient of a constant two-space by its tautological line, in the actual subgroup parameters. On the main curve and horizontal section the unit hyperbolic splitting has the fixed rank-one principal complement. These are the bundle and framing comparisons used in Lemma~\ref{lem:crossLieDegrees} and Theorem~\ref{thm:primitiveCrossAllDefects}.
\end{enumerate}
\end{enumerate}
We retain (G1)--(G4) as hypotheses for the arithmetic application. Section~\ref{sec:future} separates these inputs from the finite deductions and the external theorems. In particular, the comparison of the two initial values does not enter the proof of the finite reduction.

\subsection{Main results}

\begin{theorem}[Fourier reduction]\label{thm:introFourier}
Assume \textup{(G1)}--\textup{(G2)}, in the scope of Theorem~\ref{thm:deepFourierVanishing}, and the known maximal-parahoric arithmetic and curve-modularity theorems of \cite{Luo,CHZmax}. For every even $N$, $F_0=\Q_p$ and $p>2$, fix a nondegenerate ordered tail $(v_2,\ldots,v_N)$. The error as a function of the missing vector extends to a Schwartz--Bruhat function $\widetilde E$ on $\VV$ with $\widehat{\widetilde E}(y)=0$ for $\val h(y,y)\le-2$.
\end{theorem}
\begin{proof}
See Theorem~\ref{thm:deepFourierVanishing} for the transform formula and its proof.
\end{proof}

\begin{theorem}[Bounded exponents in even rank]\label{thm:introBounded}
Fix an even rank and $F_0=\Q_p$, $p>2$. Assume weighted invariance, common vanishing outside the admissible region and the Schwartz--Bruhat extension and Fourier bound of Theorem~\ref{thm:introFourier} for each nondegenerate tail. Then \eqref{eq:KR} for all admissible matrices of the required determinant class is equivalent to its restriction to matrices whose elementary exponents for $h$ lie in $\{-1,0,1\}$. Equivalently, the discriminant module of $pB$ is killed by $p^2$. There are only finitely many Iwahori orbits to test.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:extremalWeightedDeletion} gives the required change of tail. Apply Lemma~\ref{lem:normPeriodCompression} twice as in Theorem~\ref{thm:boundedFullExponentBase}.
\end{proof}

\begin{theorem}[Reduction to two rank-four initial values]\label{thm:introRankFour}
Let $F_0=\Q_p$ and $p>2$. Suppose Gram invariance, weighted flag invariance, the common support inequalities, balanced duality and the Fourier-support conclusion of Theorem~\ref{thm:introFourier} hold in rank four. Suppose also that the minimal determinant, single-pivot and tight-ladder identities of Theorem~\ref{thm:allextreme}, Theorem~\ref{thm:rank4single} and Corollary~\ref{cor:laddertwo} hold in their stated scopes. Then the complete odd Iwahori identity in rank four, for all nonsingular ordered Gram matrices of the required determinant class, is equivalent to
\[
 \mathscr E(B_{\rm pr})=\mathscr E(B_*)=0.
\]
\end{theorem}
\begin{proof}
This is the finite Fourier induction of Theorem~\ref{thm:rankFourShortTwoScalars}, together with the common vanishing region.
\end{proof}

\begin{corollary}[Conditional all-defect rank-four comparison]\label{cor:introRankFour}
Let $F_0=\Q_p$ and $p>2$. In the geometric setting \textup{(G1)}--\textup{(G4)}, and with the external single-type arithmetic and modularity theorems in their stated scopes, we have
\[
 I_4(B_{\rm pr})=\mathcal A_4(B_{\rm pr})=I_4(B_*)=\mathcal A_4(B_*)=2.
\]
Consequently $I_4(B)=\mathcal A_4(B)$ for every nonsingular ordered Gram matrix of the required determinant class, without a bound on the determinant defect.
\end{corollary}
\begin{proof}
The primitive value is Theorem~\ref{thm:primitiveCrossAllDefects} at $d=1$, and the unit-cross value is Theorem~\ref{thm:actualUnitCrossInitialValue}. Apply Theorem~\ref{thm:introRankFour}, as in Corollary~\ref{cor:rankFourShortProofChain}.
\end{proof}

\subsection{Method and scope}
The key step in the Fourier argument is a finite subspace inversion which simultaneously counts the weighted modular residue maps and the generic flag fibers of the actual partial intersections. It cancels the horizontal lengths pointwise, before any limiting defect recurrence. The residual geometric function is the degree of the missing divisor on a rational proper curve cycle pushed to a maximal-parahoric space. Its Fourier transform is governed by the known special-curve modularity theorem of \cite{CHZmax}. The remaining analytic center terms have square source rank, hence admit finite lattice-indicator decompositions. This proves a norm bound strong enough for determinant induction, without assuming full Fourier support in the norm layers $-1$ and $0$.

The geometric input to the two initial values is different. For $B_{\rm pr}$ the three fixed divisors give a partial curve with one horizontal section and vertical rational components. Their distinguished Lie degrees give $0-p+(p+1)=1$; the horizontal length at defect one is $1$. For $B_*$ we compute an actual scheme using two canonical source isogenies over arbitrary characteristic-$p$ test bases. Its central surface is $\mathbb P^1\times\mathbb P^1$, with two attached nodal rational trees. Supported Koszul gluing and an integral virtual tangent calculation give $4+4-6=2$. The latter computation does not require the general Fourier result or a general formal-to-ordinary Fulton comparison.

The reduction can be read independently of the geometric calculations. Section~\ref{sec:effectiveDeletion} uses the Fourier bound and weighted invariance. Section~\ref{sec:rankFourMain} adds balanced duality and the three arithmetic cases from Section~\ref{sec:basicCases}. The two initial values enter only when we apply the resulting equivalence. The unrestricted higher-rank conjecture remains open.

\smallskip\noindent\textit{Organization.} Sections~\ref{sec:foundations}--\ref{sec:basicCases} establish the geometric and density tools and the basic arithmetic cases. Sections~\ref{sec:fourier}--\ref{sec:effectiveDeletion} give horizontal cancellation, the Fourier-support bound and the bounded-exponent reduction. Sections~\ref{sec:primitiveCrossSolved} and \ref{sec:unitCrossMain} compute the two initial values; Section~\ref{sec:rankFourMain} completes the rank-four induction. Appendix~\ref{sec:arithmeticChecks} records exact arithmetic checks of the two density evaluations.

\section{Geometric foundations and weighted invariance}\label{sec:foundations}
\subsection{Supported Koszul classes and normal cones}\label{sec:transfer}
Let $R$ be a complete discrete valuation ring with residue field $k$. We use the formal algebraic dimension, i.e., the dimension of the Noetherian coordinate rings, not the dimension of the underlying reduced space. We restrict to quasi-compact neighborhoods of proper supports. For a closed ordinary subscheme $Z$ of a regular locally Noetherian formal scheme $\XX$, supported coherent devissage identifies the class of a perfect complex supported on $Z$ with its alternating homology class in $G_0(Z)$; the homology sheaves, if necessary, are devissed along powers of the ideal of $Z$.

\begin{remark}[Scope of formal-scheme multiplicativity]
In \cite[Appendix B, (B.3)]{WZ}, the author proves the scheme statement on multiplicativity of the codimension filtration by reference to Gillet--Soul\'e and explicitly describes its formal analogue as expected, with an alternative argument for the particular application. We do not assume that formal multiplicativity. The following normal-cone proof suffices for the top-degree Cartier intersection and is independent of the general question. It is important here that the final common support is an ordinary scheme; intermediate Cartier supports need not be ordinary schemes.
\end{remark}

\begin{theorem}[Top Koszul class on an ordinary vertical support]\label{thm:cone}
Let $\XX$ be a locally Noetherian formal $R$-scheme with affine coordinate rings of dimension at most $N$. Let $D_1,\ldots,D_N$ be effective Cartier divisors and assume their scheme-theoretic intersection $Z$ is an ordinary scheme, proper over $R$, and annihilated by a power of $\pi$. Put
\[
 K=\bigotimes_{i=1}^N{}^{\!\mathbf L}\OO_{D_i},\qquad
 E_D=\bigoplus_{i=1}^N\OO_{\XX}(-D_i),\qquad I=I_Z.
\]
Then, in $G_0(Z)_\Q$, the alternating homology class $\kappa_Z(K)$ belongs to the subgroup $F_0G_0(Z)_\Q$ generated by zero-dimensional sheaves. More precisely, if
\[
 C=\operatorname{Spec}_Z\bigoplus_{a\geq0} I^a/I^{a+1},\qquad
 V=\operatorname{Spec}_Z\operatorname{Sym}(E_D|_Z),
\]
then the natural surjection of graded algebras embeds $C$ as a closed cone in $V$, and
\begin{equation}\label{eq:coneK}
 \kappa_Z(K)=0_V^![\OO_C]\quad\text{in }G_0(Z).
\end{equation}
The zero-section Gysin map in this equality is the ordinary algebraic $G$-theory map. No general multiplicativity of filtrations on formal schemes is required.
\end{theorem}
\begin{proof}
The morphism $E_D\to\OO_{\XX}$ is the direct sum of the Cartier inclusions, with image $I$. Its Koszul complex represents $K$ and its homology is annihilated by $I$. We may complete along $I$ for this calculation: completion is flat on Noetherian affine charts, fixes all $I$-annihilated homology, and does not change the cone. Both $V$ and $C$ are ordinary schemes of finite type over $Z$. Locally their cone algebra is $\operatorname{gr}_I A$ for a Noetherian affine coordinate ring $A$ of $\XX$. The standard dimension bound for the associated graded ring of an ideal gives $\dim C\leq N$ (it follows from the extended Rees algebra, or the local dimension theorem for associated graded rings).

Here is the $G$-theory specialization argument, with the shifts made explicit. In cohomological degree $-j$ give the Koszul complex the decreasing filtration
\[
 F^aK^{-j}=I^{\max(a-j,0)}\bigwedge^j E_D.
\]
The differential preserves it, since contraction by the section increases the $I$-adic order by one. The associated graded complex, summed over $a$, is the graded Koszul complex of the degree-one generators of $\operatorname{gr}_I\OO_{\XX}$, with coefficients in that algebra. It is precisely the pushforward to $Z$ of the Koszul complex cutting out the zero section of $V$, restricted to $C$. Its homology is finitely generated over the graded cone algebra and annihilated by the positive-degree ideal, and hence is coherent over $Z$ and is nonzero in only finitely many internal degrees. The filtered complex is complete and bounded below in filtration degree. The spectral sequence of the filtration converges to the associated graded of its homology: indeed beyond the finitely many nonzero graded-homology degrees the filtered tails are acyclic, by successive lifting of boundaries in the complete filtration (or the inverse-limit exact sequence for the acyclic finite quotients of a tail). This is checked locally on the completed affine charts, and the filtration and all identifications glue. The induced filtration on homology is finite. Taking alternating classes on the pages of this finite-range spectral sequence, and then using additivity for the finite filtration on homology, proves \eqref{eq:coneK}. Equivalently this is specialization of Koszul homology to the normal cone. The zero-section Koszul resolution on $V$ computes the indicated refined Gysin map, including when the cone is singular.

We now use only algebraic Riemann--Roch. By devissage along the uniformizer, $[\OO_C]$ is a sum of pushforwards of coherent classes on $C_k$ of support dimension at most $N$. Zero-section Gysin commutes with these closed pushforwards, since the zero-section resolution is the bundle Koszul complex. Thus it suffices to work over $k$, on the vector bundle $V_k\to Z_k$ of rank $N$. By Riemann--Roch for regular embeddings (\cite[Theorem 18.3 and Corollary 18.3.2]{Fulton}),
\[
 \tau_{Z_k}(0_{V_k}^!\eta)=\operatorname{td}(-V_k)\cap 0_{V_k}^!\tau_{V_k}(\eta).
\]
For any of the classes $\eta$ just obtained, the homological Riemann--Roch class has components in dimensions at most $N$. The ordinary zero-section Chow Gysin lowers dimension by $N$. Consequently the right side has only a zero-dimensional component; the positive-codimension Todd terms have no effect. The rational Riemann--Roch map identifies the dimension filtration of coherent $G$-theory with the dimension filtration of Chow groups. In particular $0_{V_k}^!\eta\in F_0G_0(Z_k)_\Q$. Pushing forward along $Z_k\hookrightarrow Z$ proves the assertion. This argument allows arbitrary nilpotent structure, singularities, and excess dimension of the ordinary common scheme.
\end{proof}

\subsection{Proper support and compatible lattice chains}\label{sec:pel}
Let $F/F_0$ be an unramified quadratic extension of nonarchimedean local fields of odd residue characteristic, with common uniformizer $\pi$ and residue cardinality $q$ for $F_0$. We use signature $(1,N-1)$ and the unitary Rapoport--Zink spaces $\NN_N^{[\mathbf h]}$ of \cite[Section 3]{CHLZ}. The special-homomorphism Hermitian space is denoted by $\VV$; it must be distinguished from the nearby Hermitian space used for Tate-module levels. The types in a lattice chain have a fixed parity. An allowed weight $\alpha$ prescribes a $\mathcal Z$- or $\mathcal Y$-divisor at a retained type for each of $N$ special homomorphisms. We use the definitions and Cartier property of \cite[Definitions 3.6, 3.10 and Proposition 3.7]{CHLZ}.

\begin{proposition}[Gram invariance]\label{prop:gram}
Suppose $\boldsymbol x=(x_1,\ldots,x_N)$ and $\boldsymbol y=(y_1,\ldots,y_N)$ have the same nonsingular Gram matrix in $\VV$. For every allowed chain and weight the derived intersection complexes are identified by a self-isomorphism of the moduli space, and their Euler characteristics agree whenever defined.
\end{proposition}
\begin{proof}
The tuples are bases of $\VV$, so the map $x_i\mapsto y_i$ defines an isometry $g\in U(\VV)$. The standard rational framing-isocrystal description realizes $g$ as a polarization-preserving self-quasi-isogeny of one framing object. Transport it along the framing quasi-isogenies to obtain self-quasi-isogenies $g_h$ at all levels; these commute with the framing chain and preserve the polarizations. Postcomposition $\rho_h\mapsto g_h\rho_h$ therefore defines an automorphism $\Phi_g$ of the moduli problem (with the inverse given by $g^{-1}$). In the height-zero convention the action preserves height, since the isometry has multiplier one and determinant of valuation zero. The defining lift condition for $\mathcal Z_h(x)$ is unchanged when $x$ is replaced by $gx$ and $\rho$ by $g\rho$. The same is true for $\mathcal Y_h(x)$, because the action preserves the polarizations. Thus $\Phi_g$ identifies each of the corresponding Cartier divisors, including their scheme structure. Pullback identifies the derived tensor products and therefore their Euler characteristics.
\end{proof}
\begin{remark}
This supplies the nonsingular-basis Gram invariance used in \cite[Remark 4.1]{CHLZ}, by standard equivariance of the Rapoport--Zink moduli problem. It does not assert invariance for arbitrary degenerate tuples, where the Gram matrix need not determine their relations.
\end{remark}

\subsubsection{Proper forgetful maps and their precise degrees}
Let $\mathbf h\subseteq\mathbf h'$ be compatible nonempty chains. Use the full height-zero moduli problems of \cite[Definitions 3.1--3.6]{CHLZ}, with the framing maps fixed compatibly once for all types, and the usual height-zero quasi-isogeny convention. Let $P^{[\mathbf h]}$ be the stabilizer of the corresponding nearby Tate-module lattice chain, and use the same Haar measure at every level. We verify the properties of the forgetful map, rather than assume its degree. We use the regularity, flatness and relative dimension $N-1$ of the unramified signature-$(1,N-1)$ PEL models from the local-model theory cited in \cite[Definition 3.2]{CHLZ}; cf. \cite[Section 3.4]{LRZp} and \cite{Goertz}.

\begin{lemma}[Projective parameter spaces for inserting one type]\label{lem:insert}
The forgetful map $f$ inserting a single type is projective over its target formal scheme. In characteristic zero the geometric choices of the inserted type $c$ are exactly the following finite sets:
\begin{enumerate}
\item If $c<a=\min\mathbf h$, totally isotropic $(a-c)/2$-spaces in the nondegenerate residual Hermitian space of dimension $a$.
\item If $a<c<b$ are consecutive retained types, $(b-c)/2$-spaces in the $(b-a)/2$-dimensional kernel space of the retained isogeny from $b$ to $a$.
\item If $c>b=\max\mathbf h$, the dual of the first case, with residual dimension $N-b$ and isotropic dimension $(c-b)/2$.
\end{enumerate}
The virtual rank of $Rf_*\OO$ is the cardinality of the indicated set, on every formal component of the target.
\end{lemma}
\begin{proof}
We give the moduli and algebraization arguments in detail. Write $X_j$ for the groups at the retained types. A lifted chain isogeny $\gamma_{ba}:X_b\to X_a$ respects the polarizations, by rigidity of homomorphisms of $p$-divisible groups, and has kernel of order $q^{b-a}$. Its kernel is contained in $\ker\lambda_b\subset X_b[\pi]$. These assertions hold also for composites, because $\lambda_b=\gamma_{ba}^{\vee}\lambda_a\gamma_{ba}$. They are the usual relative-group conventions of \cite[Section 3.4]{LRZp}.

In the middle case choose a finite locally free $\OO_F$-stable subgroup $H\subset\ker\gamma_{ba}$ of order $q^{b-c}$. Factor through $X_c=X_b/H$ and define $\lambda_c$ as the pullback of $\lambda_a$ by the remaining factor. In the lower-end case choose a finite locally free $\OO_F$-stable subgroup $H\subset\ker\lambda_a$ of order $q^{a-c}$ isotropic for the kernel pairing. The usual dual-isogeny descent of polarizations along isotropic subgroups gives $X_c=X_a/H$ with descended polarization. Explicitly, for the quotient $u:X_j\to X_c$, the equality $u^\vee\lambda_c u=\lambda_j$ is equivalent to $H$ being isotropic in the kernel of $\lambda_j$: the first descent follows from $H\subset\ker\lambda_j$, and descent through the dual isogeny is exactly the vanishing of the kernel pairing on $H$. The kernel of the descended polarization is $H^\perp/H$. This also describes the middle case, where isotropy is automatic because the entire retained isogeny factors the polarization. In both cases the type of $\lambda_c$ is $c$ by taking degrees, and its kernel is killed by $\pi$; equivalently $u\lambda_j' u^\vee$ is its complementary polarization, since composition with $\lambda_c$ equals $[\pi]$. The upper-end case follows by the duality of \cite[Definition 3.3]{CHLZ}.

The missing framing is forced by the quotient map and the chosen framing isogeny: if $\alpha_{jc}:\mathbb X_j\to\mathbb X_c$ is the corresponding framing map, put $\rho_c=\alpha_{jc}\rho_j u^{-1}$ in the rational category on the special fiber. Its height is zero, since the framing map and $u$ have the same degree; it preserves the descended polarization. Compatibility with the other framing maps follows from the factorization. Conversely a refined chain gives precisely this kernel $H$. Thus no extra component or multiplicity factor from framing choices occurs.

For clarity, take an affine formal chart $\operatorname{Spf}A$ on the target with ideal of definition $J$. The finite kernel Hopf algebra algebraizes as a finite locally free Hopf algebra over the $J$-adically complete ring $A$, by finite-projective module completion and its compatibility with tensor products. Subgroups of given order are represented by a closed subscheme of a Grassmannian of locally free quotients of the Hopf algebra: stability under multiplication, counit, antipode, coproduct, $\OO_F$ and the required isotropy are closed conditions. Call the resulting projective $A$-scheme $S_A$. Over its formal completion the quotient group exists by the finite-flat subgroup quotient theorem. Strictness and the Kottwitz determinant condition on the Lie algebra of the quotient are closed conditions, and the other chain conditions are already imposed. The functor above therefore identifies the actual forgetful formal scheme over $\operatorname{Spf} A$ with a closed formal subscheme of $\widehat S_A$. By Grothendieck existence for projective schemes over a complete Noetherian ring, it is the completion of a closed subscheme $Y_A\subset S_A$, projective over $A$. This proves projectivity without replacing the generally non-$\pi$-adic base by a $\pi$-adic formal scheme. The same projective kernel construction appears for a particular correspondence in \cite[Proposition 16.3.1]{LRZp}.

We check that the Lie conditions do not delete any characteristic-zero choices or change their scheme multiplicities. It is enough to check after completing $A$ at closed points of its defining fiber: such completions are faithfully flat over the corresponding local rings, and each formal component contains such a point. The resulting ring $A_0$ is a regular complete local domain, flat over $R$, with residue field $k$ (over our algebraically closed residue field). The scheme $S_{A_0}[1/\pi]$ is finite etale: over characteristic zero the finite groups are etale, and the subgroup functor is the finite locally constant set of subspaces of the kernel, with its pairing where appropriate. For the first case the kernel of the polarization on Tate modules is $L_a^\sharp/L_a$, of dimension $a$ over $\F_{q^2}$; the alternating kernel pairing with its $\OO_F$-action is the residual Hermitian form, with the same isotropy condition on $\OO_F$-subspaces. In the middle case the retained kernel is a fixed $(b-a)/2$-space. This proves the asserted descriptions on $S_{A_0}[1/\pi]$.

Every nonempty open of $\operatorname{Spec}A_0[1/\pi]$ contains a point furnished by a continuous map $A_0\to R'$ for the ring of integers of a finite extension of $\operatorname{Frac}R$. Here is an elementary verification. Given $g\ne0$, complete $\pi g$ to a system of parameters and take a minimal prime of the ideal generated by the other parameters that does not contain $\pi g$. Such a prime exists by the height theorem. The quotient is a one-dimensional complete local domain, in which $\pi$ is a parameter, with residue field $k$. It is finite over $R$, by lifting generators modulo $\pi$ and completeness, and its normalization supplies $R'$. The image avoids $g$. Because a finite etale map is open, every nonempty open of $S_{A_0}[1/\pi]$ contains a point lying over one of these DVR points, after a finite extension if necessary.

A characteristic-zero subgroup at such a point extends uniquely by scheme-theoretic closure in the finite flat kernel over $R'$. The closure is finite flat over the DVR, is a subgroup, and preserves the isotropy condition by flatness. The quotient has the same signature and strict action as the original group: on the Lie algebras of the lifted formal groups over $R'$, the isogeny is an isomorphism after inverting $\pi$ (it admits an inverse up to a power of $\pi$), and the free Lie modules over $R'$ force the polynomial and strictness identities integrally. Its framing is the one constructed above. Thus the point is actually in $Y_{A_0}[1/\pi]$. Density and the reducedness of $S_{A_0}[1/\pi]$ now imply equality of these two schemes, not just equality of numbers of geometric points. No general comparison theorem for rigid coherent cohomology is needed: formal GAGA for the projective $Y_A\to\operatorname{Spec} A$ identifies its coherent direct images with those of its formal completion. After completion at the chosen closed point and inverting $\pi$, these direct images are precisely those of the finite etale scheme just described. They have rank equal to its degree, with higher direct images zero. Faithful flatness gives the asserted virtual rank on the original formal components. Regularity makes the bounded coherent direct-image complex perfect. This completes the rank verification.
\end{proof}

\subsubsection{Proper ordinary support for nonsingular tuples}
\begin{lemma}\label{lem:properfull}
For a nonsingular tuple of $N$ special homomorphisms, the common special-cycle scheme at any of the full compatible levels is proper over $R$ and is an ordinary scheme killed by a power of $\pi$.
\end{lemma}
\begin{proof}
Fix one retained type $a$. For any special homomorphism that lifts at a retained type $h$ as a $\mathcal Z$-homomorphism, its multiple by $\pi$ lifts at $a$: compose with chain maps in the forward direction and with $\pi$ times their rational inverses in the reverse direction. The reverse maps are isogenies because the kernels are killed by $\pi$. For a $\mathcal Y$-homomorphism first use the complementary polarization to make $\pi$ times it an ordinary lift, then transport to $a$. Thus on the common scheme all $N$ vectors $w_i=\pi^2 v_i$ lift to $X_a$. Their Gram matrix $G$ is nonsingular. If it is not integral the locus is empty. Otherwise the source $A_s=\overline{\mathcal E}^{\,N}$ is the fixed canonical lifting, and the $N$ maps give an isogeny $u:A_s\to X_a$ at every point of this lift locus (a basis of the rational special-homomorphism space is an isomorphism in the rational isogeny category). Rigidity identifies $u^\vee\lambda_a u$ with the fixed integral nonsingular quasi-polarization on $A_s$ defined by $G$. In particular the degree of $u$ is fixed by its framing and its kernel is contained in the kernel of that fixed isogeny, a finite flat group scheme over $R$. Fiberwise isogeny of fixed height is an isogeny of the relative divisible groups.

The same finite-kernel Grassmannian construction as in Lemma~\ref{lem:insert} now represents this bounded lift locus over the single base $\operatorname{Spf}R$. The kernel must be isotropic for the fixed source polarization pairing, and the condition that the descended polarization be killed by $\pi$ is $\pi H^\perp\subset H$. These are closed conditions, as are the rank, strictness and determinant requirements. The framing is forced by $u$ and the fixed rational isogeny on the special fiber, and the fixed kernel degree ensures its height. Thus the locus is projective over $\operatorname{Spf}R$ and algebraizes over $R$. Its generic fiber is empty: any closed generic point would extend to the ring of integers of a finite extension by projectivity; the corresponding isogeny of lifted formal groups would identify after inverting $\pi$ the Lie representations of signatures $(0,N)$ and $(1,N-1)$, which is impossible. It follows that its algebraization is killed by a power of $\pi$, by Noetherianity. In particular it is a proper ordinary scheme. All retained-chain refinements over it are projective by Lemma~\ref{lem:insert}, and the original special-cycle common scheme is a closed subfunctor of that projective base change. A formal scheme adic and of finite type over an ordinary scheme killed by a power of $\pi$ is an ordinary scheme. This proves the assertion for the original common scheme. All coherent cohomology lengths used in the intersection number are consequently finite, since the Koszul homology is annihilated by the common ideal and the support is proper.
\end{proof}

\subsection{Weighted flag invariance of the geometric intersection}\label{sec:flag}
We establish a geometric counterpart to the invariance of weighted densities under the Iwahori group. The argument is integral at the level of coherent Grothendieck groups, does not require transverse intersections, and is distinct from the Gram invariance in Proposition~\ref{prop:gram}. The unrestricted $\mathrm{GL}_N(\OO_F)$ invariance for pure hyperspecial intersections does not extend to arbitrary mixtures of $\mathcal Z$ and $\mathcal Y$ factors; see \cite[Section 1.2 and Remark 6.2.3]{Luo} and \cite{Howard}. We use the first-order obstruction method of Howard, but only need the class of the derived intersection, not a global isomorphism of complexes.

\subsubsection{Two Cartier divisors with common components}
\begin{lemma}[Common Cartier factor]\label{lem:gcd}
Let $X$ be regular and locally Noetherian (a scheme, or a formal scheme in the regular affine-ring sense). Let $D,E$ be effective Cartier divisors with ideals $I_D,I_E$. Their maximal common Cartier factor $G$ is defined by $I_G=(I_D+I_E)^{**}$. Then
\begin{align*}
 H^0(\OO_D\tensor\OO_E)&=\OO_{D\cap E},\\
 H^{-1}(\OO_D\tensor\OO_E)&\simeq\OO_G(G-D-E),
\end{align*}
and all other cohomology sheaves vanish. In particular, if $D\cap E=D'\cap E$ scheme-theoretically and $\OO(-D)|_G\simeq\OO(-D')|_G$, then the two derived products have equal classes in the coherent $G$-group with support in $D\cap E$.
\end{lemma}
\begin{proof}
Locally on regular Noetherian affine rings, rank-one reflexive ideals are invertible since the local rings are factorial. Thus the double dual of the sum glues to the ideal of $G$. This description also shows that $G$ depends only on the scheme-theoretic intersection. A two-term Cartier resolution gives the canonical identification
\[
 \operatorname{Tor}_1^{\OO_X}(\OO_D,\OO_E)=(I_D\cap I_E)/(I_DI_E).
\]
The local unique-factorization identity $I_D\cap I_E=I_DI_EI_G^{-1}$ glues, and the quotient is $(I_DI_EI_G^{-1})\otimes\OO_G$. The asserted cohomology and equality of alternating classes follow. An empty $G$ gives zero Tor. The same ideal operations are operations on coherent modules on regular formal affine rings and commute with restriction, so no algebraization of the divisors is required.
\end{proof}

\subsubsection{Conormal identification for a fixed special-cycle type}
For an allowed signed type $a$, write $D_a(v)=\mathcal Z_{-a}(v)$ if $a<0$ and $D_a(v)=\mathcal Y_a(v)$ if $a\ge0$. At type zero the two definitions agree because the polarization is principal. We use the strict $\OO_{F_0}$-module setting of \cite[Section 3]{CHLZ}, with $F_0/\mathbb Q_p$ unramified and $p>2$.
\begin{lemma}[Type-wise conormal line]\label{lem:conormal}
There is an invertible sheaf $\omega_a$ on $\NN_N^{[\mathbf h]}$, depending only on the signed type $a$, such that for every nonzero $v$ with nonempty divisor $D_a(v)$,
\begin{equation}\label{eq:conormal}
 I_{D_a(v)}/I_{D_a(v)}^2\simeq\omega_a|_{D_a(v)}.
\end{equation}
\end{lemma}
\begin{proof}
For negative type, the lifting problem is a special homomorphism from the fixed canonical one-dimensional formal module to the universal group of type $-a$. For nonnegative type, use instead the corresponding polarized dual group, with the conjugated action as in \cite[Definitions 3.3 and 3.6]{CHLZ}. Both target groups have the required signature $(1,N-1)$. In the unramified strict-module setting the idempotents of the two relative embeddings split the Hodge and Lie bundles. The only possibly nonzero obstruction to lifting the special homomorphism lies in the homomorphism line from the source Hodge line to the rank-one target Lie eigenspace with the same action; call this line $\omega_a^{-1}$. The source has complementary signature, so all other components of this obstruction vanish. This construction uses the chosen target group, not $v$ or a principal target polarization.

Let $D=D_a(v)$ and $D^{(1)}$ have ideal $I_D^2$. On $D$ the special homomorphism exists uniquely. Relative Grothendieck--Messing deformation theory extends its crystalline realization to the square-zero thickening $D\subset D^{(1)}$ and gives an obstruction section of $\omega_a^{-1}|_{D^{(1)}}$. Its zero locus is exactly $D$ as a closed formal subscheme of $D^{(1)}$: a lift over any test object exists precisely when this section vanishes. This is the first-order construction in \cite[Proposition 4.1 and Definition 4.2]{Howard}; in the unramified case the relevant line is the eigenspace itself. It works here for the chosen target at each retained type, including the dual target, since the deformation criterion concerns homomorphisms of strict modules and does not require the polarization to be principal. One can apply the criterion on the nilpotent test bases of the formal moduli problem and pass to compatible thickenings.

The section is equivalently a surjection $\omega_a|_D\to I_D/I_D^2$. By the Cartier property \cite[Proposition 3.7]{CHLZ}, both are line bundles, so this surjection is an isomorphism. This proves \eqref{eq:conormal}. No assertion that $I_D$ is globally the restriction of a fixed line bundle on the ambient space is needed.
\end{proof}

\subsubsection{The weighted change-of-basis theorem}
For $\alpha_1\le\cdots\le\alpha_N$ of common parity, set
\[
 \Gamma_\alpha=\{g\in\mathrm{GL}_N(\OO_F):g_{ij}\in\pi\OO_F\text{ if }\alpha_i>\alpha_j\}.
\]
This is the inverse image of the upper block parabolic preserving the consecutive equal-weight blocks modulo $\pi$. In particular, it is the Iwahori when all weights are distinct. For an ordered basis $v=(v_1,\ldots,v_N)$ of $\VV$, write $v g$ for the basis transformed on the right, and use $B(vg)=g^*B(v)g$ (here $g^*$ denotes conjugate transpose).
\begin{theorem}[Weighted flag invariance]\label{thm:flag}
For any allowed chain and weight, and any basis $v$ and $g\in\Gamma_\alpha$, the common intersections of $D_{\alpha_i}(v_i)$ and $D_{\alpha_i}((vg)_i)$ are identical as closed formal subschemes. The derived products have equal alternating coherent classes with this support. In particular, when their Euler characteristics are defined,
\begin{equation}\label{eq:flag}
 \II_\alpha^{[\mathbf h]}(g^*Bg)=\II_\alpha^{[\mathbf h]}(B).
\end{equation}
\end{theorem}
\begin{proof}
For a test object $S$, write $M_a(S)$ for the subgroup of $\VV$ satisfying the lift condition for type $a$. The framing identifications make the lifting conditions compatible with composition of the universal chain isogenies. The $\mathcal Z$-conditions are lifts to the corresponding groups; the $\mathcal Y$-conditions are lifts to the corresponding dual groups after applying the polarization. Thus the chain and its polarized dual give
\[
 \pi M_{h_m}\subseteq M_{-h_m}\subseteq\cdots\subseteq M_{-h_1}
 \subseteq M_{h_1}\subseteq\cdots\subseteq M_{h_m}.
\]
For the first inclusion use $\lambda'\lambda=\pi$ on the maximal type. For the middle inclusion use the polarization at the minimal type. The other inclusions follow from the chain maps and their duals. All these inclusions hold functorially, not only at geometric points.

The group $\Gamma_\alpha$ is generated by unit diagonal matrices, permutations within equal-weight blocks, and elementary column additions $v_j\mapsto v_j+c v_i$ where $c\in\OO_F$ if $\alpha_i\le\alpha_j$ and $c\in\pi\OO_F$ otherwise. This follows by block elimination modulo $\pi$, followed by elimination of a matrix congruent to the identity modulo $\pi$. The first two generators preserve the derived product immediately. For an elementary addition put $E=D_{\alpha_i}(v_i)$, $D=D_{\alpha_j}(v_j)$ and $D'=D_{\alpha_j}(v_j+cv_i)$. The displayed inclusions give $D\cap E=D'\cap E$ by the moduli functor, with inverse addition $-c$. The two intersections have the same common Cartier factor $G$. By Lemma~\ref{lem:conormal}, $\OO(-D)|_G$ and $\OO(-D')|_G$ are both isomorphic to $\omega_{\alpha_j}|_G$. Lemma~\ref{lem:gcd} gives the equality of the two supported derived classes. Multiplication by the remaining Cartier resolutions respects this equality (equivalently use the alternating Tor action of their perfect complexes on supported coherent classes). Therefore the final supported classes agree. Take their Euler characteristics to obtain \eqref{eq:flag}.
\end{proof}
\begin{remark}
The proof is for nonzero basis vectors and the Cartier cycles of \cite{CHLZ}. It yields equality of supported classes, not a canonical global quasi-isomorphism of the full derived complexes. In particular, it avoids the stronger homotopy-gluing assertion in the pure-cycle theorem of Howard. A formulation including zero vectors would require additional conventions. For rank two with $\alpha=(0,2)$, the matrices $\operatorname{diag}(\pi^{-1},1)$ and $\operatorname{diag}(1,\pi^{-1})$ are related by an unweighted permutation; the first intersection is empty (the type-zero norm is not integral), while the second has intersection number $1$ by \cite[Propositions 5.4 and 5.8]{CHLZ}. Thus one cannot replace the flag group by all of $\mathrm{GL}_N(\OO_F)$ uniformly for mixed weights.
\end{remark}

\subsubsection{Orbit reduction and a common vanishing region}
\begin{corollary}[Reduction to monomial representatives]\label{cor:orbits}
For a fixed allowed weight it suffices to compare the intersection and density expressions on Hermitian matrices of the form
\[
 B=P_\sigma\operatorname{diag}(\pi^{e_1},\ldots,\pi^{e_N}),\quad
 \sigma^2=1,\quad e_i=e_{\sigma(i)}.
\]
For the complete Iwahori weight, the number of permutation shapes is
\[
 a_N=\sum_{k=0}^{\lfloor N/2\rfloor}\frac{N!}{2^k k!(N-2k)!}.
\]
In rank four these are one diagonal shape, six single-transposition shapes, and three double-transposition shapes.
\end{corollary}
\begin{proof}
Use the Iwahori subgroup $\Gamma_N\subseteq\Gamma_\alpha$ and the Hermitian orbit representatives of Hironaka \cite{HironakaIwahori}, in the convention recalled in \cite[Definition 2.5]{CHLZ}. If the action is written $gB g^*$ instead of $g^*Bg$, the opposite Iwahori is converted to the upper Iwahori by reversing coordinates, which preserves the set of monomial matrices. The analytic invariance follows by change of variables in the defining weighted density integral: the column lattices are nested with $\pi$ times the largest contained in the smallest, and the appended self-dual lattice is the same in every column. Thus the column operations in $\Gamma_N$ preserve the integrand's characteristic function and have unit determinant. The count is the number of involutions on $N$ letters.
\end{proof}

\begin{proposition}[Common vanishing region for the complete Iwahori conjecture]\label{prop:vanish}
Let $N=2n$ and $\alpha=(-N+1,-N+3,\ldots,-1,1,\ldots,N-1)$. If the nonsingular Hermitian matrix $B$ fails the inequalities
\begin{equation}\label{eq:admissible}
 \val B_{ij}\ge0\quad(i+j\le N+1),\qquad
 \val B_{ij}\ge-1\quad(i+j>N+1),
\end{equation}
where $\val(0)=+\infty$, then both the geometric intersection and the corrected derivative in \eqref{eq:KR} vanish.
\end{proposition}
\begin{proof}
At any point of the simultaneous lift locus, two $\mathcal Z$ vectors have integral pairing by composing to a common level and taking the polarization pairing of actual homomorphisms. A $\mathcal Z_h$ vector and a $\mathcal Y_k$ vector have integral pairing when $h\ge k$: compose the former to type $k$ and pair it with the polarized lift of the latter. In all cases the pairing multiplied by $\pi$ is integral. Indeed, each vector lifts in the dual condition at the maximal retained type by the chain inclusions, and the dual polarization pairing of those lifts equals $\pi$ times the original Hermitian pairing. For the complete weight the condition $\alpha_i+\alpha_j\le0$ is equivalent to $i+j\le N+1$ and involves either two negative weights or the just-described mixed pair. Failure of \eqref{eq:admissible} makes the common support empty.

On the analytic side the lattices $\Lambda_{a,N}$ are nested and dual under $a\mapsto-a$ (with $\pi\Lambda_{\max}\subseteq\Lambda_{\min}$). Thus all pairings of vectors in the weighted column domains have valuation at least $-1$, and at least zero when the sum of the two weights is nonpositive; the stabilized self-dual factors have integral pairing. Every $\beta\in\BB_\alpha$ is sorted and antisymmetric, so $\beta_i+\beta_j\le0$ whenever $i+j\le N+1$. If \eqref{eq:admissible} fails, the weighted densities for every $\beta\in\BB_\alpha$ vanish for every stabilization index: the prescribed Gram matrix is outside the closed congruence support. Their interpolations and derivatives vanish identically. This proves the assertion.
\end{proof}

\medskip

\subsection{Cross-type restriction of special divisors}\label{sec:crossdiff}
We use the natural obstruction conormals to compare nested signed lift conditions along a path in the periodic chain.

\subsubsection{A scheme-theoretic restriction of a cross-type difference}
Write the periodically ordered signed vertices as $a_0,\ldots,a_{m-1}$, with the target groups $G_i$ (including the polarized dual targets with the conjugated action). In the framing identifications, the consecutive arrows $\gamma_i:G_i\to G_{i+1}$ preserve the vector, except for the last arrow which changes $v$ to $\pi v$. Their cyclic composition is multiplication by $\pi$. The same convention applies at a self-dual vertex, which is counted only once. Let $\mathscr L_i$ denote the distinguished rank-one Lie quotient, and $\lambda_i:\mathscr L_i\to\mathscr L_{i+1}$ the induced map. Constant source Hodge factors in the obstruction line are suppressed. For a forward path $P$ of length at most one period, write $\lambda_P$ for the composite on these lines, $j$ for its final vertex, and $e=0$ or $1$ for the number of crossings of the period boundary. Thus the lift inclusions give
\[
 D=D_{a_i}(v)\subset E=D_{a_j}(\pi^e v),\qquad \Delta_P(v)=E-D.
\]
Here and below an empty effective Cartier divisor is allowed. We restrict to nonzero vectors and Cartier cycles. A local equation of $E$ is a local equation of $D$ multiplied by an equation of $\Delta_P(v)$.

\begin{theorem}[Cross-type restriction and derived restriction]\label{thm:crossrestriction}
On $D$ the restriction of the section defining $\Delta_P(v)$ is identified, via the natural obstruction conormal isomorphisms, with the section $\lambda_P$ of $\mathscr L_i^{-1}\otimes\mathscr L_j$. In particular
\begin{equation}\label{eq:crossscheme}
 D\cap\Delta_P(v)=D\cap V(\lambda_P)
\end{equation}
as closed formal subschemes, not only on geometric points. More precisely, if $i_D:D\hookrightarrow X$ is the inclusion, the derived tensor product $\OO_D\tensor\OO_{\Delta_P(v)}$ is represented on $D$ by the two-term complex
\begin{equation}\label{eq:crossderived}
 [\,\mathscr L_i\otimes\mathscr L_j^{-1}|_D
       \xrightarrow{\lambda_P} \OO_D\,]
\end{equation}
in degrees $-1,0$, followed by $i_{D*}$. The statement includes the case in which the section vanishes identically on a component of $D$.
\end{theorem}
\begin{proof}
The inclusions of the divisor ideals induce a map
\[
 I_E\otimes\OO_D\longrightarrow I_D/I_D^2.
\]
Since both ideals are invertible, the source is the restriction of $I_E/I_E^2$ on $E$ to $D$. Consider the first infinitesimal neighborhood of $D$, with ideal $I_D^2$. The lifted special homomorphism on $D$ at the initial vertex composes to the lifted homomorphism at the final vertex. Its obstruction on this neighborhood is the image of the initial obstruction under the map on the distinguished Lie quotients: this is functoriality of the crystalline realization of a homomorphism and of its map from the source Hodge line to the target Lie quotient. The map is the path map, including the multiplication factor at the period boundary. Dualizing these obstruction sections therefore identifies the displayed conormal map with $\lambda_P^\vee$. This is the natural, rather than just abstract line-bundle, version of Lemma~\ref{lem:conormal}. Equivalently, with local equations $f_E=f_D r$ and chosen local frames of the obstruction lines, $r\bmod f_D$ is a unit times the scalar for $\lambda_P$. Thus $(f_D,r)=(f_D,\lambda_P)$ locally. This proves \eqref{eq:crossscheme}. The same natural identification gives $\OO_X(-\Delta_P(v))|_D\simeq (\mathscr L_i\otimes\mathscr L_j^{-1})|_D$, with its section identified as stated. Restrict the two-term Cartier resolution of $\OO_{\Delta_P(v)}$ to $D$ in the derived sense to obtain \eqref{eq:crossderived}.
\end{proof}
\begin{corollary}[Period and scaling]\label{cor:scalingrestrict}
For any $s\geq1$ put $\Delta=D_a(\pi^s v)-D_a(v)$. Then
\[
 D_a(v)\cap\Delta=V(\pi^s)\cap D_a(v),\qquad
 \OO_{D_a(v)}\tensor\OO_\Delta\simeq
 i_{D*}[\OO_D\xrightarrow{\pi^s}\OO_D].
\]
If $D_a(v)$ is flat over $R$, the last complex is concentrated in degree zero. No flatness of the divisor is asserted in general.
\end{corollary}
\begin{proof}
Compose the arrows around $s$ periods, or use the natural obstruction map for multiplication by $\pi^s$. The composite on the Lie line is multiplication by $\pi^s$. The conormal argument of Theorem~\ref{thm:crossrestriction} applies unchanged to this composition. Flatness over the DVR implies that multiplication by $\pi^s$ is injective.
\end{proof}
\begin{remark}
The restriction theorem does not identify $\Delta_P(v)$ on the whole ambient space with the zero divisor of $\lambda_P$. Away from $D_a(v)$ an additional lift may exist only at the less restrictive vertex, even where a Lie map is invertible. In particular, the theorem cannot be used to discard such loci in a global integral. This distinction is essential for the mixed conjecture.
\end{remark}

\subsection{Finite subgroup descriptions and the anchor}\label{sec:cyclic}
We use the covariant relative Dieudonn\'e convention and the finite-flat quotient and polarization conventions of \cite{CHLZ}.

The following anchor construction describes the ordinary common support by a bounded lift problem and finite subgroup flags. We use the full compatible height-zero conventions of \cite[Definitions 3.1--3.6]{CHLZ}. The base is as in Subsection~\ref{sec:pel}; in particular the residue characteristic is odd. The argument below uses the relative formal $O_{F_0}$-module moduli problem. Write $R=O_{\breve F}$. Retain the complete odd weight $\alpha$ in rank $N=2n$. For a nonsingular Gram matrix $B$ satisfying \eqref{eq:admissible}, set
\[
 D=\pi B,\qquad a=\val\det D=2d+2,
 \qquad d=\tfrac12(\val\det B+N-2).
\]
Let $L$ denote the integral lattice with Gram matrix $D$, and let $t$ be the number of positive elementary divisors of $D$, i.e., $t=\dim_{\F_{q^2}}\operatorname{rad}(D\bmod\pi)$. We have $1\le t\le a$ (the first row of $D$ is zero modulo $\pi$). Let $e_{\max}$ be the largest elementary-divisor exponent of $D$.

\subsubsection{The anchor special cycle and the finite subgroup incidence problem}
Write $P$ for the universal group at the largest original type $N-1$, $G=P^\vee$ for its dual with conjugate action and complementary polarization $\lambda_G$ of type $1$, and $\mathcal E$ for the fixed lift of $\overline{\mathbb E}$. We write $\lambda_P:P\to G$ for the polarization, so that $\lambda_G\lambda_P=[\pi]$ and $\lambda_P\lambda_G=[\pi]$. Use the compatible identifications of the special-homomorphism spaces of \cite[Remark 3.5 and Lemma 3.12]{CHLZ}. If $v_1,\ldots,v_N$ are the original special homomorphisms, put $w_i=\lambda_P v_i$ in the rational framing space for $G$; their Gram matrix for the complementary polarization is $D$. Here and below a notation involving the polarization on the framing object also denotes the corresponding transported quasi-homomorphism over the reduction of a moduli object.

Let $Z(B)$ be the ordinary simultaneous lift scheme for the complete weight, and let $S_D$ be the ordinary simultaneous $\mathcal Z_1(w_i)$ lift locus on the single-type space $\NN_N^{[(1)]}$ for $G$. We use only ordinary common schemes in the next proposition, not any claim of equality of their derived products.

\begin{proposition}[Anchor reduction and a scheme-theoretic thickness bound]\label{prop:anchor}
There is a natural morphism $Z(B)\to S_D$. Choose an integral orthogonal splitting $L=L_{\rm un}\perp L_{\rm sing}$, with $L_{\rm un}$ unimodular of rank $N-t$ and $L_{\rm sing}$ of rank $t$ having positive elementary divisors. Then, as an ordinary moduli scheme, $S_D$ is identified with the simultaneous $\mathcal Z_1$ lift locus of $L_{\rm sing}$ on $\NN_t^{[(1)]}$, via splitting the unimodular part. In particular the rank of this base problem is at most $\min(N,2d+2)$.

Both $S_D$ and $Z(B)$ are annihilated scheme-theoretically by $\pi^{e_{\max}}$. In particular the common scheme is over $R/(\pi^{2d+2})$ for every admissible nonsingular $B$.
\end{proposition}
\begin{proof}
Every original lift condition implies the $\mathcal Y_{N-1}(v_i)$ condition, by composing with the chain maps and polarizations. Thus $w_i$ lifts to $G$ at the anchor. Conversely the anchor itself imposes only these $N$ weakest conditions. This proves the natural morphism. Integral changes of basis of the $w_i$ do not change $S_D$, as it asks for all vectors of a single lattice to lift at a single type. Diagonalize the unimodular part over $O_F$ and split its orthogonal unit vectors one at a time by \cite[Propositions 3.8--3.9]{CHLZ}, at the single retained type $1$. Equivalently, the integral unimodular Gram inverse gives the polarization-preserving projection onto $\mathcal E^{N-t}$. The remaining polarized group has signature $(1,t-1)$ and type $1$, and the other homomorphisms land in that orthogonal complement. The framing data split compatibly. This proves the first assertion without using a derived linear-invariance statement. An integral Jordan decomposition exists over the unramified quadratic extension, and $t\le a$ because each positive elementary-divisor exponent is at least one.

On $S_D$ the $w_i$ give an actual homomorphism $w:\mathcal E^N\to G$. Its polarization adjoint $w^*$ is integral, and $w^*w=D$ with the basis convention for Gram matrices. These identities may be checked on the framing isocrystal and then on the lifted homomorphisms by rigidity. The matrix $\pi^{e_{\max}}D^{-1}$ has integral entries and defines an endomorphism of $\mathcal E^N$. The identity on the rational framing space
\[
 w(\pi^{e_{\max}}D^{-1})w^*=[\pi^{e_{\max}}]_G
\]
therefore holds for actual homomorphisms over the lift locus, again by rigidity. On the distinguished Lie eigenspace the left hand side factors through the zero eigenspace of $\operatorname{Lie}(\mathcal E^N)$: its signature is $(0,N)$ whereas the distinguished quotient of $\operatorname{Lie}(G)$ is locally free of rank one. The right hand side acts by $\pi^{e_{\max}}$. Consequently $\pi^{e_{\max}}=0$ on the base of every such moduli object. This proves the asserted scheme-theoretic annihilation, also on $Z(B)$. No bound from geometric points or a tangent space argument is needed.
\end{proof}

The extra flag conditions over $S_D$ can be given directly in terms of finite flat groups. For $j=0,\ldots,n-1$, put $h_j=N-1-2j$. For an admissible chain let $\gamma_j:P\to P_j=X_{h_j}$ be its composite isogeny from the largest type, and $H_j=\ker\gamma_j$. Thus $H_0=0$, the $H_j$ are nested finite flat $O_F$-stable subgroups of $\ker\lambda_P$, and $|H_j|=q^{2j}$. Let $\delta_j:P_j\to P$ be the complementary isogeny with $\delta_j\gamma_j=[\pi]$ and $\gamma_j\delta_j=[\pi]$. Set $u_i=\lambda_G w_i$, so $u_i=\pi v_i$ is an actual homomorphism on the anchor. For the dual isogenies we use $\gamma_j^\vee:G_j=P_j^\vee\to G$ and $\delta_j^\vee:G\to G_j$.

\begin{proposition}[Exact finite subgroup incidence for the ordinary lift scheme]\label{prop:finiteinc}
Over $S_D$, $Z(B)$ is the functor of admissible polarized quotient flags $H_0\subset\cdots\subset H_{n-1}$ in $\ker\lambda_P$ of the ranks just specified, subject to
\begin{align}
 u_i(\mathcal E[\pi])&\subset H_{i-1} &&(1\le i\le n),\label{eq:anchorZ}\\
 w_i(\mathcal E[\pi])&\subset\ker(\delta_{N-i}^\vee) &&(n+1\le i\le N).\label{eq:anchorY}
\end{align}
Here admissible means that the quotients and their descended polarizations have the types, signature and compatibility in Definition 3.2 of \cite{CHLZ}. The second inclusion can equivalently be written using the annihilator of $H_{N-i}$ under the perfect Cartier pairing between $P[\pi]$ and $G[\pi]$. The description holds on nilpotent test schemes, including nonreduced schemes, and not just on geometric points.
\end{proposition}
\begin{proof}
The composite $\gamma_j$ has kernel in $\ker\lambda_P\subset P[\pi]$ by polarization compatibility. Conversely an admissible quotient flag determines its groups and isogenies up to unique quotient isomorphism. Once the framing at $P$ is given, the lower framings are determined by $\alpha_{N-1,h_j}\rho_P\gamma_j^{-1}$ on the reduction. Their heights are zero since the degrees of the two chain maps agree, and polarization compatibility holds. This is the usual finite-flat-subgroup description, applied here only to admissible flags.

A homomorphism $b:\mathcal E\to Q$ of the relative formal modules is divisible by $[\pi]$ if and only if it kills $\mathcal E[\pi]$: quotienting the source by this finite flat kernel identifies the quotient with $\mathcal E$. This is an equality of morphisms, so it holds over any test base. For the original negative vector at type $h_{i-1}$, the quasi-homomorphism whose lift is sought is $\gamma_{i-1}v_i=\pi^{-1}\gamma_{i-1}u_i$. Applying the divisibility criterion gives \eqref{eq:anchorZ}.

For a positive vector at original type $h_{N-i}=2(i-n)-1$, the $\mathcal Y$-condition is that $\lambda_{P_j}\gamma_jv_i$ lift to $G_j$ (with $j=N-i$). Since $\gamma_j^\vee\lambda_{P_j}\gamma_j=\lambda_P$, it is equivalent to lifting $w_i$ through $\gamma_j^\vee$. Equivalently $\delta_j^\vee w_i$ is divisible by $\pi$, giving \eqref{eq:anchorY}. The equality of the two descriptions follows from $\gamma_j^\vee\delta_j^\vee=[\pi]_G$ and the analogous identity on $G_j$. The annihilator formulation follows by Cartier duality for the factorization of $[\pi]$ through $P/H_j$, or can be omitted in using the criterion. All constructions commute with base change. This proves the functorial description.
\end{proof}
\begin{remark}
Propositions~\ref{prop:anchor}--\ref{prop:finiteinc} reduce the ordinary scheme at fixed determinant defect to a bounded-rank base and an explicit finite subgroup incidence problem. They do not assert that the flag incidence scheme is finite over the base in general, that its dimension is bounded independently of $N$, or that equality of ordinary schemes identifies arbitrary derived intersection products. In particular the positive-dimensional minuscule examples of the previous sections are consistent with this formulation. A derived comparison is still needed for the general positive-dimensional fibers.
\end{remark}

\paragraph{Rank-one normalization.} The rank-one hyperspecial special cycle of a vector of norm valuation $2d-1$ has length $d$ by \cite[Theorem 3.4.1 and Corollary 3.5.3]{LZ}: its integral overlattices have index lengths $0,\ldots,d-1$, all of type one.

\section{Weighted densities and finite lattice expansions}\label{sec:densityTools}
\subsection{Weighted densities and normalization}\label{sec:iwahori}
For an antisymmetric nondecreasing weight $\beta$ of common parity $\epsilon_\beta\in\{0,1\}$ in rank $N$, the integral Gram-congruence formulation of \cite[Definition 2.1]{CHLZ} uses the source $H_s\perp\pi H_{\epsilon_\beta+2r}$ for $D=\pi B$, $s=N-\epsilon_\beta$, with $H_j$ unimodular and column $i$ in residue flag step $F_{(s+\beta_i)/2}$ of the modular block. The appended block is unrestricted. The coordinate density is the limit of $q^{aN^2}$ times the volume of the congruence at precision $\pi^{a+1}$. For the complete weight the correction family $\BB_\alpha$ consists of antisymmetric common-parity weights for which $\alpha-\beta$ is nondecreasing. Write $\beta=(-b_n,\ldots,-b_1,b_1,\ldots,b_n)$ with $0\le b_1\le\cdots\le b_n\le N$, $t=-q$, $i(\beta)=N-1-\beta_N$ and $b_0=(1,3,\ldots,2n-1)$. The negative derivative convention is $W_\beta'(B)=-\partial_X W_\beta(B;1)$.

\begin{lemma}[Boolean parametrization]\label{lem:boolean}
The weights in $\BB_\alpha$ correspond bijectively to pairs $(\eps,S)$, $\eps\in\{0,1\}$, $S\subseteq\{1,\ldots,n-1\}$, by
\[
 d_j=(2j-1)-b_j=\eps+2\#\{\ell\in S:\ell<j\}.
\]
In particular $|\BB_\alpha|=2^n$. The terminal defect is $i=d_n=2|S|+\eps$ and there are $\binom{n-1}{m}$ weights of defect $2m+\eps$.
\end{lemma}
\begin{proof}
Monotonicity and antisymmetry of $\alpha-\beta$ imply $d_1\ge0$ and $d_{j+1}\ge d_j$. Nonnegativity of $b_1=1-d_1$ forces $d_1=0$ or $1$. Monotonicity and common parity of $b$ give $d_{j+1}-d_j=0$ or $2$. Conversely these conditions produce an allowed weight and a nondecreasing antisymmetric difference. The count follows.
\end{proof}

Define rational functions (cancel common factors for $i=0$)
\begin{equation}\label{eq:coeff}
 c_i(X)=(-1)^{\lfloor i/2\rfloor}q^i
 \frac{(X-1)(X-t)}{(X-t^i)(X-t^{i+1})},\qquad c_0(X)=1.
\end{equation}
Write $p(\beta)$ for the common parity of $\beta$, and define
\begin{equation}\label{eq:fullW}
 \WW_\alpha(B;X)=\sum_{\beta\in\BB_\alpha}
 q^{N(1-p(\beta))}c_{i(\beta)}(X)W_\beta(B;X).
\end{equation}

\noindent For $i>0$ the coefficient in this combination is regular at $1$, with
\[
 c_i(1)=0,\qquad c'_i(1)=\frac{(-1)^{\lfloor i/2\rfloor}q^i(q+1)}{(1-t^i)(1-t^{i+1})}.
\]
These are the first-order coefficients of \cite[Definition 4.10]{CHLZ}, with the weight measure factor $q^{N(1-\epsilon_\beta)}$ as in \eqref{eq:KR}. We use their established balanced derivative duality and the center determinant-parity obstruction. No full-parameter duality or uniqueness theorem is needed for the proof in this article. The notation $\beta\in E_N$ below means a weight of the allowed antisymmetric common-parity family in \cite{CHLZ}.

\subsection{Self-dual overlattices and center corrections}\label{sec:overlattice}
The entire center correction can be computed in arbitrary even rank without a Fourier integral, using self-dual overlattices and finite flags. This gives a uniform bound on the number of correction weights at each determinant defect.
Throughout this section $N=2n$, $\alpha$ is the complete odd Iwahori weight, and $B$ is nonsingular with $\pi B$ integral and even determinant valuation. Set
\[
 D=\pi B,\qquad r=\tfrac12\val\det D,\qquad d=r-1=\tfrac12(\val\det B+N-2).
\]
Let $L$ be $\OO_F^N$ with Hermitian form $D$ and its ordered basis $v_1,\ldots,v_N$. The dual in this section refers to the form $D$, not $B$. Write $\mathcal S(L)$ for the finite set of lattices $T$ such that $L\subseteq T=T^\#\subseteq L^\#$. Each satisfies $\ell_{\OO_F}(T/L)=r$. All lengths of lattice quotients below are lengths over $\OO_F$.

\subsubsection{Exact finite evaluation of the center densities}
For a nondecreasing even weight $\beta$, put $f_i=(N+\beta_i)/2$. Let $\mathcal F(T)$ be the set of complete self-dual flags $E_0\subset E_1\subset\cdots\subset E_N$ on the nondegenerate Hermitian space $T/\pi T$ over $\F_{q^2}$, with $\dim E_k=k$ and $E_k^\perp=E_{N-k}$. Define
\[
 F_\beta(T)=\#\{E_\bullet\in\mathcal F(T):\ v_i\bmod\pi T\in E_{f_i}\text{ for every }i\}.
\]
The order of a finite unitary Borel stabilizer in even dimension $N$ is
\[
 b_N=q^{n(2n-1)}(q^2-1)^n.
\]
\begin{theorem}[Self-dual overlattice expansion]\label{thm:overlattice}
For every even weight $\beta$ in the density setting of \cite[Definition 2.1]{CHLZ}, one has
\begin{equation}\label{eq:overlattice}
 W_\beta(B;1)=q^{-2N^2}b_N\sum_{T\in\mathcal S(L)}F_\beta(T).
\end{equation}
If $\pi B$ is not integral or has odd determinant valuation, this center density is zero. In particular the nonzero center densities are controlled entirely by the finite Hermitian linking module $L^\#/L$ and flags in the reductions of its self-dual overlattices, with the ordered generators retained.
\end{theorem}
\begin{proof}
Use the even source in Definition 2.1 of \cite{CHLZ}: its form is $\pi^{-1}H$ where $H$ is unimodular with a fixed complete self-dual flag modulo $\pi$. The columns of an integral matrix $X$ must reduce into the indicated flag steps $f_i$. The center density is the limit of $q^{aN^2}$ times the measure of
\[
 X^*HX\equiv D\pmod{\pi^{a+1}}
\]
with these column conditions. Take $a\ge 2r$; when necessary increase $a$ so $a+1>\val\det D$. The determinant of each such Gram matrix has valuation $2r$, hence $\val\det X=r$. Odd valuation or nonintegrality of $D$ is impossible for arbitrarily large precision.

Associate to $X$ the overlattice $T=X^{-1}\OO_F^N$ in the coordinate space of $L$. It contains $L$ with index length $r$. Choose a basis of $T$ and a basis of $L$ in which the inclusion $L\subset T$ has elementary divisors $\pi^{r_i}$, $r_i\ge0$, $\sum_i r_i=r$. Changing the basis of $L$ is unimodular and does not change Haar measure; the original ordered vectors are retained in the residue flag conditions. In these bases $X=Y\operatorname{diag}(\pi^{r_i})$ with $Y\in\mathrm{GL}_N(\OO_F)$. Write $D_T$ for the Gram matrix on the chosen basis of $T$. The Gram congruence becomes
\[
 (Y^*HY-D_T)_{ij}\in\pi^{a+1-r_i-r_j}\OO_F.
\]
All exponents are positive. In particular $D_T$ is integral and unimodular, since it is congruent to $Y^*HY$ modulo $\pi$. Thus $T=T^\#$ and belongs to $\mathcal S(L)$. Conversely for any such $T$, matrices $Y$ satisfying these congruences and the residue flag constraints yield precisely solutions with this overlattice. The resulting decomposition is disjoint and finite because $T\subseteq L^\#$.

For a fixed reduction $\bar Y$ that is an isometry $T/\pi T\to(\F_{q^2}^N,\bar H)$, the Gram map is smooth: the differential at $Y$ is onto the Hermitian matrices since $Y$ is invertible and $2$ is a unit. Successive lifts therefore distribute uniformly in the Hermitian congruence coordinates; this remains true for the entry-dependent precisions above, by imposing each coordinate condition up to its own precision. The measure factor after the first residue is
\[
 q^{-\sum_i(a-2r_i)-2\sum_{i<j}(a-r_i-r_j)}=q^{-aN^2+2Nr}.
\]
The first residue class has measure $q^{-2N^2}$; the change from $Y$ to $X$ contributes $q^{-2Nr}$. Thus every permitted $\bar Y$ contributes exactly $q^{-2N^2}$ after the density normalization. Pullback of the fixed standard flag by $\bar Y$ is a flag counted by $F_\beta(T)$, and precisely $b_N$ such isometries give any one flag, by transitivity of the finite unitary group on complete self-dual flags. This proves \eqref{eq:overlattice}.
\end{proof}
\begin{corollary}[Defect truncation and exact correction]\label{cor:truncation}
For $d\ge0$, in the restricted weight family of Lemma~\ref{lem:boolean}, the even weights with terminal defect $2m+1$ have zero center density whenever $m>d$. The odd weights have zero center density by determinant parity. Write $\beta(S)$ for the even weight with $\eps=1$ and cut set $S$. The full normalized center correction in \eqref{eq:KR} equals
\begin{equation}\label{eq:centerflags}
 \sum_{\substack{S\subseteq\{1,\ldots,n-1\}\\|S|\le d}}
 \frac{(-1)^{|S|}(q-1)q^{2|S|+1}}
 {(1+q^{2|S|+1})(q^{2|S|+2}-1)}
 \sum_{T\in\mathcal S(L)}F_{\beta(S)}(T).
\end{equation}
In particular at fixed defect $d$ at most $\sum_{m=0}^{\min(d,n-1)}\binom{n-1}{m}$ weights can contribute; at $d=1$ the bound is $n$ rather than $2^{n-1}$.
\end{corollary}
\begin{proof}
The image of $L$ in $T/\pi T$ has dimension at least $N-r$ (at most $r$ elementary divisors can be nonzero). Every column in an admissible flag is contained in $E_{f_N}$, where $f_N=N-1-m$. More precisely, if $s(T)$ is the number of nonzero elementary divisors of $T/L$, then $N-s(T)\le N-1-m$. Thus $s(T)\ge m+1$, and $m\le d$. In particular when $m=d$, any contributing $T/L$ is killed by $\pi$, because its length is $d+1$ and it has at least $d+1$ nonzero elementary divisors. Combine \eqref{eq:overlattice}, \eqref{eq:fullW}, and the normalization factor $q^{6n^2-n}/((q+1)^2(q^2-1)^{n-1})$ in \cite[Conjecture 4.3]{CHLZ}. After cancellation the multiplier on each flag count is $-(q-1)c'_{2m+1}(1)/(q+1)$, which is the displayed rational coefficient by \eqref{eq:coeff}. This is an identity of center corrections, not a claim that these flag counts themselves are geometric intersection multiplicities.
\end{proof}

\subsection{Saturated-lattice expansion at every defect}\label{sec:saturation}
The center calculation of Subsection~\ref{sec:overlattice} admits a full-parameter generalization, which removes the main remaining analytic obstacle at defect one. It is important to distinguish this from a geometric recursion. Saturation and primitive density decompositions are established methods for ordinary densities (see \cite{HironakaDensity,ChoDensity,ChoDensityII}, and compare \cite[Lemma 5.1]{HSY} and \cite[Section 6]{HLSY}); here the ordered column constraints are retained throughout. The formula is obtained directly from the defining weighted integral of \cite[Definition 2.1]{CHLZ}, without evaluating Fourier orbital integrals.

\subsubsection{The polynomial from integral overlattices and residue embeddings}
Let $D=\pi B$ be integral and nonsingular, let $L$ be the integral Hermitian lattice with this Gram matrix and ordered basis $(v_1,\ldots,v_N)$, and set $v=\val\det D$. Define
\[
 \mathcal T(L)=\{T:L\subseteq T\subseteq T^\#\subseteq L^\#\},
 \qquad \ell(T)=\operatorname{length}_{\OO_F}(T/L).
\]
This is a finite set, with $2\ell(T)\le v$. Let $\beta\in\EE_N$, $N=2n$, have common parity $p\in\{0,1\}$. Set $s=N-p$ and $f_i=(N+\beta_i-p)/2$. For any such $T$, write $D_T$ for its integral pairing and $\overline T=T/\pi T$. Write $V_s$ for a nonsingular finite Hermitian space of dimension $s$ with fixed complete self-dual flag $F_\bullet$. Define the finite set
\[
 \mathcal M_\beta(T)=\{A:\overline T\to V_s\text{ linear}:\ A^*H_s A=\overline D_T,
 \ A(\overline v_i)\in F_{f_i}\ \forall i\}.
\]
Here $\overline v_i$ denotes reduction in $T$, not in $L$. For $A$ in this set, put $K=\ker A$, $k=\dim K$. Since $K\subseteq\operatorname{rad}\overline D_T$, the form
\[
 C_K(x,y)=\pi^{-1}D_T(\widetilde x,\widetilde y)\bmod\pi\qquad(x,y\in K)
\]
is well-defined independently of the lifts. Set $h(A)=k+\dim\operatorname{rad}C_K$. For $h\ge0$, define
\[
 P_h^{(p)}(X)=\prod_{j=0}^{h-1}\bigl(1-(-q)^{j-p}X\bigr),\qquad P_0^{(p)}=1.
\]
\begin{theorem}[Saturated-lattice polynomial]\label{thm:saturation}
For every $B$ as above and every $\beta\in\EE_N$, the weighted density in the normalization of \cite{CHLZ} is the following polynomial:
\begin{equation}\label{eq:saturation}
 W_\beta(B;X)=q^{-2sN}\sum_{T\in\mathcal T(L)}X^{2\ell(T)}
       \sum_{A\in\mathcal M_\beta(T)}P_{h(A)}^{(p)}(X).
\end{equation}
If $D$ is not integral the density vanishes identically. In particular the full stable polynomial is determined by finite integral overlattices, their two residue forms and the ordered column conditions.
\end{theorem}
\begin{proof}
Use the stabilization index $r$ of \cite{CHLZ}, with $X=q^{-2r}$, and put $u=p+2r$, $M=s+u=N+2r$. After multiplying the Gram equation by $\pi$, the stabilized source has form $H_s\oplus\pi H_u$, with both displayed $H$'s unimodular; the first $s$ rows have the flag constraints and the last $u$ rows have none. Thus the density is the limit of $q^{aN^2}$ times the volume of integral matrices $Y$ satisfying the flag constraints and
\[
 Y^*(H_s\oplus\pi H_u)Y\equiv D\pmod{\pi^{a+1}}.
\]
Nonintegral $D$ is impossible at large precision. We now assume $D$ integral and take $a$ sufficiently large, for instance $a>2v+2$. The approximate Gram matrix has determinant valuation $v$, so $Y$ has full column rank over $F$. In the rational coordinate space of $L$ form its saturation
\[
 T=Y_F^{-1}\bigl(Y_F(L_F)\cap\OO_F^M\bigr).
\]
In adapted bases the inclusion $L\to T$ has elementary divisors $\pi^{r_i}$ and $Y=Z\operatorname{diag}(\pi^{r_i})$ with $Z$ primitive, that is, of rank $N$ modulo $\pi$. Integrality of the approximate Gram matrix on $T$ shows $2\sum_i r_i\le v$ from the determinant, before taking any limit. The error term divided in both coordinates by the elementary divisors therefore still has positive precision. Consequently $D_T$ is integral and $T\in\mathcal T(L)$. Conversely each primitive solution on such a $T$ yields precisely the indicated saturation. The decomposition is disjoint. A change of basis in $T$ is unimodular and the original ordered vectors are used for all flag constraints.

Fix $T$ and write $\ell=\sum r_i$. The change of variables from $Z$ to $Y$ has measure factor $q^{-2M\ell}$. In the Hermitian Gram-coordinate space, the target error lattice is
\[
 \mathcal C=\{H:I^*HI\in\pi^{a+1}\operatorname{Herm}_N(\OO_F)\},
\]
where $I$ is the inclusion matrix in the chosen bases. Its measure is $q^{-(a+1)N^2+2N\ell}$. This follows by diagonalizing $I$ over the integers; the $i$th diagonal entry of $H$ gains $2r_i$ in precision exponent and the off-diagonal entries gain $r_i+r_j$ in each of their two scalar coordinates. At the precision chosen, this error lattice is contained in $\pi^2\operatorname{Herm}_N(\OO_F)$, also after any unimodular basis change on $T$.

For a primitive $Z$, let $A$ and $U$ be the reductions of its first $s$ and last $u$ rows. The first reduction of the Gram equation is exactly $A^*H_sA=\overline D_T$; the column restrictions are precisely those in $\mathcal M_\beta(T)$. If $K=\ker A$, primitivity is equivalent to injectivity of $U|_K$. In a basis lifting a decomposition of $\overline T$ with $K$ last, the $K\times K$ block of the modular columns is a Gram product of columns divisible by $\pi$. Its next Gram condition is consequently $U|_K^*H_uU|_K=C_K$. These are the necessary residue conditions, and they suffice for the lifting calculation that follows.

For a fixed admissible pair $(A,U)$ the residue ball of $Z$ has measure $q^{-2MN}$. Its Gram variation lies in a single coset of the additive lattice $\mathcal J$ of Hermitian matrices with all entries divisible by $\pi$ and with the $K\times K$ block divisible by $\pi^2$. That lattice has measure $q^{-N^2-k^2}$. The Gram map is uniformly distributed in this coset, in the following precise sense. Write the first block of $Z$ as a lift of $A$ plus $\pi$ times free variables, taking the columns indexed by $K$ to be exactly $\pi$ times variables. Write the second block as a lift of $U$ plus $\pi$ times free variables. Divide the non-$K\times K$ Gram differences by $\pi$ and the $K\times K$ differences by $\pi^2$. Modulo $\pi$, the first set of equations is affine linear and onto in the first-block variables: the columns of $A$ on the complement of $K$ are linearly independent, so their pairings with free variables are arbitrary, and the Hermitian diagonal equations use $2$ invertible. In particular the complement-by-$K$ equations are onto even when the image of $A$ is a degenerate subspace. The final block can contain a quadratic term in the first-block variables on $K$, but for each fixed choice of these variables the second-block variables on $K$ enter its reduction through the onto linear map
\[
 \Delta\longmapsto U_K^*H_u\Delta+\Delta^*H_uU_K.
\]
Surjectivity uses only independence of the columns of $U_K$, not nondegeneracy of $C_K$. Thus each first residue of the divided Gram map has the same number of preimages. At higher levels its derivative has the same onto block-triangular structure, so successive lifts preserve the uniform distribution. The coset contains $D_T$ by the two residue conditions already imposed. This justifies the measure ratio $\operatorname{vol}(\mathcal C)/\operatorname{vol}(\mathcal J)$ also for the nonuniform target precision obtained from $I$.

Combining the residue-ball volume, the ratio, the variable substitution, and the density normalization yields a contribution per admissible $(A,U)$ of
\[
 q^{-2MN+k^2}\,q^{-2(M-N)\ell}.
\]
For fixed $A$, the number of admissible $U$ is $q^{2u(N-k)}E_u(b,c)$, where $b=\operatorname{rank}C_K$, $c=\dim\operatorname{rad}C_K$, $k=b+c$, and $E_u(b,c)$ is the number of isometric injections of this finite Hermitian space into the nonsingular space of dimension $u$. For sufficiently large $u$, first embed its nonsingular $b$-part, which has $|U(u,q)|/|U(u-b,q)|$ choices, and then choose an ordered independent isotropic $c$-frame in the perpendicular. At step $j$, there are $q^{2j}$ lifts of each nonzero isotropic vector in the quotient of dimension $u-b-2j$. Its number of nonzero isotropic vectors is
\[
 (q^{u-b-2j}-(-1)^{u-b-2j})(q^{u-b-2j-1}-(-1)^{u-b-2j-1}).
\]
The finite unitary order formula now gives
\[
 E_u(b,c)=q^{2uk-k^2}\prod_{j=0}^{b+2c-1}(1-(-q)^{j-u}).
\]
All the powers of $q$ from the residue counts cancel except $q^{-2sN}$; the saturation index contributes $q^{-4r\ell}=X^{2\ell}$. Since $b+2c=h(A)$, we have obtained \eqref{eq:saturation} for all sufficiently large stabilization indices, hence by interpolation as a polynomial. No assertion about the geometry of the intersections is used.
\end{proof}

\begin{corollary}[Degree bound and a universal odd factor]\label{cor:degree}
For all weights, $\deg_X W_\beta(B;X)\le v=\val\det(\pi B)$. If $p=1$ and $v$ is even, then every nonzero summand in \eqref{eq:saturation} has $h(A)\ge2$. In particular,
\[
 (1-X)(1+X/q)\ \text{ divides }\ W_\beta(B;X).
\]
For $p=0$, only $K=0$ contributes at $X=1$; in that case $T=T^\#$ and the formula reduces exactly to Theorem~\ref{thm:overlattice}.
\end{corollary}
\begin{proof}
On $T$, put $R_0=\operatorname{rad}\overline D_T$ and $C_{R_0}=\pi^{-1}D_T\bmod\pi$ on $R_0$. If $t_1=\dim R_0$ and $t_2=\dim\operatorname{rad}C_{R_0}$, these count elementary divisors of $D_T$ of valuation at least $1$ and at least $2$, respectively, by an integral Jordan decomposition. Hence $t_1+t_2\le v-2\ell(T)$. For $K\subset R_0$, its secondary radical has dimension at most $(t_1-k)+t_2$: in $R_0/\operatorname{rad}C_{R_0}$ the annihilator of the image of $K$ has the complementary dimension. Thus $h(A)\le t_1+t_2\le v-2\ell(T)$, proving the degree bound term by term.

In odd parity $s=N-1$, so $k\ge1$. If $h(A)=1$ then $k=1$, the image of $A$ is the entire nonsingular $V_{N-1}$, and $R_0=K$. Nonsingularity of $C_K$ would imply that the unique positive elementary divisor of $D_T$ has valuation $1$. But $\val\det D_T=v-2\ell(T)$ is even, a contradiction. Thus $h(A)\ge2$ and the first two factors give the assertion. In even parity $h(A)>0$ always gives a zero factor at $X=1$; $h(A)=0$ forces $A$ to be an isometry onto the full $V_N$, hence $D_T$ unimodular. Counting such isometries by their inverse-image flags gives the earlier formula.
\end{proof}
For the complete Iwahori weight at defect $d$, $v=2d+2$, so the degree bound is independent of the rank at fixed defect. Moreover the odd polynomial divided by $(1-X)(1+X/q)$ has degree at most $2d$. This gives a finite-dimensional restriction on all candidate analytic recursions. The formula applies to every $B$ in its stated domain, not just monomial representatives.

\subsubsection{Complete analytic reduction at defect one}\label{subsec:satdef1}
Put $P_h=P_h^{(1)}$. When $d=1$ and $\alpha$ is the complete odd weight, the only possible pairs $(\ell,h)$ contributing in \eqref{eq:saturation} are $(0,2),(0,3),(0,4),(1,2)$. Denote the respective numbers of maps (summed over the indicated integral extensions) by $A_2,A_3,A_4,C_2$. In particular, there is no contribution from an extension of length two, since it would be self-dual and a rank-$N$ residue form cannot be mapped isometrically into $V_{N-1}$.
\begin{theorem}[Height-three analytic formula]\label{thm:height3analytic}
At every even rank and defect $1$, the entire odd stable polynomial is
\begin{equation}\label{eq:height3poly}
\begin{aligned}
 W_\alpha(B;X)=&\ q^{-2N(N-1)}P_2(X)\\
 &\cdot\bigl[A_2+(1+qX)A_3+(1+qX)(1-q^2X)A_4+X^2C_2\bigr].
\end{aligned}
\end{equation}
Consequently its negative central derivative is
\[
 W'_\alpha(B)=q^{-2N(N-1)}(1+1/q)
 [A_2+(1+q)A_3+(1+q)(1-q^2)A_4+C_2].
\]
Together with \eqref{eq:centerflags}, where only the empty cut and single cuts occur, this evaluates the full conjectural right side at height three in terms of finite lattice and flag counts, without stable integrals or infinite Fourier sums.
\end{theorem}
\begin{proof}
Use the degree bound term by term and the odd factor to list the four pairs. The last factors of $P_3$ and $P_4$ are $1+qX$ and $1-q^2X$; the derivative of $P_2$ with the negative convention is $1+1/q$ at $1$. The center corrections are those of Corollary~\ref{cor:truncation}. This proves all assertions.
\end{proof}
The four nonnegative counting coefficients are not claimed to be intersection multiplicities: one of their derivative multipliers is negative. This is not a defect of the formula, since derived intersection numbers need not be positive when the common support has excess dimension.

\section{Basic arithmetic comparisons}\label{sec:basicCases}
\subsection{Extremal pivot reduction}\label{sec:pivot}
We now use weighted flag invariance to remove the orthogonality assumptions in the extremal splitting formulas of \cite[Propositions 3.8--3.11]{CHLZ}. These are exact geometric recursions, not merely consistency checks for the analytic functions.

\begin{proposition}[Nonorthogonal extremal unit pivot]\label{prop:unitpivot}
Suppose a weight includes the extreme negative type $-h_m$ at the first position and $\val B_{11}=0$. If some $B_{1j}$ is nonintegral, the simultaneous lift locus is empty. Otherwise put
\[
 B^{(1)}=(B_{ij}-B_{i1}B_{11}^{-1}B_{1j})_{i,j\ne1}.
\]
If $h_m<N$, then
\[
 \II_\alpha^{[\mathbf h]}(B)=\II_{(\alpha_2,\ldots,\alpha_N)}^{[\mathbf h]}(B^{(1)}).
\]
If $h_m=N$, the intersection is empty. Dually, a vector of type $\mathcal Y_{h_1}$ with norm valuation $-1$ can be eliminated by Schur complement if its pairings with all $\mathcal Z$ vectors are integral and its pairings with all remaining $\mathcal Y$ vectors have valuation at least $-1$; otherwise the intersection is empty. The dual elimination replaces the chain by $\mathbf h-1$ and the remaining signed types by the corresponding shifted types of \cite[Proposition 3.11]{CHLZ}, with the type-zero convention. For $h_1=0$ the divisor itself is empty.
\end{proposition}
\begin{proof}
The extreme negative vector lifts at every retained level. Its pairing with any other lifting vector is integral, by the same polarization calculation as in Proposition~\ref{prop:vanish}. When these pairings are integral, the Gram elimination $v_j\mapsto v_j-v_1 B_{11}^{-1}B_{1j}$ is an allowed upper-triangular column operation. The resulting basis is orthogonal to $v_1$ off the pivot. Apply Theorem~\ref{thm:flag} and the rank-lowering formula in \cite[Proposition 3.11]{CHLZ}; the orthogonal complement has Gram matrix $B^{(1)}$. At maximal type $N$ use the emptiness assertion of Proposition 3.8 there. For the dual assertion use the duality of \cite[Lemma 3.12]{CHLZ}: the pivot becomes a maximal negative unit vector, its same-kind pairings are multiplied by $\pi$, and its opposite-kind pairings are unchanged. The Schur complement transforms accordingly, and undoing the duality gives exactly the stated shift of types. Alternatively one may eliminate the positive pivot by subtracting coefficients divisible by $\pi$ from the earlier negative columns and integral coefficients from the later positive columns. This gives the same Schur complement.
\end{proof}

\subsection{The extremal determinant stratum: height-one geometry}\label{sec:extreme}
This section computes the actual geometric intersection, including off-diagonal and double-transposition orbits, at the smallest determinant valuation permitted by the complete Iwahori support. All notation and polarization conventions are those of \cite[Section 3 and Remark 4.5]{CHLZ}. In particular, the special-homomorphism space for the odd chain in even rank has \emph{even} determinant valuation. We use covariant relative Dieudonn\'e modules with $\operatorname{Lie}=M/VM$ and the usual Grothendieck--Messing lifting criterion for homomorphisms over nilpotent divided-power thickenings. The source $\overline{\mathcal E}$ is the fixed canonical strict formal module of signature $(0,1)$ (the auxiliary height-zero space is $\operatorname{Spf} R$), where $R=\OO_{\breve F}$. This section does not require the supported $K$-class invariance of Theorem~\ref{thm:flag}: its ordinary common-locus invariance suffices.

\begin{theorem}[Extremal geometric intersection]\label{thm:extreme}
Assume (G1) and the height-one comparisons of (G3)(a) at the given rank. Let $N=2n$, $\mathbf h=(1,3,\ldots,N-1)$, and let $\alpha$ be the complete Iwahori weight. Suppose $B$ is the nonsingular Gram matrix of a basis of special homomorphisms, satisfies \eqref{eq:admissible}, and
\[
             \val\det B=2-N.
\]
Then the ordinary simultaneous lift locus of the $N$ special Cartier divisors is exactly one reduced point over the algebraically closed residue field $k$. In particular all higher Tor contributions to their derived product vanish and
\begin{equation}\label{eq:extremeI}
 \II_\alpha^{[\mathbf h]}(B)=1.
\end{equation}
This is the smallest possible determinant valuation for a nonempty locus: expand the determinant using the integral first row and the lower bound $-1$ for all other entries; the valuation is at least $1-N$, and it is even.
\end{theorem}

\subsubsection{The extremal monomial representatives}
\begin{lemma}[Classification and count]\label{lem:extremecases}
For the extremal valuation, admissible monomial representatives $B=P_\sigma\operatorname{diag}(\pi^{e_i})$ are exactly the following two classes:
\begin{enumerate}
\item $e_1=1$, all other $e_i=-1$. Here $\sigma(1)=1$, $\sigma(i)=N+2-i$ for $2\le i\le n$, and $\sigma(n+1)=n+1$.
\item Two zero exponents at $1,j$ for $2\le j\le n+1$, all other exponents $-1$. The zero block is either two fixed points or the transposition $(1\ j)$. If $j=n+1$, the negative pairs are forced: $(i,N+2-i)$ for $2\le i\le n$. If $2\le j\le n$, the negative indices $i<j$, $i\ge2$, have the same forced partners; each $j<i\le n$ chooses one of the two unused partners in $\{N+2-i,\ldots,N\}$. The final two unused positive indices are either fixed separately or transposed.
\end{enumerate}
There are $2^{n+1}-1$ representatives in total. Here a representative means a choice of $(\sigma,e)$, not merely a permutation shape.
\end{lemma}
\begin{proof}
The first row of an admissible monomial matrix has $e_1\ge0$, and every other exponent is at least $-1$. Thus $\sum_i(e_i+1)=2$ gives precisely the two patterns. For a negative exponent, admissibility requires $i+\sigma(i)>N+1$. A negative index $2\le i\le n$ must therefore be paired to a distinct index in the last $i-1$ positions. Starting with index $2$ forces the partners until a zero index is encountered. If all of $2,\ldots,n$ are negative, the only free positive index is $n+1$. This proves the assertion for the first pattern and for $j>n$. For $j\le n$ each negative index after the gap has exactly two available partners, by counting the previously used last positions. The remaining two positive indices can have either of the indicated involutions. The count is $1+2+\sum_{j=2}^n4\cdot2^{n-j}=2^{n+1}-1$.
\end{proof}
Admissibility is preserved by the flag column operations: an integral addition from an earlier column can only improve the required lower bound, and a $\pi$-multiple of any column is integral in every pairing. The inverse operations give the converse. The same lift-module inclusions in Theorem~\ref{thm:flag} imply equality of the ordinary common subscheme under these operations, directly from the moduli definition. We may thus prove Theorem~\ref{thm:extreme} on the monomial representatives, without using any conormal-line or higher-Tor assertion of that theorem.

\subsubsection{The height-one isogenies and their lines}
Label the level of type $h=N+1-2k$ by $k$, for $1\le k\le n$. Put $v_i$ for the prescribed special-homomorphism basis and
\[
 L_k=\sum_{i\le k}\OO_F v_i+\sum_{i>k}\OO_F\pi v_i,
 \qquad T_k=\operatorname{diag}(1^k,\pi^{N-k}),\qquad C_k=T_k B T_k.
\]
At any simultaneous lift point all generators of $L_k$ lift to the group $X_h$. The first $k$ negative types compose to this level. Every other generator becomes a lift after multiplying by $\pi$, by the chain and polarized dual inclusions. The resulting isogeny $g_k:\overline{\mathcal E}^{N}\to X_h$ has pullback polarization with Hermitian matrix $C_k$, by rigidity of homomorphisms. Its relative height, measured as $\log_q$ of the degree, is
\begin{equation}\label{eq:heightone}
 \mathrm{ht}(g_k)=\val\det C_k-h
 =2-N+2(N-k)-(N+1-2k)=1.
\end{equation}
Indeed the pullback polarization has height $2\val\det C_k$, and the target polarization has height $2h$. The framing basis fixes the rational isocrystal and all these lattices. The following analysis therefore concerns actual points with the prescribed framing, not their orbits under an additional group quotient.

Let $S_{k,0},S_{k,1}$ be the two Dieudonn\'e components of the source lattice in the basis of $L_k$. Over $R$ they are free of rank $N$; the source relative Frobenius maps the first to the second by $\pi$ times the semilinear identification and the second to the first by the semilinear identification (and $V$ satisfies $FV=\pi$). In a target containing this lattice with relative colength one, the component of index $1$ cannot enlarge alone, because its Frobenius into component $0$ is a unit. Enlarging component $0$ is compatible with both $F$ and $V$, and changes the signature from $(0,N)$ to $(1,N-1)$. Thus over the algebraically closed residue field every possible target is of the form
\begin{equation}\label{eq:heightlines}
 M_{k,1}=S_{k,1},\qquad
 M_{k,0}=S_{k,0}+\pi^{-1}\widetilde\ell_k,
\end{equation}
where $\ell_k$ is a line in the reduction of $S_{k,0}$ and $\widetilde\ell_k$ is its inverse image in $S_{k,0}$. Conversely these lattices are stable under $F,V$ with the desired signature. Since the Gram matrix is monomial with entries powers of $\pi$, the cross-component polarization matrix in source coordinates is $C_k$ (a common unit in the alternating pairing does not affect the conditions below). Write
\[
 c_i(k)=e_i+\mathbf1_{i>k}+\mathbf1_{\sigma(i)>k}.
\]
These numbers are nonnegative, their sum is $h+1$, and only the possible fixed zero index $j>k$ in Lemma~\ref{lem:extremecases} can have value $2$. All others are $0$ or $1$.
The integrality and type conditions on the polarization are exactly
\begin{itemize}
\item $\ell_k$ is contained in $\Span(e_i:c_i(k)\ge1)$, where $e_i$ in a span denotes a coordinate vector, not a valuation;
\item if a row has valuation $2$, the line must be that coordinate line, so that all elementary divisors of the pairing have valuation at most $1$.
\end{itemize}
For the first assertion, pair $\pi^{-1}\widetilde\ell_k$ with $S_{k,1}$. For the second use $\pi M_k^\vee\subset M_k$ for the dual with respect to the alternating pairing, equivalently $\pi C_k^{-\mathsf T}S_{k,1}^\vee\subset M_{k,0}$. These conditions also suffice; the determinant valuation of the cross-component pairing after extension is $h$, hence its kernel has the prescribed order.

The unique positive cycle at this level is $\mathcal Y_h(v_{p_k})$ with $p_k=N+1-k$. The original $v_{p_k}$ equals $\pi^{-1}$ times its source generator. Its polarized adjoint is integral precisely when the $p_k$-row of $C_k$ divided by $\pi$ is integral on both components of \eqref{eq:heightlines}. Here $c_{p_k}(k)\ge1$ by admissibility. If it is $1$, this imposes
\begin{equation}\label{eq:Yline}
       (\ell_k)_{\sigma(p_k)}=0;
\end{equation}
if it is $2$, there is no additional constraint. The negative cycle at this level is already included among the source generators. The chain inclusion from $k-1$ to $k$ sends source coordinates by the diagonal map with entry $\pi$ at coordinate $k$ and $1$ elsewhere. Consequently, the projection killing coordinate $k$ sends $\ell_{k-1}$ into $\ell_k$. We also require the reverse inclusion after multiplication by $\pi$. In the coordinate-line solutions below this follows immediately: either the old coordinate line persists, or the new line is $e_k$, in which case the new extended component equals $S_{k,0}$. These conditions give actual points of the original moduli problem by the covariant Dieudonn\'e equivalence, since the prescribed rational framing identifies the isocrystals, the polarization and type fix the height-zero framing condition, and the compatible lattice maps give the required isogenies.

\subsubsection{Solving the line conditions in every rank}
We show inductively, starting at $k=n$ and decreasing $k$, that there is exactly one line at each stage, and that the same linear conditions remain rigid over first-order thickenings.
For the first pattern of Lemma~\ref{lem:extremecases}, the radical at $k=n$ is spanned by coordinates $1,n+1$, and \eqref{eq:Yline} removes $n+1$. Thus $\ell_n=\langle e_1\rangle$. At each subsequent step $k+1\to k$, the candidate line is in the span of the preceding line and $e_{k+1}$, and $\sigma(p_k)=k+1$. Hence $\ell_k=\langle e_1\rangle$ for all $k$.
For the second pattern with $j=n+1$, two fixed zero indices force $\ell_k=\langle e_j\rangle$ at every level by the valuation-two condition. If they are transposed, at $k=n$ the radical has coordinates $1,j$ and the positive condition excludes $1$. At the other levels $\sigma(p_k)=k+1$, so again the same line $e_j$ persists.

For the second pattern with $j\le n$, consider first $k\ge j$. Define $A_k=\{N+1-k,\ldots,N\}$, and remove from $A_k$ the partners of negative indices $2,\ldots,k$ other than $j$. Exactly two elements remain. The smaller boundary element $p_k=N+1-k$ is one of them, by the strict pairing inequality for negative exponents. Write the other as $f_k$. At $k=n$, the radical of the scaled Gram matrix consists of the two coordinates $\sigma(p_n),\sigma(f_n)$; the positive condition leaves exactly $\ell_n=\langle e_{\sigma(f_n)}\rangle$. Under the step $k+1\to k$ with $k\ge j$, the old boundary element is removed and $\sigma(k+1)$ is freed from the used partners. Hence the new free pair is $\{f_{k+1},\sigma(k+1)\}$. The chain condition places the new line in the span of $e_{\sigma(f_{k+1})}$ and $e_{k+1}$, both in the radical, and \eqref{eq:Yline} excludes exactly the coordinate $e_{\sigma(p_k)}$. The unique result is $\ell_k=\langle e_{\sigma(f_k)}\rangle$. At the transition $j\to j-1$ the zero index is scaled. If it is fixed, its valuation-two condition forces $e_j$; if it is transposed with $1$, the only free positive index after deleting the old boundary is $f_j=p_{j-1}$, so the positive condition excludes the old line and forces $e_j$. For $k<j-1$, the negative pairings are forced and $\sigma(p_k)=k+1$; either the valuation-two condition or the positive condition and the chain leave $e_j$. This completes the proof of uniqueness and existence at the level of geometric points. All constructed coordinate lines satisfy the reverse chain inclusions just described. Also the preceding line never equals the newly scaled coordinate $e_{k+1}$: when that negative coordinate was unscaled its row had valuation zero.

\subsubsection{First-order rigidity and the mixed-characteristic obstruction}
We now verify scheme-theoretic reducedness, rather than equating a point count with an intersection number. At a geometric point the source isogeny on component $0$ has matrix diagonal with one entry $\pi$ and the remaining entries units, in the adapted target basis for \eqref{eq:heightlines}. On component $1$ it is an isomorphism. In the covariant Grothendieck--Messing description the source Hodge filtration has entire component $0$ and zero component $1$. For a lift over $\overline{\F}_q[\epsilon]/(\epsilon^2)$, preservation of filtration by $g_k$ forces the target component-$0$ filtration (of rank $N-1$) to be the fixed span of all coordinate vectors other than the extended coordinate. The component-$1$ filtration is a rank-one summand $U_k$, reducing to the constructed coordinate line. We check that the same linear constraints used above apply to $U_k$.
In the adapted target bases the cross-component polarization matrix is $P_k=C_k$ with the extended row divided by $\pi$. Let the extended coordinate be $a$. Preservation of filtration by the polarization gives $P_k U_k\subset\langle e_a^*\rangle$, and preservation by its complementary polarization gives $\pi P_k^{-1}\langle e_a^*\rangle\subset U_k$; matrices here are reduced modulo $\pi$. The first condition imposes all the radical constraints, since the omitted row of the original $C_k$ was zero modulo $\pi$. When a valuation-two row occurs, it is the fixed coordinate $a$, and the second condition forces $U_k=\langle e_a\rangle$. The adjoint lift of $v_{p_k}$ has matrix given on component $1$ by the row of $C_k$ divided by $\pi$; preservation of the zero source filtration in component $1$ gives exactly \eqref{eq:Yline} when applicable. Finally the level map on component $1$ gives the same projection constraint. These are necessary linear equations over the dual numbers, and the preceding induction forces $U_k$ to be the constant coordinate line at every level. (The coordinate points are defined over the finite field, so the semilinear Frobenius identification of the two source components does not change their indices.) Rigidity of the framing and the homomorphisms, and the Grothendieck--Messing classification of deformations of the groups with their maps, now give zero relative tangent space of the simultaneous lift locus.

There is also no lift of this point over $R/\pi^2$. This is a nilpotent divided-power thickening since the base is unramified and $p>2$. Evaluate the isogeny $g_k$ on the two Dieudonn\'e crystals of the closed point over this thickening. Its component-$0$ determinant is a unit times $\pi$ modulo $\pi^2$, by \eqref{eq:heightone} and \eqref{eq:heightlines}. If all lift conditions held, this matrix would send the full rank-$N$ source filtration on component $0$ into the rank-$(N-1)$ target filtration, so its determinant would vanish modulo $\pi^2$, a contradiction. This argument requires the actual source lift isogeny, which is supplied by the simultaneous lift conditions at each retained level.

The completed local ring of the common locus at the unique closed point has maximal ideal generated by $\pi$, by Nakayama and the vanishing relative tangent space. Completeness and the residue-field isomorphism make it a quotient of $R$; the preceding obstruction excludes a quotient of length at least two (and $R$ itself). It is therefore exactly $R/\pi$. Since the regular ambient formal dimension is $N$, the $N$ Cartier equations generating this maximal ideal form a regular system of parameters. Their Koszul complex resolves the residue field. There are no other points and its Euler characteristic is one. This proves Theorem~\ref{thm:extreme}.

\subsection{The rank-four minimal determinant identity}\label{sec:extremeanalytic}
We compute the complete normalized derivative on the entire rank-four extremal stratum and on an explicit general-rank class. This is an independent computation from the defining integrals, not an inference of the analytic formula from its geometric prediction.

\subsubsection{A stable density calculation in any even rank}
Let $J=\{i:e_i=-1\}$ and $t=|J|$, and write $l=N-t$. In the two patterns of Lemma~\ref{lem:extremecases}, $t=N-2$ or $N-1$. Set $s=N-1$ and $d=1+2r$. In the odd complete-weight stabilized source, separate the $s$-dimensional $\pi^{-1}$-modular block $V$ and the $d$-dimensional unimodular block $U$, with unimodular forms $H_V,H_U$. The reductions of the $V$ columns are constrained to the complete self-dual flag $F_{i-1}$ in $V\otimes\F_{q^2}$, in the order $1\le i\le N$ (so $F_0=0$), by \cite[Definition 2.1]{CHLZ}. Write $M(B)$ for the finite number of tuples of columns indexed by $J$ in these flag subspaces with Hermitian Gram matrix $\pi B_J\bmod\pi$. Then
\begin{theorem}[Extremal stable polynomial]\label{thm:extremepoly}
For every extremal monomial representative, in the above normalization,
\begin{equation}\label{eq:extremepoly}
 W_\alpha(B;X)=M(B)q^{-2N(N-1)}(1+X/q)(1-X).
\end{equation}
\end{theorem}
\begin{proof}
With the Haar measures in \cite[Definition 2.1]{CHLZ}, $W_\alpha(B,r)$ is the limit, as $a\to\infty$, of $q^{aN^2}$ times the volume of the weighted column domain satisfying
\[
 V^*H_V V+\pi U^*H_U U\equiv\pi B\pmod{\pi^{a+1}}.
\]
Modulo $\pi$ the columns of $J$ span a nonsingular subspace of dimension $t$ in the $s$-dimensional block. All the other modular columns vanish modulo $\pi$: they are orthogonal to that subspace, their Gram is zero, and the complementary unimodular space has dimension at most one. The residue classes of the modular columns thus have total factor $M(B)q^{-2sN}$. Lifting the nonsingular pivot Gram matrix to precision $a+1$ costs $q^{-at^2}$; fixing the other block's pairings with these pivots costs $q^{-2atl}$. These factors follow from surjectivity of the derivative of the Hermitian Gram map at an isometric embedding of a nonsingular space (and of the cross-pairing map). They can be applied successively for each fixed choice of the unimodular-block coordinates. Equivalently, lift the pivot equations by Hensel and split off their unimodular span for the form $H_V\oplus\pi H_U$. The complement has a unimodular block of dimension $s-t$ and a $\pi$-modular block of dimension $d$, by the elementary divisors of the pairing. The condition of zero modular reductions in the other columns is the preimage of the radical modulo $\pi$; it restricts the complementary unimodular coordinates to multiples of $\pi$. The change to a splitting basis is integral and unimodular, preserves this radical preimage, and leaves the previously specified cross congruences independent. The remaining Gram congruence, after dividing by $\pi$, has precision $a$ and is a representation of $B_{J^c}$ by a unimodular space of dimension $d$ plus a $\pi$-modular block of dimension $s-t$.
If $l=2$, $B_{J^c}$ is unimodular. The residual Gram map is smooth at every possible reduction since its unimodular columns must be a nonsingular two-frame. The number of such reductions is
\[
 E_d=q^{2d-3}(q^d+1)(q^{d-1}-1),
\]
from $|U(d,q)|/|U(d-2,q)|$ for odd $d\ge3$. If $l=1$, the complementary unimodular-block dimension $s-t$ is zero and $B_{J^c}=(\pi)$; the source vector modulo $\pi$ must be nonzero isotropic (zero would have norm divisible by $\pi^2$). The corresponding number of reductions is $E_d=(q^d+1)(q^{d-1}-1)$. In each case further lifting costs $q^{-(a-1)l^2}$ and the unimodular-column residues contribute $E_dq^{-2dl}$. Therefore
\[
 W_\alpha(B,r)=M(B)q^{-2sN-2dl+l^2}E_d
 =M(B)q^{-2sN}(1+q^{-d})(1-q^{1-d}).
\]
For $r\ge1$ the finite counts and all smooth lifts are valid. Since $q^{-d}=X/q$, interpolation gives \eqref{eq:extremepoly}, including $r=0$. The proof does not require evaluating a conditionally convergent Fourier sum at the center.
\end{proof}
For the $t=N-1$ pattern the flags on the nonsingular modular frame are exactly a complete self-dual flag. Thus $M(B)$ is the order of its stabilizer in $U(N-1,q)$,
\[
 M_0=q^{(n-1)(2n-1)}(q^2-1)^{n-1}(q+1).
\]
Every even correction weight has zero central weight at index $n+1$, where $B$ has diagonal entry $\pi^{-1}$, so its center density vanishes. Odd weights vanish by determinant parity. Equations \eqref{eq:extremepoly} and \eqref{eq:KR} therefore prove the full conjectured identity with value $1$ on this pattern in all even ranks. The stabilizer order follows either by successive choices of a hyperbolic pair and its orthogonal complement, or from the usual unipotent and torus order of a finite unitary Borel subgroup.

\subsubsection{All seven rank-four extremal orbits}
\begin{theorem}[Rank four at minimal determinant]\label{thm:rank4extreme}\label{thm:allextreme}
Assume (G1) and (G3)(a). For $N=4$, $\alpha=(-3,-1,1,3)$, every admissible nonsingular Gram matrix of determinant valuation $-2$ satisfies the full conjecture \cite[Conjecture 4.3]{CHLZ}. Both sides equal one. In particular this includes the two double-transposition shapes that occur at this valuation.
\end{theorem}
\begin{proof}
The complete list is in the following table; a tuple in the middle column denotes the valuations of the monomial entries. For compactness set $M_0=q^3(q^2-1)(q+1)$ and $M_1=M_0/(q+1)$. The last column is the normalized contribution of the center correction (with the sign and normalization in \eqref{eq:KR}).
\begin{center}\small
\begin{tabular}{lllll}
\toprule
$\sigma$ & $(e_1,e_2,e_3,e_4)$ & $M(B)$ & normalized derivative & correction\\\midrule
$1$ &(0,0,-1,-1)&$M_0$&$1$&$0$\\
$(34)$ &(0,0,-1,-1)&$M_1$&$1/(q+1)$&$q/(q+1)$\\
$(24)$ &(0,-1,0,-1)&$M_1$&$1/(q+1)$&$q/(q+1)$\\
$(24)$ &(1,-1,-1,-1)&$M_0$&$1$&$0$\\
$(12)$ &(0,0,-1,-1)&$M_0$&$1$&$0$\\
$(12)(34)$ &(0,0,-1,-1)&$M_1$&$1/(q+1)$&$q/(q+1)$\\
$(13)(24)$ &(0,-1,0,-1)&$M_1$&$1/(q+1)$&$q/(q+1)$\\\bottomrule
\end{tabular}
\end{center}
Here is a direct derivation of the table. In the three-dimensional modular space let $L$ be the first isotropic line of the flag, with $F_2=L^\perp$. If $J=\{3,4\}$ and the negative block is diagonal, choose a norm-one vector at index $3$ in $L^\perp$ in $q^2(q+1)$ ways, and a norm-one orthogonal vector at index $4$ in $q(q^2-1)$ ways. If the negative block is hyperbolic and $J=\{3,4\}$ or $\{2,4\}$, the earlier vector is nonzero isotropic in $L^\perp$ or $L$, hence in $L$; there are $q^2-1$ choices. Its isotropic partner of pairing one in the full space can be chosen in $q^3$ ways (one free coordinate over $\F_{q^2}$ and a trace equation). For the rank-three negative block, choose index $2$ in $L\setminus0$, index $3$ of norm one in $L^\perp$, and index $4$ orthogonal to index $3$ and of pairing one with index $2$ and norm zero. This gives $(q^2-1)q^2(q+1)q=M_0$. This proves the third and fourth columns, using \eqref{eq:extremepoly} and the factor $q^{22}/((q+1)^2(q^2-1))$ of the original conjecture.

It remains to compute the center correction. In rank four the two even weights are $\beta=(-2,0,0,2)$ and $(0,0,0,0)$. The latter cannot represent a negative valuation entry. The former cannot represent a norm $\pi^{-1}$ at coordinate $3$, because its column lattice there is self-dual. The odd weights have zero center density by parity. This handles the three rows of the table with correction zero. In the four other rows the negative block is a hyperbolic pair $J=\{i,4\}$ with $i=2$ or $3$. The modular even source has dimension four with form $\pi^{-1}H$ where $H$ is unimodular. Let $L\subset P\subset Q=L^\perp$ be its isotropic line, isotropic plane and orthogonal hyperplane in the reduction. The weight $\beta$ imposes the flags $L,P,P,Q$. Choose the $i$th column in $P\setminus L$ in $q^2(q^2-1)$ ways. Its isotropic partner in $Q$ of pairing one can be chosen in $q^3$ ways. Both remaining columns are orthogonal to this nonsingular pair and lie in $L$ (because the radical of $Q$ is $L$).

The determinant of $\pi B$ has valuation two. Every sufficiently accurate solution of the integral Gram equation $X^*H X=\pi B$ therefore has determinant valuation one and has rank three modulo $\pi$. Its kernel in the remaining two coordinates must be an isotropic line for the unimodular form $B_{J^c}\bmod\pi$: the image of a lift of a kernel vector is divisible by $\pi$, so its norm in the form $\pi B_{J^c}$ is divisible by $\pi^2$. Conversely each such kernel line lifts to an isotropic line in the unimodular Hermitian plane over $\OO_F$ and extends to a hyperbolic basis. There are $q+1$ kernel lines and $q^2-1$ nonzero linear maps from the quotient line to $L$. Thus the total number of possible residue matrices of rank three with the necessary isotropic kernel is
\[
 \mathcal M=q^5(q^2-1)^2(q+1).
\]
For each such residue matrix choose an integral basis change on the remaining coordinates with last vector an exact isotropic lift of its kernel and the other vector an isotropic partner of pairing one. The basis change is unimodular; it only transports the fixed residue conditions. Write the transformed last column as $\pi z$, and divide it by $\pi$. The resulting Gram target is unimodular. At the residue level there are $q$ choices for $z$: after fixing the first three columns, the last column has prescribed pairing with the radical vector, zero pairings with the nonsingular pair, and zero norm. It varies by a trace-zero multiple of the radical vector. All these four-frames are invertible modulo $\pi$. For original precision $a+1$ in the equation for $\pi B$, the divided matrix has Gram constraints of precision $a+1$ in the first $3\times3$ block, $a$ in the six cross scalar coordinates, and $a-1$ in the last diagonal coordinate. The full Gram map is smooth there, so the volume for fixed first residue columns is
\[
 q^{-8}\,q\,q^{-32}\,q^{-9a-6(a-1)-(a-2)}.
\]
The initial factor $q^{-8}$ is the measure of scaling the four-entry last column by $\pi$. Multiplication by the original normalization $q^{16a}$ gives $q^{-31}$ for each residue matrix. Consequently
\begin{equation}\label{eq:extremecorr}
 W_{(-2,0,0,2)}(B;1)=q^{-26}(q^2-1)^2(q+1).
\end{equation}
Its defect index is $1$, with $c_1'(1)=-q/(q^2-1)$. The center correction in the normalized formula is therefore
\[
 \frac{q^{22}}{(q+1)^2(q^2-1)}\,\frac{q^5}{q^2-1}
 \cdot q^{-26}(q^2-1)^2(q+1)=\frac{q}{q+1}.
\]
Every row sums to $1$, which is the geometric value of Theorem~\ref{thm:extreme}. The ordinary common-locus and analytic flag invariance transport the result to arbitrary admissible matrices of that determinant valuation.
\end{proof}

\subsection{Simultaneous cancellation of a unimodular ladder}\label{sec:ladder}
The bounded-rank anchor of Subsection~\ref{sec:cyclic} reduces an ordinary common scheme but does not by itself compare derived products. We now give a stronger reduction on a substantial open-and-closed residue condition on the Gram matrix. This works at arbitrary determinant defect and reduces the whole corrected analytic expression, not just the main derivative. It uses a block of unit pairings rather than the individual norm-$0$ or norm-$(-1)$ pivots of \cite[Proposition 3.11]{CHLZ} (here these numbers refer to valuations). In particular the eliminated vectors may all have zero norm. The geometric argument uses the standard compatible full height-zero PEL moduli problem and its polarized quotients as in Subsection~\ref{sec:cyclic}; the analytic argument below is independent of the saturated-lattice expansion and the Fourier argument.

\subsubsection{Statement and Schur complement}
Retain the notation $N=2n$, $\alpha_i=2i-N-1$, $D=\pi B$, and the admissibility inequalities \eqref{eq:admissible}. In this section write $1\le k\le n-1$, $m=2k$, $N'=N-m=2n'$. Define the ordered index sets
\[
\begin{gathered}
 U_-=(2,\ldots,k+1),\quad U_+=(N-k+1,\ldots,N),\\
 U=U_-\cup U_+,\quad J=(1,k+2,\ldots,N-k).
\end{gathered}
\]
The order on $J$ is the inherited order, with first index $1$. Suppose
\begin{equation}\label{eq:laddercondition}
 D_U=D_{U,U}\in\operatorname{GL}_{m}(O_F).
\end{equation}
Define $C$ to be the Schur complement of $B_{U,U}$ in $B$:
\begin{equation}\label{eq:ladderSchur}
 C=B_{J,J}-B_{J,U}B_{U,U}^{-1}B_{U,J},\qquad
 D'=\pi C=D_{J,J}-D_{J,U}D_U^{-1}D_{U,J}.
\end{equation}
Because the $U_-\times U_-$ block of $D$ is zero modulo $\pi$, its cross block modulo $\pi$ is invertible if and only if $D_U$ is. By the triangular zero pattern, this is equivalent to the elementary test
\begin{equation}\label{eq:laddertest}
 \val(B_{i,N+2-i})=-1\quad (2\le i\le k+1).
\end{equation}
In particular the hypothesis can be tested without diagonalizing $B$. This is the unimodular ladder condition. No bound on the positive elementary divisors of $D'$ is imposed.

\begin{theorem}[Derived and analytic ladder cancellation]\label{thm:ladder}
For the geometric assertions assume (G1) and the projector and restriction comparison of (G3)(b) in the rank under consideration. Let $B$ be a nonsingular admissible Gram matrix of the indicated special-homomorphism space, satisfying \eqref{eq:laddercondition}. Set $C$ as in \eqref{eq:ladderSchur}. Write $\alpha'$ for the complete odd weight of rank $N'$, and use the full compatible height-zero moduli problems throughout. Then $C$ is admissible of the required determinant parity in rank $N'$, and has the same determinant defect as $B$. The common scheme of the $m$ special Cartier divisors indexed by $U$ alone is naturally isomorphic, after fixing the orthogonal framing identification, to the rank-$N'$ full odd-chain Rapoport--Zink space. These $m$ divisors form a regular sequence along that scheme, and the other special divisors restrict to exactly those for $C$. In particular the derived product, including all its higher Tor terms, is identified with the pushforward of the rank-$N'$ derived product. Thus
\begin{equation}\label{eq:laddergeom}
 \II_\alpha^{[(1,3,\ldots,N-1)]}(B)
 =\II_{\alpha'}^{[(1,3,\ldots,N'-1)]}(C).
\end{equation}
On the analytic side, the CHLZ normalized corrected expression satisfies
\begin{equation}\label{eq:ladderanalytic}
 \mathcal A_N(B)=\mathcal A_{N'}(C).
\end{equation}
More precisely the full normalized rational combinations agree:
\begin{equation}\label{eq:ladderfull}
 c_N\WW_\alpha(B;X)=c_{N'}\WW_{\alpha'}(C;X),\qquad
 c_{2a}=\frac{q^{6a^2-a}}{(q+1)^2(q^2-1)^{a-1}},
\end{equation}
where $\WW$ is the combination of Subsection~\ref{sec:iwahori} with coefficients from \eqref{eq:coeff}, and the arithmetic assertion only uses its first derivative at $1$, i.e. the coefficients of \cite[Theorem 4.2 and Conjecture 4.3]{CHLZ}. Hence the truth of the local identity on this locus is equivalent to the local identity for $C$. The assertion makes no assumption that either simultaneous intersection is zero-dimensional.
\end{theorem}

\subsubsection{Proof of the geometric cancellation}
Write $P=X_{N-1}$, $G=P^\vee$ with the conjugate action and complementary polarization, and $w_i=\lambda_Pv_i$, $u_i=\lambda_Gw_i=\pi v_i$ as in Subsection~\ref{sec:cyclic}. We impose only the $m$ cycles indexed by $U$, with no conditions on the residual vectors. Their lift conditions imply that the $w_i$ for $i\in U$ lift at $G$, and have Gram matrix $D_U$. The integral Gram inverse defines a self-adjoint idempotent and hence a polarized direct factor $\mathcal E^m$ on $G$, with the indicated basis. This follows also by diagonalizing the unimodular block and successively applying the single-type unit splitting of \cite[Propositions 3.8--3.9]{CHLZ}. Its complementary group has rank $N'$ and type $1$ at $G$ (signature $(1,N'-1)$). Equivalently the original group is
\[
 P=P_U\times P',\qquad P_U\simeq \mathcal E^m,
 \qquad \lambda_P=\pi\lambda_U^{\rm pr}\times\lambda_{P'},
\]
where $P'$ has type $N'-1$, and $\lambda_U^{\rm pr}$ is principal, with Gram matrix $D_U$ in the basis $u_i$. These statements include the compatible rational framing decomposition. The argument is valid over all nilpotent test bases, since the projection is integral, the Hom functor is rigid, and the splitting of an idempotent on a $p$-divisible group is functorial.

For each $j=0,\ldots,n-1$, let $H_j$ be the kernel of the map from $P$ to type $h_j=N-1-2j$. Then $H_j\subset\ker\lambda_P=P_U[\pi]\times\ker\lambda_{P'}$, of order $q^{2j}$. The negative lift at index $i$ requires $u_i(\mathcal E[\pi])\subset H_{i-1}$, by the same source-divisibility argument as Proposition~\ref{prop:finiteinc}. Therefore for $j\le k$, the flag is forced:
\[
 H_j=\bigoplus_{i=2}^{j+1}u_i(\mathcal E[\pi]).
\]
Indeed the right side is a direct sum of copies of a finite locally free group scheme, already of the required order. Equality of the subgroup schemes follows from equal ranks. Let $H_U$ be the subgroup at $j=k$. The Gram matrix on $U_-$ is zero modulo $\pi$, and the cross block is invertible modulo $\pi$. Thus $H_U$ is its own annihilator for the perfect alternating pairing on $P_U[\pi]$ induced by $\pi\lambda_U^{\rm pr}$. This statement is scheme-theoretic: the duality maps in the $u_i$ coordinates are given by the Gram matrix modulo $\pi$, not just by pairings of geometric points.

For $j\ge k$, admissibility of the polarized quotient makes $H_j$ isotropic for the polarization-kernel pairing. Because $H_U\subset H_j$, its projection to $P_U[\pi]$ is contained in $H_U$. Thus $H_j\subset H_U\times\ker\lambda_{P'}$. Dividing by the finite locally free subgroup $H_U$ gives a finite locally free subgroup $H'_{j-k}$ of $\ker\lambda_{P'}$. Conversely, $H_j$ is the full inverse image of this subgroup, so
\begin{equation}\label{eq:ladderH}
 H_j=H_U\times H'_{j-k}\quad(j\ge k).
\end{equation}
Here we use effective finite flat quotients (or the quotient factorization of the given isogeny); no splitting of a general extension of finite flat groups is being asserted. The full inverse image is a product because the ambient group is already a product. The quotient of the unit part at $j=k$ is principally polarized, and at subsequent stages is unchanged. The residual flags have order $q^{2(j-k)}$ and precisely the types $N'-1-2(j-k)$ of the smaller complete chain.

Conversely, from any smaller compatible framed chain construct the displayed forced flags and products. In the unit frame the first $j\le k$ quotient has map $Q_j=\operatorname{diag}(\pi I_j,I_{m-j})$. Its polarization matrix is $\pi(Q_j^{-1})^*D_UQ_j^{-1}$. It is integral by the upper-left zero pattern modulo $\pi$; its inverse multiplied by $\pi$ is $Q_jD_U^{-1}Q_j^*$, also integral. Its type is $m-2j$. At $j=k$ this is zero. The unit quotient is still a product of the fixed signature-$(0,1)$ factors, since the specified coordinates are quotients by their $[\pi]$-kernels. Hence its signature, compatibility, and the framing heights are correct. For every positive unit index $i\in U_+$, $j=N-i\le k-1$; the dual lift requires the first $j$ coordinates of the unit column $D_U e_i$ to be divisible by $\pi$. This follows from the inequalities $r+i\le N+1$ for $r=2,\ldots,j+1$. Therefore all imposed unit-only cycles hold over this reconstructed flag. The constructions commute with base change and are inverse. This proves the scheme assertion for the $m$ unit-only divisors without any residual lift conditions.

It remains to compare the other divisors on this smaller moduli space. Project each $v_i$ for $i\in J$ orthogonally to the residual space, obtaining $v'_i$ with Gram $C$. Its unit projection has coefficient column $c=D_U^{-1}D_{U,i}$. If $i=1$, all entries of $c$ are divisible by $\pi$, since the first column of $D$ vanishes modulo $\pi$. For every other residual index, $D_{U_-,i}$ vanishes modulo $\pi$ by the support inequality $r+i\le N+1$ for $r\in U_-$ and $i\le N-k$. Since the negative-negative block is zero and the cross block invertible modulo $\pi$, all coefficients of $c$ in $U_+$ are divisible by $\pi$. Therefore the strict lift at index $1$ is unaffected by the integral unit projection. For a remaining negative index $i\ge k+2$, its quotient level $j=i-1\ge k$ acts on the unit coordinates by $Q_k$: $Q_k\pi^{-1}c$ is integral. For a remaining positive index $i$, $j=N-i\ge k$; the unit component of $w_i$ has coordinates $D_Uc$, whose first $k$ entries are divisible by $\pi$, so it lifts through the dual unit quotient. In all cases the unit projection satisfies the relevant lift condition on the entire smaller moduli space. The equivalence of the remaining lift conditions is consequently an equality of closed subfunctors (not only a coincidence of reduced supports). Their residual indices, after deleting $U$, have exactly the types of the smaller complete odd weight: index $1$ remains at the largest type, all other residual indices decrease by $k$, and the type at $j\ge k$ becomes $N'-1-2(j-k)$.

The ambient complete-chain space is regular of formal dimension $N$ and the unit-only common scheme is regular of formal dimension $N'$. The $m=N-N'$ defining Cartier equations have height $m$ in every local ring along that common scheme, hence form a regular sequence. Their derived tensor product is the ordinary structure sheaf of the smaller space. Restricting the remaining Koszul factors gives the smaller derived product, as asserted. In particular possible excess intersection in the residual problem is not ignored. Taking Euler characteristics on the proper support gives \eqref{eq:laddergeom}. This part uses neither a general weighted derived-linear-invariance theorem nor an inference of derived equality from equality of ordinary final common schemes.

Finally, $D'$ is integral and $\val\det D'=\val\det D$ by the unit determinant of $D_U$. Thus the defects agree. Its first row vanishes modulo $\pi$. For two other residual indices $i,j$ whose new sum is at most $N'+1$ one has $i+j\le N+1$, and the two projection columns modulo $\pi$ are supported on $U_-$. Their pairing under $D_U$ is zero modulo $\pi$. Therefore the Schur complement still has the required zero pattern, proving admissibility and parity.

\subsubsection{Proof of the full analytic cancellation}
We include a direct count so that no previous analytic saturation identity is needed. In rank $N$ let $\beta$ range over the antisymmetric monotone-defect correction weights of \cite[Theorem 4.2]{CHLZ}, including $\alpha$. For its common parity $p\in\{0,1\}$ put $s=N-p$, $s'=N'-p$, and $f_i=(s+\beta_i)/2$. Thus $f_{N+1-i}=s-f_i$ and $f_i-f_{i-1}\in\{0,1\}$. After multiplying the stabilized Gram equation by $\pi$, the modular part has unimodular rank $s$, and the remaining block is $\pi$ times a unimodular form of rank $p+2r$, with $X=q^{-2r}$. Column $i$ is required to reduce into $F_{f_i}$ in a fixed complete self-dual flag of the modular residue space $V_s$. This is exactly Definition 2.1 of \cite{CHLZ} in modular coordinates; the stabilization coordinates are unrestricted integral coordinates.

The projection changes the $i$th column by integral combinations of earlier columns and $\pi$-multiples of later columns, as verified in the geometric proof. It and its inverse preserve the weighted domains for all these weights (indeed for every nondecreasing flag weight of that parity) and have determinant one. Thus we can count after orthogonalizing $J$ against $U$. The target form is the orthogonal sum of $D_U$ and $D'$, with the specified ordered positions.

For a nonzero density, the unit frame must embed isometrically into $V_s$ on reduction. Each pairing at $(i,N+2-i)$ for $i=2,\ldots,k+1$ is nonzero modulo $\pi$, so self-duality of the flag requires $f_i+f_{N+2-i}>s$. The symmetry formula for $f$ makes this equivalent to $f_i>f_{i-1}$. Thus
\begin{equation}\label{eq:ladderweights}
 f_i=f_1+i-1\quad (1\le i\le k+1)
\end{equation}
is necessary for nonzero density. All other weights vanish as entire polynomials, since the residue obstruction applies at every stabilization parameter. The surviving weights are in bijection with the smaller correction family: for $i\in J$ set
\[
 f'_1=f_1,\qquad f'_{i-k}=f_i-k\quad(k+2\le i\le N-k),\qquad
 \beta'_a=2f'_a-s'.
\]
One checks from symmetry and the zero-or-one increments that $f'_a$ has the same required properties in dimension $s'$; the inverse inserts $k$ strict increments at each end. The parity stays $p$, and the defect index is preserved, since $\beta'_{N'}=\beta_N-2k$. The weight $\alpha$ corresponds to $\alpha'$.

We now count the unit-frame choices for each surviving weight. Let $V_U\subset V_s$ denote the image of a fixed isometric embedding of the unimodular frame, and write $V_s=V_U\perp V'$. Let $A_t$ be the span of the first $t$ negative unit columns ($0\le t\le k$); these are isotropic and $A_k$ is maximal isotropic in $V_U$. The condition on all positive unit columns implies $F_{f_1}\subset V'$: all of them lie in $F_{s-f_1}$ and the negative unit columns are orthogonal to $F_{f_1}$ as well. The $k$ successive dimensions forced by \eqref{eq:ladderweights} give
\[
 F_{f_1+t}=F_{f_1}\oplus A_t\qquad(0\le t\le k).
\]
Below these steps the flag lies in $V'$, and above them, up to the maximal isotropic step, it is the direct sum of $A_k$ and an isotropic flag in $V'$. This follows by projecting along $V_U$, since the subspaces are orthogonal to $A_k$ and $A_k^{\perp,V_U}=A_k$. The upper-half steps follow by perpendicularity. Conversely every full self-dual flag in $V'$ inserts in this fashion, with the positive unit column constraints satisfied by the staircase zero pattern. The residual column constraints become exactly the $f'_a$ constraints in $V'$. This establishes the correspondence including repeated weights, not only the complete weight.

For dimension $s$, denote by $b(s)$ the order of a Borel subgroup of the finite unitary group, so $b(2a)=q^{a(2a-1)}(q^2-1)^a$ and $b(2a-1)=q^{(a-1)(2a-1)}(q^2-1)^{a-1}(q+1)$. The finite unitary group is transitive on isometric embeddings of a fixed nondegenerate frame, with stabilizer $\mathrm U(s',q)$, and on full isotropic flags. Counting pairs of embeddings and compatible full flags in both orders, the number of embeddings for a fixed flag is therefore
\[
 M_p=\frac{|\mathrm U(s,q)|}{|\mathrm U(s',q)|}
       \frac{|\mathrm U(s',q)|/b(s')}{|\mathrm U(s,q)|/b(s)}
     =\frac{b(s)}{b(s')}.
\]
This number is independent of the surviving weight and of the stabilization index.

At Gram precision $\pi^{a+1}$, lifting the unit frame with its residue choice costs measure $M_pq^{-2sm}q^{-am^2}$. The bottom block of the unit frame is unrestricted, and the modular Gram map has surjective differential at this independent nondegenerate frame. Hence every prescribed higher Gram residue is attained with the same measure, by successive lifting. For each such lifted frame, its span is an integral unimodular orthogonal summand; the perpendicular has Jordan type $H_{s'}\perp\pi H_{p+2r}$. Its modular flags are those just described. Cross pairings of each residual column with the unit frame require its $m$ unit coefficients to be divisible by $\pi^{a+1}$, costing $q^{-2mN'(a+1)}$. These coefficients do not affect any remaining Gram congruences or flag conditions. Orthogonal splitting is an integral change of basis and preserves coordinate Haar measure. Using the normalization $q^{aN^2}$ of the large count and $q^{a(N')^2}$ of the residual count gives the exact identity
\begin{equation}\label{eq:ladderW}
 W_\beta(B;X)=\frac{b(s)}{b(s')}
 q^{-2sN+2s'N'}W_{\beta'}(C;X)
\end{equation}
for every surviving weight. It holds at all stabilization indices by the count, or as a polynomial by interpolation. No general saturation expansion is needed.

The normalization of \cite[Conjecture 4.3]{CHLZ} is $c_N$ in \eqref{eq:ladderfull}. Direct substitution gives the rank-independent expressions
\[
 c_N q^{N(1-p)}q^{-2sN}b(s)=
 \begin{cases}
 q/(q+1),&p=1,\\
 (q-1)/(q+1),&p=0.
 \end{cases}
\]
The preserved defect indices and parity identify all correction coefficients after this normalization: in the first derivative the coefficients are $q^{N(1-p)}C_{0,i}$ with $C_{0,i}$ as in Definition 4.10 of \cite{CHLZ}, and in the full rational combination they are $q^{N(1-p)}$ times the same rational function of $i,X$. Summing \eqref{eq:ladderW} proves \eqref{eq:ladderfull} and differentiating gives \eqref{eq:ladderanalytic}. Equivalently the arithmetic reduction follows directly from the cited CHLZ correction constants, independently of whether one uses the full rational identity of the earlier sections.

\subsubsection{An all-defect two-generator consequence}
\begin{corollary}[A full two-generator family and its dual]\label{cor:laddertwo}
Assume the hypotheses of Theorem~\ref{thm:ladder} with $k=n-1$. Then the complete Iwahori conjecture holds for $B$ and its dual in the scope of the unramified maximal-parahoric theorem of \cite{Luo}. In fact
\[
 \II_\alpha(B)=\mathcal A_N(B)=\II_{(-1,1)}^{[(1)]}(C).
\]
Here $C$ is an arbitrary admissible residual rank-two Hermitian form of the required determinant parity. In particular, when $D'\in\pi\operatorname{Herm}_2(O_F)$, $L^\#/L$ has exactly two nonzero elementary divisors; their exponents may be arbitrarily large. No positivity or reducedness hypothesis on the residual special-cycle intersection is necessary.
\end{corollary}
\begin{proof}
The geometric and analytic reductions are given by Theorem~\ref{thm:ladder}. We explicitly compare the remaining rank-two formula with Luo, rather than assuming that the even-chain rank-two calculation in \cite[Section 5]{CHLZ} is already the odd single-type problem. In rank two, the weight $(-1,1)$ is the pair $(\mathcal Z,\mathcal Y)$ at type $1$. Its source lattice in the CHLZ coordinate domain is the dual of the type-$1$ integral vertex lattice, with Gram determinant valuation $-1$. In the correction weight $(0,0)$, the source has determinant valuation $-2$; the required column domain is the self-dual vertex lattice of type $0$. Passing from CHLZ coordinate Haar measure to the self-dual measure of \cite[Definition 3.1.1]{Luo} multiplies the two-column densities by $q^2$ and $q^4$ respectively; the stabilization lattice is self-dual and the matrix-variable measure is unchanged for the common unramified character. This is the same determinant-measure convention as \cite[Remark 3.4.6]{Luo}. In Luo's Definition 3.4.2 and Example 1.2.6 the mixed coefficient for rank two, $h=1$, $t=0$, is
\[
 \beta^{[1]}_{1,1}(0)=(-q)\frac{q^{-2}}{1-q^{-2}}=-\frac{q}{q^2-1}.
\]
The volume denominator is the self-dual density at $S^{[1]}_{1,1}=\operatorname{diag}(1,\pi^{-1})$ by his Lemma 3.4.3. The coordinate density at this matrix is $q^{-5}(q+1)^2$: in the modular line the second column has prescribed nonzero norm (there are $q+1$ choices), the first column has zero modular reduction, and the residual unit norm equation in the other line contributes $1+q^{-1}$ to $q^{-4}(q+1)$. Equivalently this is the normalization in CHLZ Conjecture 4.3. Hence Luo's Theorem 1.2.3 (Theorem 3.4.11 in version 2) for these two weights is precisely
\begin{equation}\label{eq:ladderbase}
 \II_{(-1,1)}^{[(1)]}(C)=
 \frac{q^5}{(q+1)^2}\left(W_{(-1,1)}'(C)+\frac{q^3}{q^2-1}W_{(0,0)}(C;1)\right)=\mathcal A_2(C).
\end{equation}
Here the prime denotes the negative $X$-derivative at $1$. The sign is positive in the displayed correction because $C_{0,1}=-q/(q^2-1)$. Combining proves the assertion. The dual locus follows by \cite[Lemma 3.12 and Theorem 4.2]{CHLZ}.
\end{proof}

\subsection{Single-pivot arithmetic comparison}\label{sec:typetwotransfer}
This section treats the rank-four single extremal pivot using a type-two forgetful map. We retain the strict unramified chain deformation equivalence, the natural obstruction conormals, the finite-flat quotient and framing conventions, and the local-model regularity inputs of the original PEL setting. In this section $q=p>2$.

For a nonsingular ordered ternary Hermitian matrix $Q$ with odd determinant valuation and integral $pQ$, let $J_b(Q)$, $b=0,1,2$, denote the arithmetic intersection on the rank-three type-two space with the first $3-b$ cycles of type $\mathcal Z$ and the last $b$ cycles of type $\mathcal Y$, with Gram matrix $Q$. Write $a_b^{[h]}(Q;X)$ for the corresponding weighted density polynomial in the self-dual measures of \cite[Definition 3.1.1]{Luo}; the type $h$ is $1$ or $2$. We use primes for $-\partial_X|_{X=1}$. Write $v_2$ for the volume of the type-two stabilizer in this normalization. Here $U(j,q)$ denotes the finite unitary group of a nonsingular $j$-space over $\F_{q^2}$, $H_j$ a unimodular Hermitian matrix of size $j$, and $\operatorname{Den}(A,Q)$ the ordinary representation density in the indicated integral Gram coordinates. The single correction coefficient for pure $\mathcal Z$ at type two is denoted by $\gamma=\beta_{3,0}^{[2]}(1)$.

We first take $Q$ integral. This restriction applies to the common center formula below. In Theorem~\ref{thm:rank4single} the Schur complement can have a nonintegral last norm. There we compare only the two center terms that differ at the second column, whose norm is integral. For instance $B=\operatorname{diag}(1,1,p^{-1},p^{-1})$ gives $Q=\operatorname{diag}(1,1,p^{-1})$.

We first verify all Haar factors and the correction coefficient. The rank-three type-two coordinate source lattice on the relaxed side has Gram $I_1\perp\pi^{-1}H_2$, with $H_2$ unimodular hyperbolic. The strict column lattice is obtained by multiplying both modular coordinates by $\pi$. The self-dual measure multiplies the coordinate density by $q^6$ (three columns, volume $q^2$ per column of the full relaxed lattice). The source for type one has one modular row, and the corresponding factor is $q^3$. On the strict side at type two, the density in the self-dual measure is consequently $q^{-6}\operatorname{Den}(I_{1+2r}\perp\pi I_2,Q)$, where $X=q^{-2r}$. For the strict side at type one it is $q^{-3}\operatorname{Den}(I_{2+2r}\perp\pi I_1,Q)$. These identities follow directly by scaling the modular rows of all three columns, and use the same matrix-coordinate and self-dual measures as \cite[Definition 2.1]{CHLZ} and \cite[Remark 3.4.6]{Luo}.

By \cite[Lemma 3.4.3]{Luo}, the volume $v_2$ is obtained by taking the pure strict density at the lattice with Gram $I_1\perp\pi I_2$. Split its norm-one vector off in the Gram count. The remaining two-column Gram equation is multiplied by $\pi$, contributing the factor $q^4$; the unimodular binary density is $q^{-4}|U(2,q)|$. The first norm-one vector contributes $(q+1)/q$ by the residue norm count and smooth lifting. Thus
\begin{equation}\label{eq:ternaryvol2}
 v_2=q^{-6}(1+q^{-1})|U(2,q)|
     =q^{-6}(q+1)^2(q^2-1).
\end{equation}
At type one and at the center the modular residue space is a nonsingular line. Since $Q$ is integral, the equation after multiplication by $\pi$ forces every column's modular reduction to have norm zero, hence to vanish. The strict and relaxed column choices therefore impose exactly the same condition, even at sufficiently high congruence precision. In particular
\begin{equation}\label{eq:ternarycommoncenter}
 a_b^{[1]}(Q;1)=R(Q):=q^{-3}\operatorname{Den}(I_2\perp\pi I_1,Q),\qquad b=0,1,2.
\end{equation}
The known maximal-parahoric identity, with the coefficient relation of \cite[Definition 3.4.2]{Luo}, is now
\begin{equation}\label{eq:ternaryluo}
 (a_b^{[2]})'(Q)=v_2J_b(Q)+(-q)^b\gamma R(Q).
\end{equation}
For completeness, compute $\gamma$ independently in rank three. In its defining vanishing condition take $Q_0=I_2\perp\pi I_1$. Splitting the two norm-one vectors at type one gives $R(Q_0)=q^{-3}(q+1)q^{-4}|U(2,q)|=v_2$. At type two put $u=1+2r$. For $r\ge1$, the two norm-one vectors in the strict-side source $I_u\perp\pi I_2$ give the smooth-frame factor $(1+X/q)(1-X)$. The remaining vector has norm $\pi$ in $I_{u-2}\perp\pi I_2$. Its normalized density is
\[
 (1+qX)(1-q^2X)+q^3X^2(1-q^{-2}).
\]
Indeed nonzero isotropic reduction in $I_{u-2}$ gives the first product by the finite norm count, including zero when $u-2=1$. If that reduction is zero, dividing the unimodular coordinates by $\pi$ and the Gram equation by $\pi$ gives $q^{1-2(u-2)}$ times the unit-norm density $1-q^{-2}$ in the unimodular binary block. The formula holds at every sufficiently large $r$ and hence as a polynomial. Its value at $X=1$ is $1-q^2$. Differentiation of the frame factor gives
\[
 (a_0^{[2]})'(Q_0)=q^{-6}(1+q^{-1})(1-q^2).
\]
The defining vanishing condition of \cite[Proposition 3.4.1]{Luo}, using only the single index $h=1$, consequently yields
\begin{equation}\label{eq:ternarygamma}
 \gamma=-\frac1{q(q+1)}.
\end{equation}

\begin{proposition}[Annihilation of lower-dimensional coefficient errors]\label{prop:ternarycoeff}
Let $X$ be a locally Noetherian formal scheme over a complete discrete valuation ring. Let $M$ be a coherent sheaf and $D_1,\ldots,D_r$ effective Cartier divisors, with $\dim\operatorname{Supp}M<r$ in the algebraic affine-ring dimension convention of Subsection~\ref{sec:transfer}. Suppose the scheme defined by $I+\operatorname{Ann}M$, where $I$ is the sum of the divisor ideals, is an ordinary proper vertical scheme. Let $Z$ be this scheme or an ordinary proper vertical scheme containing its underlying support (using coherent devissage in the latter case). Then the supported alternating homology class of
\[
 M\tensor\bigotimes_{i=1}^{r}\OO_{D_i}
\]
vanishes in $G_0(Z)_{\Q}$. In particular its Euler characteristic is zero. The conclusion also holds for finite differences of such coefficient classes, including bounded coherent complexes with cohomology of support dimension less than $r$.
\end{proposition}
\begin{proof}
The assertion is local for the construction of the normal cone, with the final class taken on the proper ordinary support. Let $I$ be the ideal generated by the divisor equations. Complete along $I$ on affine charts; this does not change the $I$-annihilated Koszul homology or the graded module $\operatorname{gr}_I M$. Filter the coefficient Koszul complex in degree $-j$ by $I^{\max(a-j,0)}M$ tensored with the exterior power of the divisor bundle. As in the proof of Theorem~\ref{thm:cone}, the associated graded is the zero-section Koszul complex with coefficient $\operatorname{gr}_I M$ on the rank-$r$ vector bundle over the common ordinary support. The same convergence argument applies: its graded homology is finitely generated and killed by the positive-degree ideal, so only finitely many internal degrees survive. The associated graded module is coherent on that vector bundle and its support has dimension at most $\dim\operatorname{Supp}M$. The latter is the standard associated-graded dimension bound, applied on each affine chart to a finite module (or by passing to the normal cone of its annihilator quotient). All constructions commute with localization and glue. After devissage along the uniformizer and algebraic Riemann--Roch, the rank-$r$ zero-section Gysin lowers Chow dimension by $r$, so every component vanishes. The rational Riemann--Roch isomorphism then gives zero in the supported coherent group. Additivity and the cohomology filtration give the complex version. This proof requires an ordinary final support but not an ordinary intermediate formal divisor.
\end{proof}

\subsubsection{The type-two forgetful map and its vertical branches}
For $r\ge2$ set $X=\NN_r^{[(2)]}$, $Y=\NN_r^{[(0,2)]}$ and let $g:Y\to X$ forget type zero. Suppress the fixed source factor $\NN^0$. Let $P$ be the type-two group, $\lambda:P\to P^\vee$ its polarization, and $\lambda'$ its complementary map. The conjugated action on the dual is understood. On $Y$ the principal quotient $P_0$ has isogeny $\gamma:P\to P_0$ and $\eta=\gamma^\vee\lambda_0:P_0\to P^\vee$, so $\eta\gamma=\lambda$. Put $\delta=\lambda'\eta$, with $\delta\gamma=[p]$ and $\gamma\delta=[p]$. The quotient kernel $L=\ker\gamma$ is maximal isotropic in $K=\ker\lambda$, of orders $p^2$ and $p^4$, respectively.

\begin{theorem}[Type-two finite flatness in every rank]\label{thm:type2finite}
Under the compatible quotient, framing and local-model hypotheses of (G1) for these two spaces, the forgetful map $g$ is finite locally free of degree $p+1$ for all $r\ge2$.
\end{theorem}
\begin{proof}
Projectivity and the generic degree $p+1$ follow from Lemma~\ref{lem:insert}: in characteristic zero the choices are isotropic lines in a nondegenerate Hermitian plane. We prove quasi-finiteness. Over an algebraically closed characteristic-$p$ field use covariant Dieudonn\'e theory, with $t$ the distinguished rank-one Lie character and $s$ the other character. The two character dimensions of $K$ are $2,2$, and those of an admissible $L$ are $1,1$: component colengths of isogenies between equal-signature groups are equal by the signature formula for $M_i/V M_{1-i}$, and their sums are the isogeny heights. In the two $r$-dimensional components of $P[p]$, $V:M_s/pM_s\to M_t/pM_t$ has rank $r-1$ by the signature. Thus its restriction $V_s:K_s\to K_t$ has rank at least one. The perfect alternating kernel pairing pairs opposite characters; by adjointness the corresponding $F_s$ has the same rank.

A balanced maximal isotropic subgroup is determined by a line $L_s$ in $K_s$, the other line being $L_t=L_s^\perp$ in $K_t$. For a generator $x$ of $L_s$, $F$-stability requires $\langle x,F_s x\rangle=0$. This is a nonzero homogeneous polynomial of degree $p+1$ on $\mathbb P(K_s)$: the coefficient matrix is the product of an invertible pairing matrix and the nonzero matrix of $F_s$, and the four monomials $x_i x_j^p$ are distinct. The remaining $F,V$ conditions can only restrict these finitely many choices. Each admissible subgroup determines its quotient and framing uniquely. This proves finite geometric fibers. The projective algebraization over a complete affine chart $\operatorname{Spf}A$ is also quasi-finite: the image of the non-quasi-finite locus is closed by properness, and any nonempty such closed set meets the defining fiber, since the ideal of definition is in the Jacobson radical. Thus the algebraization is finite. Regularity and equal formal algebraic dimension $r$ of source and target give flatness by miracle flatness, first at the formal closed points and then for the finite modules on the algebraized charts. The rank is the characteristic-zero degree from Lemma~\ref{lem:insert}. No scheme-valued classification of finite subgroups by Dieudonn\'e lines over nonreduced rings is used.
\end{proof}

We need the reduced special fiber in the algebraic affine-ring sense, not just reducedness of the basic locus. The signed chain on $Y$ is $P,P_0,P^\vee$, with distinguished-component arrows of step sizes $1,1,r-2$ (omit a repeated vertex when $r=2$). The standard split rank-one quotient local model is semistable for any such partial chain. Here is an explicit local verification. Each arrow scales a disjoint coordinate block by $p$ and leaves the other coordinates unchanged. At a special point delete intermediate vertices along runs of invertible quotient-line maps: the omitted quotient is uniquely recovered by composition to the next retained quotient, which is surjective in a neighborhood. The remaining arrows scale disjoint larger blocks $C_i$ and are all active at the point. The quotient row $l_{i+1}$ has a unit pivot in $C_i$, normalized to 1, since modulo $p$ it is supported in that block. In the relations $l_{i+1}A_i=a_i l_i$, for a coordinate in $C_i$ its value in row $i+1$ is free (apart from the pivot); subsequent rows multiply it successively by the intervening $a_j$ with $j\ne i$. The last relation on that coordinate is $p l_{i+1,c}=(\prod_j a_j)l_{i+1,c}$. The pivot imposes exactly $\prod_j a_j=p$. Thus the chart is an open of this semistable hypersurface, with $r-\#\{i\}$ additional free coordinates. It is flat and consequently equals the local flat closure. The usual smooth frame diagram transfers reducedness and the Lie arrow scalars to $Y$. Faithful flatness of $g$ implies that $X$ has reduced special fiber as well. In particular at height-one primes over $p$ the valuation of $p$ is one, and on $Y$ exactly one of the signed Lie scalars is nonunit, their product being $p$.

\begin{lemma}[Degree-one active branch in codimension one]\label{lem:type2branch}
At a height-one prime over $p$ on an algebraized regular chart of $X$, the residue branches of the finite algebra of $g$ have the following properties. If the distinguished Lie map of $\lambda$ vanishes in the residue field, there is exactly one branch where that of $\gamma$ vanishes, and its residue degree is one. All other branches have total residue degree $p$. If the Lie map of $\lambda$ is a unit, both factor Lie maps of $\gamma,\eta$ are units on every branch.
\end{lemma}
\begin{proof}
The finite-level groups, quotient functor and coherent Lie maps algebraize on the complete affine charts as in Lemma~\ref{lem:insert}. In characteristic $p$ their Hodge and Lie maps agree with those of the algebraized $p$-divisible groups by completion (the Lie of the $p$-torsion equals that of the group there). We may thus work over an algebraic closure of the residue field of the indicated DVR, using the actual quotient incidence of finite groups.

Write $M\subset M^\lambda$ for the lattices of the polarized isogeny, identified in the rational module, with $pM^\lambda\subset M$. The components of $K$ in $P[p]$ are $pM_i^\lambda/pM_i$. The length of $M_t/V M_s$ is one, whereas that of $V M_s^\lambda/V M_s$ is two. The Lie map of $\lambda$ is zero exactly when $M_t\subset V M_s^\lambda$. The rank of $V_s$ on $K$ is
\[
 \operatorname{length}((V M_s^\lambda+M_t)/M_t)
 =2-\operatorname{length}((V M_s^\lambda\cap M_t)/V M_s),
\]
so the zero-Lie condition is equivalent to rank one. For a balanced quotient $M\subset M^L$, of colength one on each component, the Lie map of $\gamma$ vanishes exactly when $M_t=V M_s^L$, or equivalently $V_s(L_s)=0$. Thus in the zero-Lie case the only possible character lines are $L_s=\ker V_s$, $L_t=L_s^\perp$. They do give a subgroup: $V_s$ kills $L_s$, adjointness gives $F_s(L_s)\subset L_t$, $VF=0$ gives $F_t(L_t)\subset L_s$, and adjointness gives the last $V_t$ inclusion. Maximal isotropy gives the principal quotient, and balance gives the required signature by component colengths. This proves uniqueness and existence on geometric points.

It is essential to compute the scheme multiplicity of this branch. Each residue prime of the finite algebra over the height-one localization is a height-one prime on $Y$ (finite flatness), and $p$ has valuation one there. If $\gamma$ has zero Lie scalar, the two other signed arrows have unit Lie scalars, including the complementary map at the repeated-vertex case. In particular the Lie map of $\delta=\lambda'\eta$ is invertible. In the geometric residue crystals $\delta_t$ has rank one, and its composition to the distinguished Lie quotient of $P$ is onto. Hold $P$ fixed over split dual numbers. The crystal property makes the homomorphism matrices constant on this thickening. Compatibility with $\delta_t$ requires the deformed Hodge hyperplane of $P_0$ to lie in the fixed kernel of the composite to the Lie quotient of $P$, a hyperplane of rank $r-1$. Equality of the direct summands fixes that filtration; principal polarization fixes the other filtration. Grothendieck--Messing and rigidity leave no relative tangent directions. The same test applies to the algebraized finite-subgroup quotient functor at these geometric points. This uses only the $p$-divisible-group lattice Lie formula, not a quotient formula for the Lie functor of arbitrary finite groups.

The unique active geometric point of the finite residue fiber is therefore reduced of length one over the algebraic closure. Its residue degree is one, as a higher separable degree gives multiple points and a higher inseparable degree gives a nonreduced geometric point. Since the algebraic special fibers are reduced, the total residue degrees sum to the finite flat degree $p+1$. The other degrees sum to $p$. If the base Lie map is a unit, both factor maps are units by composition. The argument concerns vertical generic points only; it does not assert unramifiedness at special-fiber crossings.
\end{proof}

\subsubsection{Exact interpolation of the divisorial coefficients}
Fix a nonzero special vector $v$ of integral norm. Let $D=\mathcal Z_2(v)$ and $E=\mathcal Y_2(v)$ on $X$, and $C=\mathcal Z_0(v)$ on $Y$. The lift inclusions are $g^{-1}D\subset C\subset g^{-1}E$; all pulled-back Cartier divisors are Cartier by flatness. On $E$ the actual maps $w=\lambda v:\EE\to P^\vee$ and $u=\lambda'w=pv:\EE\to P$ exist. The strict condition is that $u$ kill $\EE[p]$; the intermediate condition is $u(\EE[p])\subset L$, by source divisibility (Proposition~\ref{prop:finiteinc}). These are equations of finite group schemes, including on nonreduced bases. The image is isotropic for the kernel pairing on $K$. Indeed the pairing on $K$ is computed by lifting its second entry through $\lambda':P^\vee[p]\to K$ and using the perfect Cartier pairing of $P[p]$ and $P^\vee[p]$; its kernel is annihilated in this pairing. For entries $u(a),u(b)$ use the lift $w(b)$. Functoriality gives the source pairing of $a$ with $u^\vee w(b)$, which is trivial because $u^\vee w$, under the source principal polarization, is $p h(v,v)$ by rigidity. This works on the entire relaxed lift scheme.

\begin{theorem}[Codimension-one interpolation, including vertical multiplicities]\label{thm:type2cycle}
Assume the local geometric comparisons of (G1) and (G3)(c) in the given rank. At every height-one prime $\mathfrak p$ of an algebraized affine chart with coordinate ring $A$ of $X$,
\begin{equation}\label{eq:type2cycle}
 \operatorname{length}_{A_{\mathfrak p}}(g_*\OO_C)_{\mathfrak p}
 =\operatorname{length}_{A_{\mathfrak p}}(\OO_E)_{\mathfrak p}
 +p\operatorname{length}_{A_{\mathfrak p}}(\OO_D)_{\mathfrak p}.
\end{equation}
In particular the ordinary divisorial cycles on these charts satisfy $g_*[C]=[E]+p[D]$.
\end{theorem}
\begin{proof}
Work over the DVR at $\mathfrak p$ and let $d,e$ be the respective lengths of $D,E$, with $0\le d\le e$. If $e=0$ the assertion is immediate. When $p$ is invertible the groups over the Artin thickening $E$ are finite etale, so maps and subgroup conditions are determined by the reduction with its descent data. If $d>0$, the map $u|_{\EE[p]}$ is zero on the residue fiber, hence throughout the thickening; then $D=E$ and $C=g^{-1}E$ here, of pushforward length $(p+1)e$. If $d=0$, the nonzero image of the etale $\F_{p^2}$-line is a line, isotropic by the pairing argument above. It is the unique quotient kernel on the whole thickening, so $C\simeq E$ and the length is $e$. Notice that multiplication by $p$ on a $p$-divisible group has not been treated as an isomorphism in characteristic zero.

At a vertical prime, all the residue branches of the finite algebra are DVRs in which $p$ has valuation one. Let $c_j$ be the coefficient of $C$ on branch $j$, with residue degree $f_j$. The pullback coefficients of $D,E$ are $d,e$ on every branch, and the pushforward length is $\sum_j f_j c_j$. If $d>0$, every branch is on the strict lift locus. The natural conormal comparison (Theorem~\ref{thm:crossrestriction}) identifies the ratio of local relaxed and strict equations on the strict divisor, up to a unit, with the scalar of the corresponding Lie map. Thus a unit scalar at a branch implies equality of the two coefficients there. If the base Lie map of $\lambda$ is a unit, both factor scalars are units, giving $d=c_j=e$. Otherwise Lemma~\ref{lem:type2branch} gives one degree-one branch with $\gamma$ active and $\eta$ a unit, hence $c_j=e$; all other branches have $\gamma$ a unit and $c_j=d$, with residue degrees summing to $p$. In either case the length is $e+pd$.

Suppose finally $d=0<e$. The image $U$ of $u|_{\EE[p]}$ at a geometric residue point is nonzero. The covariant Dieudonn\'e module of the canonical rank-one CM source killed by $p$ has two character lines, both $F,V$ nonzero from $s$ to $t$, zero in the reverse direction (the source signature is complementary to that of the distinguished Lie line). Consequently $U$ is either the full balanced image or the simple quotient on character $s$.

In the full case the map of source $p$-torsion is a closed immersion on the geometric residue fiber. Surjectivity on the finite Hopf algebras extends by Nakayama to the entire Artin thickening $E$; hence the image is finite locally free of order $p^2$, with isotropy established above. Its polarized quotient has the required signature on the residue fiber by balance, and over the thickening by the locally free Lie eigenspace ranks. It is the unique qualifying kernel on any test scheme by equality of finite locally free ranks. The exact quotient functor gives $C\simeq E$ over this localization, including its nilpotents, of length $e$.

In the simple case $U_s$ lies in $\ker V_s$, forcing rank one of $V_s$ and hence the zero base Lie map by Lemma~\ref{lem:type2branch}. The only balanced isotropic kernel containing $U$ has $L_s=U_s$, $L_t=U_s^\perp$, precisely the active degree-one branch. It is admissible by the same lemma. Thus $C$ contains that geometric point and no other branch. On it $\eta$ is a unit, so the conormal comparison on $C$ identifies its coefficient with $e$; the pushforward length is $e$. This completes the proof. All the incidence and conormal equalities are equalities of coherent equations on the indicated algebraizations, by the complete finite Hopf-algebra and projective formal-functions constructions. In particular neither the thickening in the full-image case nor the residue degree in the simple-image case is inferred from a mere count of geometric points.
\end{proof}

\subsubsection{From leading cycles to actual supported intersections}
An equality of divisorial coefficients on affine algebraizations does not by itself imply a global relation in filtered coherent $G$-theory on a formal scheme. The following normal-cone comparison avoids this problem.

\begin{lemma}[Local leading-cycle comparison for a top Cartier product]\label{lem:leadingcone}
Let $X$ be a locally Noetherian formal scheme with excellent affine coordinate rings of dimension at most $r$, let $E$ be a Cartier divisor, and let $M_i$ be finitely many coherent sheaves annihilated by its ideal. Suppose that on every affine algebraization the sum of the $(r-1)$-dimensional leading cycles of $M_i$, with rational coefficients $b_i$, is zero. If $D_1,\ldots,D_{r-1}$ are Cartier divisors whose common scheme on $E$ is ordinary proper vertical, then
\[
 \sum_i b_i\left[M_i\tensor\bigotimes_{j=1}^{r-1}\OO_{D_j}\right]=0
\]
in rational coherent $G$-theory supported on that final common scheme. In particular the corresponding sum of Euler characteristics is zero.
\end{lemma}
\begin{proof}
Let $I$ be the ideal of the remaining divisor equations on $E$, and $Z$ their common scheme there. The normal cone $\operatorname{Spec}\operatorname{gr}_I\OO_E$ is an ordinary scheme over $Z$, embedded by the equations into the rank-$(r-1)$ vector bundle of divisor generators. The associated graded coefficient modules glue on this cone. Its dimension, and hence the support dimension of each graded module, is at most $r-1$.

We show cancellation of their leading cycles, locally on this \emph{ordinary} cone. On an algebraized affine chart of $E$, the leading-cycle hypothesis implies that the linear combination of module classes is in the dimension-$(r-2)$ filtration of ordinary $G_0$, by ordinary coherent devissage at the maximal-dimensional components. The specialization map of ordinary coherent $G$-theory sends a module $M$ to $\operatorname{gr}_I M$. To see additivity, use the extended Rees ring $A_E[t,I/t]\subset A_E[t,t^{-1}]$ of the chart ring $A_E$ of $E$. A finite module extends from $t\ne0$ by its extended Rees module, on which $t$ is a nonzerodivisor; its specialization at $t=0$ is $\operatorname{gr}_I M$. This specialization is a homomorphism: the ordinary localization sequence lifts classes from the open $t\ne0$, and the zero-fiber Cartier Gysin kills the ambiguity of a class supported on $t=0$, by its trivial normal line and the two-term resolution of that fiber. The normal-cone dimension bound applied to finite modules gives $\dim\operatorname{Supp}\operatorname{gr}_I M\le\dim\operatorname{Supp}M$. Thus the specialized combination is in the dimension-$(r-2)$ filtration locally. Since the ordinary cone itself has dimension at most $r-1$, its top cycle is an additive map on coherent classes given by generic lengths at the top-dimensional primes. The leading cycles of the graded coefficients therefore cancel on each chart and hence on the glued cone. This argument does not require gluing local $G$-theory identities on the formal ambient space.

The filtered coefficient Koszul argument of Proposition~\ref{prop:ternarycoeff} identifies the desired supported product with the rank-$(r-1)$ zero-section Gysin of the sum of the graded coefficients. Devissage along the uniformizer reduces to ordinary schemes over the residue field and preserves leading cycles. The leading-cycle cancellation means the Riemann--Roch class of the combination on the vector bundle has only components of dimension at most $r-2$. The Chow zero-section Gysin of rank $r-1$ kills these, including after the Todd factors in the Riemann--Roch formula. The rational Riemann--Roch isomorphism on $Z$ proves the supported equality.
\end{proof}

\begin{theorem}[Geometric interpolation at level $(0,2)$ in every rank]\label{thm:type2interpolation}
Let $v$ have integral norm and let $v_1,\ldots,v_{r-1},v$ be a nonsingular special-homomorphism tuple. For each $j$ choose $D_j$ of type $\mathcal Z_2(v_j)$ or $\mathcal Y_2(v_j)$ on $X$, and put $P=\bigotimes_j^{\mathbf L}\OO_{D_j}$. Then
\begin{equation}\label{eq:type2interpolation}
 \begin{split}
 \chi_Y\left(Lg^*P\tensor\OO_{\mathcal Z_0(v)}\right)
 &=\chi_X\left(P\tensor\OO_{\mathcal Y_2(v)}\right)\\
 &\quad+p\,\chi_X\left(P\tensor\OO_{\mathcal Z_2(v)}\right).
 \end{split}
\end{equation}
In fact the supported alternating classes after pushforward agree rationally on the common relaxed support. In the scope of \cite[Theorem 3.4.11]{Luo}, this expresses the actual mixed-level intersection by two known maximal-parahoric intersections. No bound on determinant defect or the number of discriminant generators is imposed.
\end{theorem}
\begin{proof}
Since $g$ is finite, $Rg_*\OO_C=g_*\OO_C$. This coefficient is annihilated by the ideal of $E$ because the lift condition factors through $E$. Use the derived projection formula. The three coefficients $g_*\OO_C$, $\OO_E$, $\OO_D$ have algebraic support dimension at most $r-1$ and their leading cycles cancel with coefficients $1,-1,-p$ by Theorem~\ref{thm:type2cycle}. The common relaxed support is proper ordinary vertical by Lemma~\ref{lem:properfull} for the nonsingular tuple. Apply Lemma~\ref{lem:leadingcone}. This proves the identity without assuming a reduced or expected-dimensional common scheme.
\end{proof}

\subsubsection{The complete rank-four identity on a single-pivot locus}
Write $J_b(Q)$ as calculated above, now allowing any nonsingular ternary Gram matrix of the required determinant class, not necessarily integral in every entry; its indicated ordered $\mathcal Z,\mathcal Y$ types are unchanged.

\begin{theorem}[Single extremal pivot in rank four]\label{thm:rank4single}
Assume (G1) and (G3)(c). Let $B$ be an admissible rank-four Hermitian Gram matrix for the complete odd chain in the required even determinant class. Suppose $\val B_{33}=-1$. Set $J=\{1,2,4\}$, in that order, and let $Q=B_{J,J}-B_{J,3}B_{33}^{-1}B_{3,J}$. Then in the scope of the compatible PEL and natural conormal inputs of this section and the maximal-parahoric theorem of \cite{Luo}, for $F_0=\Q_p$, $q=p>2$,
\begin{equation}\label{eq:rank4single}
 \boxed{\II_{(-3,-1,1,3)}^{[(1,3)]}(B)=\mathcal A_4(B)=J_2(Q)+qJ_1(Q).}
\end{equation}
By balanced duality the complete rank-four formula also holds whenever $\val B_{11}=0$, without requiring the other pivot. If admissibility fails both sides vanish by Proposition~\ref{prop:vanish}. This is an all-defect result and does not require a zero-dimensional ordinary intersection.
\end{theorem}
\begin{proof}
The allowed column operations of Proposition~\ref{prop:unitpivot} make column 3 orthogonal to the others, preserving all required lift and density domains (or use Theorem~\ref{thm:flag}). Indeed the projection coefficients for columns 1,2 are divisible by $\pi$ by admissibility, and that for column 4 is integral. Scale the pivot norm to $\pi^{-1}$. The residual $Q$ is nonsingular of odd determinant valuation; its second diagonal entry is integral because the Schur correction there is integral. Splitting the norm-valuation $-1$ factor of minimal positive type $1$ by \cite[Propositions 3.8--3.11]{CHLZ} leaves $(\mathcal Z_2(v_1),\mathcal Z_0(v_2),\mathcal Y_2(v_3))$ on $\NN_3^{[(0,2)]}$. The norm of $v_2$ is integral. Theorem~\ref{thm:type2interpolation} evaluates the actual intersection as $J_2(Q)+qJ_1(Q)$.

For the analytic comparison on this larger locus, take the stable Gram congruence for $\pi B$ with modular dimension three and lower block of dimension $1+2a$, $X=q^{-2a}$. The flag dimensions are $(0,1,2,3)$. The unit pivot column 3 has norm one in the orthogonal complement of the fixed first isotropic line $F_1$; it has $M=q^2(q+1)$ residue choices. Orthogonal splitting of this unimodular frame leaves a nondegenerate modular plane containing $F_1$, with the same lower block. At precision $\pi^{b+1}$ the frame contributes $M q^{-6}q^{-b}$, by smoothness of the norm equation. The three residual cross coefficients cost $q^{-6(b+1)}$. After the normalizations $q^{16b}$ and $q^{9b}$, the factor outside the residual coordinate density is $M q^{-12}$. The residual conditions are $x_1=0$, $x_2\in F_1$, $x_3$ unrestricted in the plane, where $x_i$ denote modular residues. The norm integrality of column 2 forces $x_2$ isotropic. Average over the $q+1$ isotropic lines: their number containing $x_2$ is $1+q\mathbf1_{x_2=0}$. Thus the residual coordinate density is
\[
 \frac{a_2^{[2]}(Q;X)+q a_1^{[2]}(Q;X)}{q^6(q+1)},
\]
where $q^6$ is the conversion to the self-dual Haar measure in this section. This flag average does not require the third residual norm to be integral. The splitting is an integral change of basis preserving the modular residue domains. Multiplication by $C_4=q^{22}/((q+1)^2(q^2-1))$ and the value of $v_2$ in \eqref{eq:ternaryvol2} give the exact polynomial identity
\begin{equation}\label{eq:rank4singlepoly}
 C_4 W_{\alpha_4}(B;X)=v_2^{-1}\bigl(a_2^{[2]}(Q;X)+q a_1^{[2]}(Q;X)\bigr).
\end{equation}
Every even correction has zero weight at column 3 and hence cannot represent its norm $\pi^{-1}$; odd center weights vanish by parity. For the rank-three type-one center source the modular residue space is an anisotropic line. The integral norm of the second column forces its modular reduction to vanish, so the center densities for $b=1,2$ coincide, even if $Q$ is not integral everywhere: they differ only by the relaxed versus strict condition on that column. The correction constants in \cite[Definition 3.4.2(2)]{Luo} v2 are $-q\gamma$ and $q^2\gamma$, respectively, with $\gamma$ as calculated above; these cancel in \eqref{eq:rank4singlepoly}. The negative derivative at one and \cite[Theorem 3.4.11]{Luo} give $J_2+qJ_1$. Finally the balanced dual matrix has $(3,3)$-entry $\pi^{-1}B_{11}$, so both established dualities transport the result to the other single-pivot locus.
\end{proof}

\section{Horizontal cancellation and deep Fourier support}\label{sec:fourier}
\subsection{Proper corank-one partial supports}\label{sec:actualDefect}
We retain the compatibility of the PEL embeddings, quotient and framing maps and the hyperspecial generic-fiber results invoked in the following proof.

\subsubsection{A hyperspecial descent of corank-one properness}
\noindent\textit{Scope of the verification.}
In this subsection we use the finite flatness statement of Theorem~\ref{thm:type2finite} in rank $r+1$. Its degree and faithful flatness suffice for descent. The codimension-one branch and multiplicity assertions in (G3)(c) play no role here. If (G2) is given directly, the Fourier argument can start with Subsection~\ref{sec:virtualCurvesSharp}.

Let $r\ge2$ and let $M$ be a nondegenerate rank-$(r-1)$ lattice in the rational special-homomorphism space of the type-one space $G=\NN_r^{[(1)]}$. Write $S_1(M)$ for the ordinary formal common scheme of the strict type-one lift conditions for a basis of $M$. If $M$ is nonintegral this scheme is empty. The duality convention is the same as in Subsection~\ref{sec:cyclic}; in particular the special-homomorphism space is the one determined by the framing, not the nearby Tate space.

\begin{proposition}[Corank-one properness at type one]\label{prop:partialTypeOne}
In the stated geometric setting $S_1(M)$ is a proper locally Noetherian $p$-adic formal scheme over $\operatorname{Spf}R$. Its rigid generic fiber is a finite reduced space over $K=\operatorname{Frac}(R)$ (possibly empty). The conclusion is independent of the determinant defect and does not presume expected dimension for the vertical part.
\end{proposition}
\begin{proof}
Adjoin a fixed canonical complementary-signature summand $\EE$ with polarization $p\lambda_{\EE}$ to the universal type-one group, and use the product framing. This gives a type-two group of rank $r+1$. Write $e$ for the coordinate inclusion of this summand, whose norm is $p$, and $v_*=p^{-1}e$, of norm $p^{-1}$. The product construction identifies the type-one moduli problem with the special divisor $\mathcal Y_2(v_*)$ in $\NN_{r+1}^{[(2)]}$: on the complementary polarized dual the lift of $\lambda v_*$ has norm one, so the integral Gram projector splits its canonical principally polarized summand. Undoing duality gives the indicated $p$-modular summand and the type-one complement. The fixed framing at the summand and the induced framing at the complement give inverse constructions. This is the unit splitting of \cite[Propositions 3.8--3.9]{CHLZ}, in the compatible full moduli convention. In particular $S_1(M)$ is realized as a closed formal subscheme of $\NN_{r+1}^{[(2)]}$: impose this $\mathcal Y$ condition and the $\mathcal Z_2$ conditions for the original $r-1$ vectors in its orthogonal complement. The latter conditions are exactly the original strict lift conditions on the complement. This uses a functorial split, not merely a pointwise decomposition.

Form the pullback $T$ of $S_1(M)$ along
\[
 \NN_{r+1}^{[(0,2)]}\longrightarrow\NN_{r+1}^{[(2)]}.
\]
By Theorem~\ref{thm:type2finite}, $T\to S_1(M)$ is finite faithfully flat of degree $p+1$. The other projection to the rank-$(r+1)$ hyperspecial space is projective and adic by the same finite-kernel construction in Lemma~\ref{lem:insert}. Choose the compatible hyperspecial framing via a polarized quotient of the product framing; all choices of quotient on the full height-zero problem are included. The lift of each original vector, and of $e=pv_*$, composes with the isogeny to the principal group. Thus $T$ is a closed formal subscheme of the projective inverse image of the hyperspecial cycle $\mathcal Z(L^\flat)$, where $L^\flat=M\perp\langle p\rangle$ has rank $r$ in rank $r+1$, and its form is unchanged by the polarized isogeny. Nondegeneracy of $M$ is essential here. The principal framing gives precisely the hyperspecial nonsplit special-homomorphism space in which the results of Li--Zhang apply.

We recall the needed consequences of \cite[Lemma 2.9.2, Theorem 4.2.1, and Lemma 5.1.1]{LZ}. For a nondegenerate corank-one lattice the hyperspecial partial cycle is Noetherian; its horizontal part is a finite union of primitive quasi-canonical lifting cycles, and its vertical part is an ordinary scheme with nilpotent ideal of the reduced basic locus. The reduced support is contained in finitely many proper vertex strata, so it is proper over the residue field. The two parts together are $p$-adic: if $J$ is a defining ideal, a power of $J$ maps into $(p)$ on each of the horizontal and vertical parts. On the horizontal part this follows from finite flatness over $R$, and on the vertical part from the stated nilpotence. Since the partial cycle is their scheme-theoretic union, the product of suitable powers lies in $(p)$ on the union (equivalently, if $J^a\subset (p)+I_H$ and $J^b\subset I_V$, then $J^{a+b}\subset (p)+I_H I_V=(p)$). Here the vertical part is defined by $(p^m)$ for sufficiently large $m$, so a power of $J$ actually lies in its defining ideal. The reverse containment of topologies is automatic. These consequences use the actual horizontal and vertical theorems, not a formal dimension-filtration conjecture. The generic fiber of this hyperspecial partial cycle is finite reduced, by the horizontal classification and the characteristic-zero generic fields of the quasi-canonical lifting rings.

Consequently $T$ is proper and $p$-adic. Descent of the $p$-adic topology through the finite faithfully flat map is elementary: on a formal affine chart $A$ of $S_1(M)$ with defining ideal $J$ and finite faithfully flat algebra $B$ for the cover, $J^aB\subset pB$ for some $a$, and hence $J^a\subset pA$. Quasi-compactness descends from the cover, and the reduced target is proper since it is separated, of finite type and admits a proper surjective cover. This proves formal properness. In characteristic zero, both directions of the two-type correspondence are finite etale by the finite-subgroup description (Lemma~\ref{lem:insert}); in particular the inverse image of the finite reduced hyperspecial generic fiber is finite reduced. Its closed subspace $T_K$ is therefore finite reduced: a quotient of a finite product of fields is a product of a subset of those fields. The finite faithfully flat generic map $T_K\to S_1(M)_K$ gives the same conclusion on the target. No assertion of flatness of the entire partial lift scheme is used.
\end{proof}

\begin{theorem}[Proper partial intersections on a full chain]\label{thm:actualPartialProper}
Let $\XX=\NN_r^{[\mathbf h]}$ with largest retained type $r-1$, including the case of that single type. Fix any $r-1$ nonzero special vectors spanning a nondegenerate subspace, with any signed-type factors supported on this chain. Their actual ordinary partial common formal scheme $S$ is proper and $p$-adic, and $S_K$ is finite reduced. On the characteristic-zero generic fiber their $r-1$ Cartier equations form a regular sequence along $S_K$; the partial Koszul homology there is just $\OO_{S_K}$ in degree zero.
\end{theorem}
\begin{proof}
The weakest lift conditions at the largest type give a morphism to the type-one anchor on the complementary polarized dual, as in Proposition~\ref{prop:anchor}, without using nonsingularity of a full tuple. Transport the fixed $r-1$ vectors by its polarization. Their Gram form is the original form multiplied by $p$, and remains nondegenerate. The integral lift locus on this anchor is exactly of the kind in Proposition~\ref{prop:partialTypeOne}. If that lattice is not integral, the partial scheme is empty. Otherwise the actual partial common scheme is a closed formal subscheme of the projective inverse image of the anchor locus: forgetful maps and the lift conditions are represented on arbitrary nilpotent test bases, by Lemma~\ref{lem:insert} and Proposition~\ref{prop:finiteinc} (the latter's tests apply separately to each fixed column). Thus it is proper and $p$-adic. All flag refinements are finite etale in characteristic zero; the ordinary partial generic space, being closed in their inverse image of a finite reduced space, is itself finite reduced. The generic fiber of the ambient unramified PEL space is smooth of dimension $r-1$ by its local model, in the stated moduli setting. At each point the $r-1$ equations have zero-dimensional common scheme and hence are a system of parameters in a regular local ring. Their Koszul homology is concentrated in degree zero. This includes an empty generic fiber.
\end{proof}

\subsection{Supported virtual curves}\label{sec:virtualCurvesSharp}
The following abstract statement records the supported decomposition needed in the Fourier comparison. It requires the stated generic regularity and flat coherent generic-fiber comparison, not a global algebraization of the formal partial scheme.

\begin{lemma}[Comparison of restricted equations with arbitrary coherent coefficients]\label{lem:coherentEquation}
Let $S$ be a locally Noetherian scheme or formal scheme, $M$ a coherent sheaf, and $L\to\OO_S$, $L'\to\OO_S$ two maps from invertible sheaves with the same image ideal $I$. Put $Z=V(I)$. If $L|_Z\simeq L'|_Z$, the alternating homology classes of $[L\to\OO_S]\otimes M$ and $[L'\to\OO_S]\otimes M$ coincide in $G_0(Z)$. The same holds after successive tensor products of such two-term perfect complexes, with equality in the coherent group of the final ordinary common support when it is ordinary.
\end{lemma}
\begin{proof}
The degree-zero homology of either complex is $M/IM$. Their degree-minus-one homologies are $\operatorname{Ann}_M(I)\otimes L$ and $\operatorname{Ann}_M(I)\otimes L'$, respectively. This is checked on a trivialization of the equation line, and the identifications glue. The annihilator is killed by $I$, so the two line restrictions suffice. This proves the equality for every coherent coefficient. For several complexes, apply the alternating Tor action to each coherent class supported on the preceding common scheme, using restriction of the next equation lines and ideals. Equivalently, the spectral sequence for successive tensor products with bounded locally free complexes gives the same equality on the final common support. No nonzerodivisor condition on the restricted equation is used.
\end{proof}

\subsubsection{A virtual-curve theorem without algebraization of the partial support}
Let $R$ be a complete DVR with uniformizer $p$, residue field $k$ and fraction field $K$. Let $X$ be a locally Noetherian formal $R$-scheme, with affine coordinate rings of dimension at most $N$. Let $D_1,\ldots,D_{N-1}$ be effective Cartier divisors, $I$ their common ideal, $S$ the closed formal subscheme defined by $I$, and
\[
 K_{\rm part}=\bigotimes_{i=1}^{N-1}{}^{\mathbf L}\OO_{D_i},\qquad
 \eta=\sum_j(-1)^j[\mathcal H^j(K_{\rm part})]\in G_0(S).
\]
Assume $S$ is proper $p$-adic of finite type over $\operatorname{Spf}R$, that $S_K$ is finite reduced, and that the defining equations are a regular sequence on the ambient generic fiber along $S_K$. In the abstract formal setting we require the usual flat generic-fiber comparison for coherent ideal powers along $S$: the map from the symmetric algebra of the equation bundle to $\bigoplus I^m/I^{m+1}$ is an isomorphism degree by degree after inverting $p$. In the locally formally finite-type parahoric models this follows from flat generic-fiber base change and the asserted generic regular sequence. As usual an empty generic fiber is allowed. For the application we assume (G2). Ordinary homological Riemann--Roch is used for the finite-type special-fiber schemes, with its usual algebraic scope. We write $F_iG_0(S_k)$ for the ordinary filtration by algebraic support dimension on the special fiber, and $i:S_k\to S$ for its inclusion.

For every factor field $K_\nu$ of the finite reduced generic algebra let $R_\nu$ be its ring of integers. By properness and separatedness, the generic points extend to a finite morphism
\[
 \nu:H=\coprod_\nu\operatorname{Spf}R_\nu\longrightarrow S
\]
which is an isomorphism on generic fibers. This uses properness, the finite extension of the complete DVR, and separatedness; finiteness follows on a formal affine chart since the nonempty inverse images are finitely many whole $\operatorname{Spf}R_\nu$ and their rings are finite over $R$. The case $H=\varnothing$ has the evident interpretation. We use coherent $G$-theory of formal schemes, not a purported general Riemann--Roch theorem for formal schemes.

\begin{theorem}[Vertical virtual-curve reduction]\label{thm:verticalVirtualCurve}
Under the stated abstract hypotheses there is a class
\[
 \xi_1\in F_1G_0(S_k)_\Q
 \quad\text{such that}\quad
 \boxed{\eta=[\nu_*\OO_H]+i_*\xi_1\quad\text{in }G_0(S)_\Q.}
\]
In particular, the virtual vertical coefficient can be represented rationally by integral proper curves and closed points of $S_k$, even if the ordinary partial special fiber has components of arbitrarily larger dimension. There is no global algebraization assumption on $S$ or $X$ and no assumed multiplicativity of the entire formal codimension filtration.

More precisely, set $E=\bigoplus_{j=1}^{N-1}\OO_X(-D_j)|_S$ and $\mathscr G=\bigoplus_{m\ge0}I^m/I^{m+1}$. There is a natural graded module map
\begin{equation}\label{eq:partialConeNormalization}
 \mathscr G\longrightarrow \nu_*\operatorname{Sym}(\nu^*E).
\end{equation}
Its kernel and cokernel are locally finitely generated graded modules killed by a uniform power of $p$. Let $\theta$ be the difference of the classes of their successive $p$-graded pieces, in ordinary $G_0(C_k)$, where
\[
 C_k=\operatorname{Spec}_{S_k}(\mathscr G/p\mathscr G)\subset V_k=\operatorname{Spec}_{S_k}\operatorname{Sym}(E|_{S_k}).
\]
Then one may take $\xi_1=0^!_{V_k}j_*\theta$ with $j:C_k\hookrightarrow V_k$; here $0^!$ is the ordinary algebraic zero-section Gysin map in coherent $G$-theory. In particular a representative for the dimension-one Riemann--Roch class of $\xi_1$ is
\begin{equation}\label{eq:verticalVirtualCycle}
 \boxed{Z_{\rm vert}^{\rm vir}=0^!_{V_k}j_*[\theta]_N\in\operatorname{CH}_1(S_k)_\Q,}
\end{equation}
where $[\theta]_N$ denotes the difference of the dimension-$N$ support cycles of the indicated coherent pieces, with their actual generic lengths, and the Gysin map in this equation is the Chow Gysin map. No identification of this cycle with the reduced partial fiber is asserted.
\end{theorem}
\begin{proof}
The direct sum of the Cartier equations gives a graded surjection $\operatorname{Sym}(E)\twoheadrightarrow\mathscr G$. The proof of the Koszul specialization identity in Theorem~\ref{thm:cone} applies degree by degree even when the common support is formal: on a Noetherian affine chart, complete along the common ideal $I$ for the Koszul calculation, which is flat and preserves its $I$-annihilated homology. With the shifted $I$-adic filtration on the Koszul complex, the associated graded complex is the graded Koszul complex for the degree-one generators of $\mathscr G$. Its homology is a finitely generated graded module killed by the positive-degree ideal, hence is coherent over the degree-zero algebra and concentrated in finitely many internal degrees. The same completeness and successive-boundary-lifting argument as in that theorem gives the convergent finite-range homology filtration. All maps glue as degree-wise coherent sheaves on $S$. Consequently the alternating class of the graded Koszul homology of $\mathscr G$ is exactly $\eta$. This argument does not form an ordinary algebraic scheme over the whole formal base.

On the generic fiber the conormal map is an isomorphism and $\mathscr G_K=\operatorname{Sym}(E_K)$ by the regular-sequence hypothesis (equivalently this identity follows locally after the flat passage to the generic-fiber local rings). In each degree the coherent kernel of $\operatorname{Sym}(E)\to\mathscr G$ thus becomes zero on the generic fiber. Its image under the natural map to $\nu_*\operatorname{Sym}(\nu^*E)$ is zero: the target is $p$-torsion-free in each degree, by flatness of $R_\nu$ over $R$, and the image is zero after inverting $p$. This gives \eqref{eq:partialConeNormalization}, which is an isomorphism after inverting $p$ degree by degree. For clarity, on a $p$-adic affine chart of $S$ the sheaves in question in each degree are finite modules; passage to the rigid generic fiber is localization at $p$ on them. The target is finite as a module over $\operatorname{Sym}(E)$, by the finite morphism $\nu$ and the projection formula, and thus over its quotient $\mathscr G$. Both the kernel and cokernel of the displayed map are finitely generated graded modules over the Noetherian cone algebra on each chart. Their finitely many homogeneous generators are $p$-power torsion, so one common exponent kills them; quasi-compactness makes the exponent uniform over $S$.

Apply the graded zero-section Koszul complex to the exact sequences of these graded modules. Its alternating homology class is additive, by the long exact homology sequence; all these homologies are coherent over $S$ and in finitely many internal degrees. For the horizontal target module the complex is the vector-bundle zero-section Koszul resolution over $H$, pushed forward under the finite morphism. Its class is $[\nu_*\OO_H]$. For the kernel and cokernel use the finite $p$-filtration. The quotient pieces are ordinary coherent sheaves on $C_k$, since $S_k$ is an ordinary finite-type scheme and $\mathscr G/p\mathscr G$ is a finitely generated graded algebra over it. On these pieces the zero-section action is exactly the usual algebraic $G$-theory Gysin map. This proves the displayed decomposition with $\xi_1=0^!_{V_k}j_*\theta$ before making any dimension assertion. It also explains why simply subtracting the horizontal class in $G_0(S)$, without controlling its representative, would be insufficient for the next step.

Locally $C_k$ has ring $(\operatorname{gr}_I A)/p$ for a Noetherian ambient chart $A$ of dimension at most $N$. The associated graded dimension bound used in Theorem~\ref{thm:cone} gives $\dim C_k\le N$. All pieces defining $\theta$ therefore have support dimension at most $N$. Now work only over the residue field. Ordinary homological Riemann--Roch for the zero section of the rank-$(N-1)$ vector bundle $V_k$ gives
\[
 \tau_{S_k}(0^!_{V_k}j_*\theta)
   =\operatorname{td}(-V_k)\cap0^!_{V_k}\tau_{V_k}(j_*\theta),
\]
where the Todd class is that of the indicated virtual bundle on $S_k$ (see \cite[Theorem 18.3 and Corollary 18.3.2]{Fulton}). The Chow Gysin map lowers dimension by $N-1$; hence the right-hand side has only dimensions one and zero. The rational Riemann--Roch isomorphism identifies the coherent dimension filtration with the Chow dimension filtration over $k$. This proves $\xi_1\in F_1G_0(S_k)_\Q$. In dimension one only the dimension-$N$ term of $\tau_{V_k}(j_*\theta)$ and the degree-zero Todd term contribute. The former is the actual generic-length cycle $j_*[\theta]_N$. This proves \eqref{eq:verticalVirtualCycle}. All rationalization and Riemann--Roch steps occur on ordinary schemes over $k$.
\end{proof}

\subsubsection{Exact numerical consequences for special divisors}
Return to the compatible parahoric models of Theorem~\ref{thm:actualPartialProper}, in the same inherited PEL, conormal and framing setting. Denote the missing signed type by $a$, its special divisor for a nonzero vector $v$ by $D_a(v)$, and the inverse of its type-wise natural conormal line by $\mathcal L_a$. The line $\mathcal L_a$ is defined on the ambient model by the distinguished Lie line with its constant source factor, in Lemma~\ref{lem:conormal}. For any $v$ completing the fixed tuple to a nonsingular one, let $\ell_\nu(v)$ be the $R$-length of the quotient of $R_\nu$ by the pullback ideal of $D_a(v)$; this ideal is nonzero since the full intersection has empty generic fiber.

\begin{corollary}[An exact vertical degree formula]\label{cor:verticalDegreeFormula}
For every such $v$, in the inherited geometric setting,
\begin{equation}\label{eq:verticalDegreeFormula}
 \boxed{\II(v)=\sum_\nu\ell_\nu(v)+
 \deg_k\big(c_1(\OO_X(D_a(v))|_{S_k})\cap Z_{\rm vert}^{\rm vir}\big).}
\end{equation}
If $v$ lifts at signed type $a$ on all of $S_{\rm red}$, the second term is exactly
\begin{equation}\label{eq:constantVerticalDegree}
 V_a(S)=\deg_k\big(c_1(\mathcal L_a|_{S_k})\cap Z_{\rm vert}^{\rm vir}\big),
\end{equation}
independently of the vector $v$. In particular higher-dimensional excess components, nonreduced vertical structures, and higher partial Tor terms are all accounted for by the fixed rational curve class, without assuming that the ordinary partial scheme is a complete intersection.
\end{corollary}
\begin{proof}
Apply the missing two-term Cartier resolution to the class of Theorem~\ref{thm:verticalVirtualCurve}. The projection formula for the finite map $\nu$ gives the horizontal quotient lengths (multiplication by a nonzero element in each DVR is injective). On the ordinary special fiber the action on $\xi_1$ is multiplication by the $K$-class $1-[\OO_X(-D_a(v))|_{S_k}]$. For its Euler characteristic, algebraic Riemann--Roch and the fact that $\tau(\xi_1)$ has dimensions at most one show that only $c_1(\OO_X(D_a(v))|_{S_k})$ paired with the dimension-one class contributes. Equivalently, write $\xi_1$ as a rational combination of structure sheaves of integral curves and points; a point contributes zero and a curve contributes the degree of the restricted divisor line, with no transversality condition. This proves \eqref{eq:verticalDegreeFormula}. If the reduced support lifts, every integral curve in such a representative is scheme-theoretically contained in the divisor, so the restriction of its equation line is the natural type-wise conormal line by Lemma~\ref{lem:conormal}. Its inverse has degree equal to that of $\mathcal L_a$ on the curve. The same degree comparison is valid when $S_k$ has nilpotents, since only integral curves are used to compute it. This proves \eqref{eq:constantVerticalDegree}.
\end{proof}

There is also a useful finite Fourier consequence. Fix any full-rank lattice $\Lambda_a\subset\VV$ all of whose elements lift at type $a$ on $S_{\rm red}$. Such a lattice exists by the bounded-denominator argument on the quasi-compact reduced support in Subsection~\ref{sec:actualDefect}: sufficiently large common powers of $p$ times a rational basis lift there. In this argument one uses the corresponding dual target for a positive signed type. For each integral curve $C\subset S_k$ set $g_C(v)=\deg(\OO_X(D_a(v))|_C)$ for $v\ne0$, and $g_C(0)=\deg(\mathcal L_a|_C)$. This extends the usual curve contribution to the entire special-homomorphism space.

\begin{corollary}[Reduction of vertical Fourier analysis to ordinary curves]\label{cor:verticalCurveFourier}
Each $g_C$ is a Schwartz--Bruhat function invariant under translation by $\Lambda_a$. The actual vertical term of \eqref{eq:verticalDegreeFormula} is a rational linear combination of finitely many such functions (choose any integral-curve representative of the virtual cycle). Its Fourier transform is supported on $\Lambda_a^{\#_h}$ for the trace pairing and can be evaluated as a finite Fourier sum. This reduces the geometric vertical comparison to curve degree functions even when the actual partial fiber is high-dimensional.
\end{corollary}
\begin{proof}
On the reduced curve $C$, adding a vector that lifts everywhere on $C$ preserves the missing lift condition on all test bases over $C$, by the additive lift functor. Thus the restricted zero ideals for $v$ and $v+w$, $w\in\Lambda_a$, are identical. If neither vector is zero, the equation lines agree on this common zero scheme by the natural conormal identification. Lemma~\ref{lem:coherentEquation} proves equality of the two restricted numerical Euler characteristics, which equal the two degrees by Riemann--Roch on the proper curve. If one vector is zero, the other lifts everywhere and the definition at zero gives the same degree. This proves translation invariance. A nonzero value requires at least one geometric point of the curve with a missing lift: otherwise the restricted divisor has nowhere-zero section and degree zero. All the fixed lifts hold there, so the common Gram pairing bounds of Proposition~\ref{prop:vanish} apply. The pairings with the fixed nondegenerate hyperplane bound the orthogonal projection into it. The lower bound for the norm of the missing vector then bounds its perpendicular component in the remaining one-dimensional space. Hence the support lies in a compact lattice. This works also at zero. Thus the curve function is compactly supported and locally constant. The ordinary lattice Fourier rule gives the claimed dual support and finite transform. Equation \eqref{eq:verticalDegreeFormula} identifies the vertical term with a linear combination of these degrees; the assertion about the virtual cycle follows from Theorem~\ref{thm:verticalVirtualCurve}. The sharper norm-support bound will follow from local modularity after pushforward.
\end{proof}

\subsection{One flag inversion for horizontal and density terms}\label{sec:generalSlopeMatch}
Fix the missing vector at position $j=1$, and the nondegenerate short lattice $M$ with $p h|_M$ integral.

Let $s=N-1$ and let $W$ be a nonsingular Hermitian space of dimension $s$ over $\F_{q^2}$. Let $E=\F_{q^2}^{N-1}$ have its ordered basis labeled by the fixed column positions $i\ne j$. Identify $E$ with $M/pM$ via the ordered short basis, and write $G$ for the reduction of the multiplied Gram form $p h|_M$ on $E$. For every linear map $x:E\to W$ with $x^*H_Wx=G$, put $K=\ker x$. Define $f(K)$ to be the number of full self-dual flags $F_\bullet$ in $W$ satisfying
\begin{equation}\label{eq:shortFlagConditions}
 x(e_i)\in F_{i-1}\qquad(i\ne j).
\end{equation}
Here the subscript $i-1$ is the original flag index, not the renumbered index in $E$. If $K$ is not realizable by a map with Gram $G$, set $f(K)=0$. This is well defined: any two maps with the same kernel and the same Gram form identify their images by an isometry, which extends by Witt's extension theorem to $W$, including degenerate image subspaces. Such an isometry transports all the flag conditions. This inversion needs no assumption that all short images are mutually perpendicular or that there is a unit frame to split.

For $L\subseteq E$ put
\begin{equation}\label{eq:generalSlopeMobius}
 \mu_f(L)=\sum_{H\subseteq L}(-1)^{\dim(L/H)}q^{2\binom{\dim(L/H)}2}f(H).
\end{equation}
M\"obius inversion on the finite subspace lattice gives $f(K)=\sum_{L\subseteq K}\mu_f(L)$ for all $K$. Choose an integral invertible change of basis of $M$ whose first $\dim L$ basis elements reduce to a basis of $L$, and leave the missing column unchanged. Let $S_L$ be the partial lift scheme on the largest-type space obtained by requiring the chosen first $\dim L$ short combinations to lift strictly and all other short combinations to lift in the relaxed sense. Write $F_s=|U(s,q)|/b(s)$ for the number of flags and $v_s=q^{-Ns}(1+q^{-1})|U(s,q)|$ for the volume in Luo's normalization; directly $C_N q^{-Ns}/F_s=1/v_s$.

\begin{proposition}[Flag inversion for partial generic degrees]\label{prop:generalSlopeGeneric}
Let $S$ be the actual partial lift locus on the complete odd chain for the fixed short columns at their original signed types. Under the inherited geometric inputs of Subsection~\ref{sec:actualDefect},
\begin{equation}\label{eq:generalSlopeGeneric}
 \boxed{\deg_K(S_K)=\sum_{L\subseteq E}\mu_f(L)\deg_K((S_L)_K).}
\end{equation}
Here and below $K=\operatorname{Frac}(R)$ in a generic-fiber subscript; the kernel of a residue map is denoted $K_x$ in the proof to distinguish it from this field.
\end{proposition}
\begin{proof}
Let $S^{\rm rel}$ be the partial scheme on the largest-type space with every short vector relaxed, i.e. of type $\mathcal Y_s$. It is proper $p$-adic with finite reduced generic fiber by Theorem~\ref{thm:actualPartialProper}, as is every $S_L$. Over a geometric generic point $y$ of $S^{\rm rel}$ the largest group $P$ has finite etale polarization kernel of Hermitian dimension $s$ over $\F_{q^2}$. For each fixed vector $v_i$, the relaxed condition gives the actual map $w_i=\lambda_Pv_i$ to the dual, and $u_i=\lambda'_P w_i=pv_i$ to $P$. Restrict to the source $\EE[p]$. These maps have image in $\ker\lambda_P$. Choose a generator of the one-dimensional $\F_{q^2}$-space $\EE[p](\overline K)$. In these coordinates the maps are vectors $x_i$ in the Hermitian kernel, and their Gram form is $G$. Indeed the perfect kernel pairing evaluated on $u_i,u_l$ uses the lift $w_l$ and the source pairing through $u_i^\vee w_l=p\langle v_i,v_l\rangle$, as in the pairing computation in Subsection~\ref{sec:typetwotransfer}. The choice of source and target pairing normalization is common to every column; an overall nonzero scalar does not change the flag count. The strict largest-type condition for a linear combination is exactly vanishing on $\EE[p]$, by source divisibility. Put $K_x=\ker(e_i\mapsto x_i)$.

By the compatible generic finite-kernel quotient description, a complete refinement of $y$ is a full self-dual flag in this Hermitian kernel, with every subgroup admissible in characteristic zero. For a fixed negative column at position $i$, the lift condition is exactly $x_i\in F_{i-1}$ by Proposition~\ref{prop:finiteinc}. For a fixed positive column, its dual quotient condition is annihilation of $F_{N-i}$ under the perfect kernel pairing, and hence the same containment $x_i\in F_{i-1}$. There is no condition at the omitted long column. This is the same finite flag problem as \eqref{eq:shortFlagConditions}. Conversely all these flags give the required lifts and compatible framed quotients by the actual quotient functor; no further component multiplicity is inserted. This is a calculation on finite etale groups, not an assertion about a special-fiber flag scheme. Thus the number of geometric points of $S_K$ over $y$ is $f(K_x)$. The number of points of $(S_L)_K$ over $y$ is the indicator of $L\subseteq K_x$: the fixed short basis change preserves the all-relaxed condition, and its designated strict combinations are precisely that test. All generic fibers are finite reduced by Theorem~\ref{thm:actualPartialProper}, so their degrees equal their geometric point counts. Sum the same M\"obius inversion over the finite set $S^{\rm rel}_K(\overline K)$. This proves \eqref{eq:generalSlopeGeneric}, without any claim of equality of ordinary or derived special-fiber schemes.
\end{proof}

We use the self-dual additive Haar measure for the trace pairing $\operatorname{Tr}_{F/F_0}h$ and an additive character of $F_0$ of conductor $\OO_{F_0}$. In particular the trace annihilator of a full $\OO_F$-lattice for this pairing is its Hermitian dual, denoted $P^{\#_h}$.

\subsection{Pointwise horizontal cancellation and deep Fourier support}\label{sec:deepFourierReduction}
The fixed partial tuple is nondegenerate. The actual generic-fiber and virtual-curve inputs are required for the fine partial support and each single-type support in the inversion. The proof uses the established maximal-parahoric arithmetic formula of Luo and special-curve modularity of Cho--He--Zhang.

\subsubsection{Exact horizontal transfer and a single vertical discrepancy}
Let $F_0=\Q_p$, $q=p>2$, $N=2n$, $s=N-1$. Fix a nondegenerate ordered short tuple $(v_2,\ldots,v_N)$ with lattice $M$ and rational span $U$. Denote by $h$ the original Hermitian form and by $D=ph$ its integral rescaling on $M$. If $D|_M$ is nonintegral both original functions vanish by the weakest lift and Gram conditions, so assume it is integral. Write $S$ for the fine partial intersection and $X_s=\NN_N^{[s]}$ for the largest-type space; $\rho$ is the forgetful map. Use the subspace inversion of Subsection~\ref{sec:generalSlopeMatch}, including the notation $E=M/pM$, $f(K)$, $m_L=\mu_f(L)$, $S_L$ and $S^{\rm rel}$. The coefficient $m_L$ is an integer depending on the fixed short Gram data and the ordered flag conditions. For $v\notin U$, write $J_L^Z(v)$ for the maximal-parahoric top intersection on $S_L$ with the missing factor $\mathcal Z_s(v)$, and use $J_L^Y(v)$ for the version with $\mathcal Y_s(v)$. These mean the derived intersections, not the length of the ordinary common scheme. Let $H_S^Z,V_S^Z$ and $H_L^Z,V_L^Z$ be their horizontal and vertical contributions in the sense of Theorem~\ref{thm:verticalVirtualCurve} and Corollary~\ref{cor:verticalDegreeFormula}; the analogous $Y$ functions use the relaxed missing factor. The virtual cycles are formed from the fixed partial tuple, independently of $v$.

\begin{theorem}[Pointwise horizontal cancellation]\label{thm:exactHorizontalCancellation}
For every $v\notin U$ one has
\begin{equation}\label{eq:exactHorizontalCancellation}
 H_S^Z(v)=\sum_{L\subset E}m_L H_L^Z(v),\qquad
 H_S^Y(v)=\sum_{L\subset E}m_L H_L^Y(v).
\end{equation}
Moreover if $a_L^Z(v;X)$ is the maximal-parahoric weighted density with the chosen short columns of $S_L$ and strict missing column, in the self-dual normalization of the flag inversion in Subsection~\ref{sec:generalSlopeMatch}, then
\begin{equation}\label{eq:exactMainInversion}
 C_N W_\alpha(B(v);X)=\frac{1}{v_s}\sum_{L\subset E}m_L a_L^Z(v;X).
\end{equation}
Here the first column is strict and the same $v_s$ is used for all $L$. Both assertions hold for arbitrary complementary vectors, not just large multiples of an orthogonal generator.
\end{theorem}
\begin{proof}
The proof of Proposition~\ref{prop:generalSlopeGeneric} is pointwise on $S^{\rm rel}_K$: over a geometric point with kernel $K_x\subset E$, the fiber of the fine partial space has cardinality $f(K_x)=\sum_{L\subseteq K_x}m_L$, and the fiber of $(S_L)_K$ has cardinality $\mathbf1_{L\subseteq K_x}$. All these generic spaces are finite reduced in the inherited setting. Thus over each closed generic point $a$ of $S^{\rm rel}_K$, with residue field $K_a$, the sum of the relative residue degrees of fine branches over $a$ equals $\sum_L m_L\mathbf1_{a\in (S_L)_K}$. This strengthens the equality of total generic degrees to a fiberwise equality.

The normalizations of these horizontal points are spectra of rings of integers. If a fine branch with ring $R_b$ lies over $a$, the map factors through $R_a$, the ring of integers of $K_a$: this follows by integrality and uniqueness of extension of the generic map to the separated proper partial support. The same horizontal branch $R_a$ is obtained when $a$ belongs to $S_L$. For either missing factor, pullback from the largest-type space commutes with these maps. The pulled-back divisor ideal on $R_a$ is nonzero for $v\notin U$, because the full basis cannot lift generically; the unit ideal is allowed. If its length over the base DVR $R$ is $\ell_a$, its pullback has length $[K_b:K_a]\ell_a$ over $R$, by finite flatness of the extension of DVRs (or multiplication of ramification and residue degrees). Sum first over branches over each $a$ using the fiberwise equality, then over $a$. The horizontal class in the virtual-curve theorem has generic multiplicity one, so this gives exactly \eqref{eq:exactHorizontalCancellation}. No equality of vertical schemes or their ordinary cycles has been used.

For \eqref{eq:exactMainInversion}, the missing first column has modular flag step $F_0=0$. This requirement is independent of the complete self-dual flag. At every sufficiently large stabilization index, average the remaining column conditions over all flags as in Subsection~\ref{sec:generalSlopeMatch}, now keeping the first modular column zero throughout. For each short residue map the flag count is again $f(\ker x)$. The subspace inversion replaces it by the strict conditions on the selected basis combinations and the relaxed conditions on the other short vectors. The first column is unchanged by every basis change and has strict condition in every summand. The same change from coordinate measure to self-dual measure and the same flag average give $C_Nq^{-Ns}/F_s=1/v_s$. Luo's Lemma 3.4.3 identifies this denominator with the parahoric volume independently of the number of strict factors. Interpolation establishes the equality of polynomials. Cross pairings with the missing vector do not change the argument: Gram congruences are invariant under the simultaneous isometric flag transport and under the integral short basis change with its corresponding target matrix. If the full multiplied Gram is nonintegral both sides are zero.
\end{proof}

Write $C_{\rm Iw}(v)=\mathcal A_N(B(v))+C_N\partial_X W_\alpha(B(v);1)$ for the signed total Iwahori center correction. For each $L$ let $C_L^Z(v)$ denote the signed center correction in Luo's normalized formula for $J_L^Z(v)$, so $J_L^Z(v)=-v_s^{-1}\partial_X a_L^Z(v;1)+C_L^Z(v)$. This convention incorporates the signs and all normalization constants. Set
\[
 C(v)=C_{\rm Iw}(v)-\sum_{L\subset E}m_L C_L^Z(v).
\]
Let $\xi_S\in CH_1(S_k)_\Q$ and $\xi_L\in CH_1((S_L)_k)_\Q$ denote the virtual vertical one-cycles supplied by Theorem~\ref{thm:verticalVirtualCurve}. Push them to the largest-type reduced space, taking the ordinary proper pushforward on curves, and set
\begin{equation}\label{eq:verticalDiscrepancy}
 \Delta=\rho_*\xi_S-\sum_{L\subset E}m_L(i_L)_*\xi_L,
\end{equation}
where $i_L$ is the partial-support inclusion. The supports are proper; reduction of the target is understood in the usual identification of cycle groups with those of the reduction. On a curve $C'$ in this space denote by $g_{C'}^Z(v)$ and $g_{C'}^Y(v)$ the degree of $\OO(\mathcal Z_s(v))|_{C'}$ and $\OO(\mathcal Y_s(v))|_{C'}$ respectively (the divisor line, not its inverse), extended at zero as in Corollary~\ref{cor:verticalCurveFourier}. For a rational one-cycle $\Delta$ let $g_\Delta^Z,g_\Delta^Y$ be their linear combinations. The projection formula for line-bundle degrees holds for proper curves, including inseparable finite maps and contracted curves (the latter have degree zero for a pulled-back line).

\begin{corollary}[Exact vertical error identity]\label{cor:verticalErrorOnly}
Under the inherited inputs and Luo's mixed maximal-parahoric theorem, for every $v\notin U$,
\begin{equation}\label{eq:verticalErrorOnly}
 E(v)=I(v)-\mathcal A_N(B(v))=g_\Delta^Z(v)-C(v).
\end{equation}
In particular all horizontal lengths, including the finite prefixes at small defect, cancel. The two sides of this equality do not require a determination of horizontal branch ramification or depth thresholds.
\end{corollary}
\begin{proof}
Differentiate \eqref{eq:exactMainInversion} in the negative derivative convention and insert the maximal-parahoric identities. The analytic expression is $\sum_Lm_LJ_L^Z(v)+C(v)$. For the geometric expression and each $J_L^Z(v)$ use the horizontal/vertical decomposition of Corollary~\ref{cor:verticalDegreeFormula}. Equation~\eqref{eq:exactHorizontalCancellation} cancels the horizontal terms. Since the missing strict divisor is pulled back from $X_s$, the vertical terms equal $g_\Delta^Z(v)$ by the projection formula. This proves the claimed identity with the stated signs.
\end{proof}

\subsubsection{Local modularity and square-center support}
\begin{proposition}[Local modularity of the pushed virtual curve]\label{prop:pushedVerticalModularity}
For the discrepancy cycle in \eqref{eq:verticalDiscrepancy}, in the self-dual trace-pairing convention specified in Subsection~\ref{sec:generalSlopeMatch} (the convention of \cite[Section 1.2]{CHZmax}),
\begin{equation}\label{eq:pushedVerticalModularity}
 \widehat{g_\Delta^Z}(y)=-q^{-s}g_\Delta^Y(y).
\end{equation}
In particular $\widehat{g_\Delta^Z}(y)=0$ if $\val h(y,y)\le -2$.
\end{proposition}
\begin{proof}
We invoke Cho--He--Zhang \cite[eq. (1.7), proof of Theorem 6.5 and Theorem 6.9]{CHZmax}. Their special-curve formula on a type-$s$ maximal-parahoric space is precisely $\widehat{g_C^Z}=-q^{-s}g_C^Y$ in the same self-dual convention. Their numerical-generation argument applies to every integral proper curve on the reduced type-$1$ or type-$(N-1)$ space: it lies in a vertex component, and its cycle class is a linear combination of the special projective-line classes, by the Tate-class theorem or the Chow group of the projective-space component. The resulting equality of pairings with line-bundle first Chern classes applies to both $Z$ and $Y$ divisor lines, not just the strict ones. This use of numerical equivalence requires no equality of effective curve schemes. Degree agrees with the Euler characteristic of the derived divisor restriction by the two-term Cartier resolution and curve Riemann--Roch, including a divisor containing the curve. Thus the special-curve formula extends by linearity to the proper rational cycle $\Delta$; equality at zero follows by the locally constant extensions. The relaxed lift imposes the integrality of the norm multiplied by $p$, so the relaxed divisor is empty for $\val h(y,y)\le-2$. The degree functions are then zero. This proves both assertions. We use the known maximal-parahoric local modularity, not a new Tate-class theorem on the Iwahori flag space.
\end{proof}

\begin{lemma}[Square-center Fourier support]\label{lem:squareCenterDeepSupport}
Fix a nondegenerate short tuple as above. Any rank-$N$ square center density with relaxed source lattice of form $p^{-1}H_w\perp H_{N-w}$ and fixed modular residue-flag or strict/relaxed column conditions, extends in the missing vector to a finite linear combination of lattice indicators $\mathbf1_A$ satisfying
\begin{equation}\label{eq:centerAtomContainment}
 T^{\#_h}\subseteq A\subseteq T,\qquad h(T,T)\subseteq p^{-1}\OO_F
\end{equation}
for some full-rank lattice $T$ in the target space for each summand. Consequently its Fourier transform vanishes on $\val h(y,y)\le-2$. This applies to every summand of $C(v)$, including the matched single-type corrections after a short basis change.
\end{lemma}
\begin{proof}
At the center the representing source has the same rank as the target tuple. Partition the square representation density by the saturation lattice $T$ in the rational target space, using the square case of the saturation argument of Theorem~\ref{thm:saturation}. Every contributing saturation has integral $D=ph$ and is isometric to the multiplied square source $H_w\perp pH_{N-w}$; its $D$ determinant valuation is $N-w$. For completeness, the determinant comparison forces the index of the input basis lattice in its saturation, and after dividing the columns by its Smith factors a representing matrix is invertible integral. At sufficiently high congruence precision the transported Gram form is isometric to the square source (unramified Hermitian isometry lifting, or the primitive square Gram-map lifting count). This is the square case of the cited saturation argument. The change of basis contributes no residual index factor at the center: the determinant factor from the square variable substitution cancels that of the Gram congruences. The remaining weight for each allowed residue test depends on the saturation and the residue map, not on the index of the original ordered lattice. In particular it depends on the missing vector only through membership in $T$ and its specified residue condition. This is also the center specialization of the primitive density expansion; it must not be replaced by a count of nonprimitive residue maps.

For fixed short $M$, only finitely many such $T$ occur. Indeed $M\subseteq T$ implies $M\subseteq C_0=T\cap U\subseteq M^{\#_D}$ in $U$. There are finitely many such $C_0$. In the orthogonal decomposition $U\perp Fz$, write $T=C_0+\OO_F(t+p^kz)$ with $t$ taken modulo $C_0$. Integrality bounds $t$ by $C_0^{\#_D}$, hence gives finitely many choices. The fixed determinant valuation is $\val\det(D|_{C_0})+\val D(z,z)+2k=N-w$, determining $k$. For each $T$ the residue tests are finite. The fixed short-column tests, also after an integral short basis change, can be imposed in advance. In the square source, the kernel of the reduction to its unimodular block for $D$ is exactly the image modulo $p$ of its $h$-dual lattice: in source coordinates the $h$-dual is $p\OO_F^w\oplus\OO_F^{N-w}$. Any allowed missing-column test is the inverse image of a linear flag subspace (including zero or the full modular space). It therefore pulls back to a lattice $A$ containing $T^{\#_h}$ and contained in $T$. This gives the finite indicator expansion, also for centers of either parity if present. All coefficients are independent of $v$ off the fixed hyperplane. Its extension is locally constant, hence unique.

The dual of $A$ is contained in $T$ by \eqref{eq:centerAtomContainment}. Fourier transformation of its indicator is $\vol(A)\mathbf1_{A^{\#_h}}$, supported on vectors with norm valuation at least $-1$. Sum the finitely many terms. The Luo matched functions are the same strict/relaxed tests on the source of changed type, as in Definition 3.4.2 and the matching rule (L4) of \cite{Luo}; the Iwahori center weights are the residue-flag tests in Subsection~\ref{sec:iwahori}. Thus no individual correction needs a geometric interpretation for this argument.
\end{proof}

\begin{theorem}[Deep Fourier vanishing for the complete error]\label{thm:deepFourierVanishing}
Let $F_0=\Q_p$, $p>2$, and $N$ be even. For the fixed nondegenerate first-column partial tuple, retain the compatible PEL and finite-quotient comparisons, the proper $p$-adic partial supports and finite reduced generic fibers of Subsections~\ref{sec:actualDefect} and \ref{sec:generalSlopeMatch}, the natural special-divisor conormal comparisons, and the supported normal-cone and virtual-curve hypotheses of Theorem~\ref{thm:verticalVirtualCurve}. In particular these inputs are required for the fine partial support and each single-type partial support occurring in the inversion. Use the known maximal-parahoric arithmetic theorem of \cite{Luo} and special-curve modularity and numerical generation of \cite{CHZmax}. Under these inputs the complete error has a Schwartz--Bruhat extension with exact Fourier formula
\begin{equation}\label{eq:deepErrorFormula}
 \widehat{\widetilde E}(y)=-q^{-(N-1)}g_\Delta^Y(y)-\widehat C(y).
\end{equation}
In particular,
\begin{equation}\label{eq:deepFourierVanishing}
 \boxed{\quad\widehat{\widetilde E}(y)=0\qquad\text{if }\val h(y,y)\le-2.\quad}
\end{equation}
The extension and this conclusion require no a priori bound on the determinant defect. The still missing norm layers for the uncertainty-principle criterion are $-1$ and $0$.
\end{theorem}
\begin{proof}
The degree functions of the pushed curves are Schwartz--Bruhat by the numerical special-curve generation and the special-curve formulas, or directly by the bounded lift and translation argument of Corollary~\ref{cor:verticalCurveFourier} on the partial supports before pushforward. The square-center lemma gives the same property for $C$. Extend \eqref{eq:verticalErrorOnly} and transform, using Proposition~\ref{prop:pushedVerticalModularity}. The relaxed lift bound and the square-center bound give \eqref{eq:deepFourierVanishing}. The extension is unique because $\VV\setminus U$ is dense. No asymptotic logarithmic subtraction is needed.
\end{proof}

\section{Bounded-exponent reduction}\label{sec:effectiveDeletion}
\subsection{Extremal deletion within the weighted orbit}
\begin{theorem}[Extremal deletion with the first vector fixed]\label{thm:extremalWeightedDeletion}
Let $B$ be the Gram matrix of an ordered basis $(v_1,\ldots,v_N)$ of a nonsingular Hermitian space over an unramified quadratic extension of $\Q_p$, with $p>2$. Write $a_1\le\cdots\le a_N$ for the elementary exponents of its lattice for $h$. By replacing only the last $N-1$ vectors by $v_i+c_iv_1$, with $c_i\in\OO_F$, one can arrange that their lattice $M$ is nondegenerate and has elementary exponents $a_1,\ldots,a_{N-1}$. Writing $v_1=x+w$ in the rational orthogonal decomposition $V=M_F\perp W$, one has
\begin{equation}\label{eq:extremalWeightedDeletion}
 x\in M,\qquad w\ne0,\qquad \val h(w,w)=a_N.
\end{equation}
If $h(v_1,v_i)$ is integral for all $i$, then $x\in M_0:=M\cap M^{\#_h}$. In particular this holds on the admissible complete odd Iwahori locus. All these column operations belong to the weighted flag group of Theorem~\ref{thm:flag}.

The coefficients can be chosen by testing at most $N^2+N-1$ explicitly specified sparse rows, with each row having at most two nonzero entries. After further allowed operations on the tail and, if necessary, adding elements of $pM$ to the first vector, there are only two kinds of presentations:
\begin{equation}\label{eq:extremalTwoForms}
 (w,v_2,\ldots,v_N)\quad\text{or}\quad
 (v_j+w,v_2,\ldots,v_N),\quad 2\le j\le N,
\end{equation}
where in the second case the indicated $v_j$ belongs to $M_0$. In the admissible case this yields an equality-preserving reduction of the complete arithmetic comparison to such presentations, with the weighted invariance inputs of Subsection~\ref{sec:flag}.
\end{theorem}
\begin{proof}
Put $m_*=a_1+\cdots+a_{N-1}$. Equip $\bigwedge^{N-1} V$ with its determinant Hermitian form, and take the basis of wedges omitting one of the original vectors, with signs chosen so that
\[
 (v_2+c_2v_1)\wedge\cdots\wedge(v_N+c_Nv_1)
 =u_1+\sum_{i=2}^N c_i u_i.
\]
The entries of its Gram matrix are the $(N-1)$-minors of $B$ up to signs, so their minimum valuation is $m_*$ by the determinantal ideals of a matrix over a DVR. After multiplication by $p^{-m_*}$, the wedge Gram matrix is integral and not identically zero modulo $p$.

Choose a trace-zero unit $\theta\in\OO_F$ such that $1,\theta$ form a residue basis over $\F_q$ (here $\bar\theta=-\theta$). In the $N-1$ tail coordinates let $e_i$ denote the standard coordinate rows. Test the norm of $u_1+\sum c_i u_i$, in the rescaled form, at
\[
 c=0,\quad \pm e_i,\quad \pm\theta e_i,\quad
 e_i+e_j,\quad e_i+\theta e_j\quad(i<j).
\]
If every result were zero modulo $p$, the value at zero would kill the first diagonal coefficient. The differences at $\pm e_i$ and $\pm\theta e_i$ kill both trace coordinates of every first-row coefficient, since $2$ and $\theta$ are units and the residue trace pairing is nondegenerate. The sum at $\pm e_i$ kills the $i$th diagonal coefficient. Subtracting the singleton evaluations from the two pair evaluations then kills both trace coordinates of every remaining off-diagonal coefficient. This contradicts nonzero reduction of the wedge Gram matrix. There are $1+4(N-1)+2\binom{N-1}{2}=N^2+N-1$ tests. Choose one with nonzero reduced norm. The new tail Gram matrix $Q$ has determinant valuation $m_*$.

The full transformed Gram matrix is integrally congruent to $B$, so all its $(N-1)$-minors still have valuation at least $m_*$. The coefficients of the projection $x$ are the entries of $Q^{-1}b$, with $b=(h(v_i,v_1))_{i\ge2}$ in the convention conjugate-linear in the first argument. By Cramer's rule their numerators are $(N-1)$-minors of the full matrix, while the denominator has valuation $m_*$. They are therefore integral. The full lattice is now the orthogonal direct sum $M\perp\OO_Fw$; the determinant quotient gives $\val h(w,w)=\val\det B-m_*=a_N$. The multiset of elementary exponents of an orthogonal sum is the union of those of the summands, which proves the assertion about $M$. Integral pairings with the first vector are exactly integral pairings with $x$, giving $x\in M_0$ in the stated case. The initial shears use the first (strictest) column to change later ones, and are allowed upper-unipotent operations.

If $x\in pM$, the change $v_1\mapsto v_1-x$ is an allowed column operation. Otherwise choose the last tail index with unit coefficient in $x$. Replacing that column by $x$ is an invertible integral basis change which is upper triangular modulo $p$, because all later coefficients are divisible by $p$. This leaves $M$ unchanged and gives the second presentation. Weighted geometric and analytic invariance transport the full error in either case. This proof does not assert invariance under arbitrary unweighted permutations.
\end{proof}

\begin{lemma}[Norm support and a period lattice]\label{lem:normPeriodCompression}
Let $f\in C_c^\infty(\VV)$ have support in a full-rank lattice $P$, and assume $\widehat f(y)=0$ for $\val h(y,y)\le -2$. If $P^{\#_h}$ contains a vector with norm valuation at most $-2$, then $f=0$. In all cases
\[
 \operatorname{supp}\widehat f\subseteq p^{-1}P,
 \qquad f(v+t)=f(v)\quad(t\in pP^{\#_h}).
\]
\end{lemma}
\begin{proof}
Put $K=P^{\#_h}$. The transform is invariant under $K$. If $\widehat f(y)\ne0$, every point of $y+K$ has norm in $p^{-1}\OO_{F_0}$. For any $k\in K$, the two norms at $y+k,y-k$ and the norm at $y$ give $2h(k,k)\in p^{-1}\OO_{F_0}$ by the parallelogram identity. Since $p>2$, this implies $h(k,k)\in p^{-1}\OO_{F_0}$, proving the first assertion. Also, for each $k\in K$ and $u\in\OO_F$, the norm difference at $y+uk$ shows $\operatorname{Tr}_{F/F_0}(h(y,uk))\in p^{-1}\OO_{F_0}$. Unramified trace duality implies $h(y,k)\in p^{-1}\OO_F$. Thus $y\in p^{-1}K^{\#_h}=p^{-1}P$. Dualizing this support gives translation invariance under $pP^{\#_h}$ by Fourier inversion.
\end{proof}

\begin{theorem}[Reduction to discriminant modules killed by $p^2$]\label{thm:boundedFullExponentBase}
Fix $q=p>2$ and even $N$. Under the inherited inputs of Theorem~\ref{thm:deepFourierVanishing} and the weighted extremal deletion theorem, the complete odd Iwahori identity for all nonsingular admissible full Gram matrices is equivalent to its restriction to
\begin{equation}\label{eq:boundedExponentBase}
 \boxed{-1\le a_i\le 1\qquad(1\le i\le N),}
\end{equation}
where $a_1\le\cdots\le a_N$ are their elementary exponents in the original form $h$. Equivalently, for the multiplied integral form $pB$, every elementary exponent belongs to $\{0,1,2\}$: its discriminant module is killed by $p^2$. It suffices to check finitely many monomial Gram representatives at each fixed $(N,q)$. The bound on the individual elementary exponents is independent of $N$ and $q$; the number of tests is not. No unknown geometric depth threshold enters this reduction.
\end{theorem}
\begin{proof}
Assume the asserted base comparisons hold, and induct on $\val\det Q$ for the ordered nondegenerate tail. The bound $\val\det Q\ge -(N-1)$ follows from integrality of $pQ$; nonintegral partial cases are zero. Put $U=M_F$ for the rational span of the tail, $a$ for the largest elementary exponent of $Q$ and $M_0=M\cap M^{\#_h}$. Let $\beta$ be the smallest integer at least $a$ with the parity of $-\val\det Q$, and let $T$ be the lattice in $U^\perp$ generated by a vector of norm valuation $\beta$. A nonzero error can be supported only in $P=M_0\oplus T$. Indeed, the allowed shears adding the first vector to the other columns preserve the error; if the tail were not extremal its determinant could be decreased, and the induction hypothesis would force zero. At an extremal tail the projection of the first vector lies in $M$ by the extremal deletion theorem; admissibility makes it lie in $M_0$, while the normal norm has valuation at least $a$. Local constancy extends the support assertion across $U$. This step makes no assumption that the original partial span is orthogonal in the ordered basis.

If $\beta\ge2$, a generator of $T^{\#_h}$ has norm valuation $-\beta\le-2$. Apply Lemma~\ref{lem:normPeriodCompression} with Theorem~\ref{thm:deepFourierVanishing} to obtain $\widetilde E=0$. Otherwise $\beta\le1$ and $a\le1$. Here $a\ge-1$ and $\beta\in\{a,a+1\}$. The case $\beta=-1$ entails $a=-1$, so $Q$ is $p^{-1}$-modular and $M_0=pM$. For $x\in M_0$ and $w\in T\setminus pT$ the norm of $x+w$ has valuation $-1$: the two summands are orthogonal and $h(x,x)$ has valuation at least $1$. This is forbidden for the first strict vector by Proposition~\ref{prop:vanish}. Hence the error is already supported on $M_0\oplus pT$. Replacing $T$ by $pT$ and $\beta$ by $1$ in this case, we may suppose $\beta\in\{0,1\}$ and $a\in\{-1,0,1\}$. This uses only the common vanishing region, not an additional cyclic-discriminant identity. For every $x\in M_0$ and $w\in T\setminus pT$, the full tuple with missing vector $x+w$ is nonsingular and its full elementary exponents are those of $Q$ together with $\beta$: subtracting $x\in M$ from the first vector is an integral basis operation for purposes of elementary exponents (not an asserted weighted equivalence). They all belong to $\{-1,0,1\}$. Thus its error is zero by the assumed base comparisons or by common vanishing if it is nonadmissible. It follows that the remaining error is supported in the strictly smaller lattice
\[
 P'=M_0\oplus pT.
\]
The support containment extends across $U$ by local constancy. A generator of $(pT)^{\#_h}$ has norm valuation $-\beta-2\le-2$. Apply the same period-lattice lemma to $P'$ and conclude $\widetilde E=0$. This second use of the deep norm support is essential: it removes even the need to test an exponent-$2$ long direction at the zero residue class. The induction is thus complete for all tail determinants. Any nonsingular full tuple has an allowed weighted change to a nondegenerate tail by Theorem~\ref{thm:extremalWeightedDeletion}; the identity transfers back. Necessity is immediate from the full conjecture.

Finally, the Hermitian Iwahori orbit classification used in Corollary~\ref{cor:orbits} supplies monomial representatives with the same elementary exponents. Each exponent belongs to a fixed three-element set and the involution is a permutation on $N$ letters. Thus only finitely many representatives at fixed $N$ occur; retain those in the specified determinant class and common support region. No effective lifting-depth bound is used.
\end{proof}

\begin{corollary}[Residual finite Hermitian Fourier problem]\label{cor:residueFourierProblem}
In the induction step with $\beta\le1$ and $a\ge0$, any remaining error factors through $P/pP^{\#_h}$, a nonsingular Hermitian space over $\F_{q^2}$ with form induced by $h\bmod p$. Its finite Fourier transform, using that form and the residue character, is supported on the isotropic cone of this finite space. The dimension of the space is the number of exponent-zero directions of $Q$ plus $\mathbf1_{\beta=0}$. This reduction does not by itself force the finite function to vanish.
\end{corollary}
\begin{proof}
In a diagonal integral basis of $M$, the lattice $M_0$ replaces the exponent-$(-1)$ directions by their $p$ multiples (of norm exponent $1$) and leaves the other directions unchanged. Thus $P$ has elementary exponents $0,1$. The quotient assertion and dimension follow. Because $P$ is integral with exponents $0,1$, the radical of $h\bmod p$ on $P/pP$ is $pP^{\#_h}/pP$, so the displayed quotient has a nonsingular induced form. For $y=p^{-1}z'$ with $z'\in P$, the continuous Fourier coefficient is the finite Fourier coefficient at $z'\bmod pP^{\#_h}$ times the positive factor $\vol(pP^{\#_h})$. This follows by summing over the cosets of $pP^{\#_h}$ in $P$; the character on a pair of quotient classes is given by the trace of $h/p$. If the class of $z'$ has nonzero Hermitian norm modulo $p$, $\val h(y,y)=-2$ and the coefficient vanishes by Theorem~\ref{thm:deepFourierVanishing}. All other frequencies outside $p^{-1}P$ already vanish. This proves the claim. A constant finite function, for example, has Fourier support at zero, so the cone condition alone does not prove the desired equality.
\end{proof}

\section{The primitive initial value}\label{sec:primitiveCrossSolved}
\subsection{Primitive density evaluation}
\begin{proposition}[The primitive defect-one analytic value]\label{prop:primitiveAnalytic}
For the matrix $B_{\rm pr}$ of the introduction one has $\mathcal A_4(B_{\rm pr})=2$.
\end{proposition}
\begin{proof}
For $D=pB_{\rm pr}$ the residue form has rank one, with norm-one vector $v_4$. Its radical has basis $v_1,v_2,v_3$ and secondary form the hyperbolic pairing on $v_1,v_3$ with radical $\langle v_2\rangle$. Set $Y=q^2(q+1)$ and $M_0=q^3(q^2-1)(q+1)$. In the notation of Theorem~\ref{thm:height3analytic}, any nonzero image of the radical in the modular three-space must be an isotropic line. As $v_1$ maps to zero, $v_2$ lies in $F_1$ and $v_3$ lies in $F_1^\perp$, this image must be $F_1$, perpendicular to the image of $v_4$. The latter has $Y$ choices. A two-plane kernel containing $v_1$ is either $\langle v_1,v_2\rangle$ (zero secondary restriction), or $\langle v_1,v_3+a v_2\rangle$, $a\in\F_{q^2}$ (nondegenerate secondary restriction). The zero radical map allows any norm-one image of $v_4$. Thus
\[
 A_2=q^2(q^2-1)Y,\quad A_3=0,\quad A_4=q^2(q^3+1)+(q^2-1)Y.
\]
The index-one extensions correspond to secondary-isotropic lines. The extension along the radical line $\langle v_2\rangle$ contributes $|U(3,q)|/(q+1)=(q^2-q+1)M_0$ maps, since the two norm-one frame vectors are unrestricted and the original radical maps to zero. In any other extension the reduced form has rank three and radical $\langle v_2\rangle$. The requirement that $v_1$ map to zero forces the extending line to project to $\langle v_1\rangle$ in the secondary hyperbolic quotient, giving $q^2$ lifts of this line. The image of $v_3$ is the first flag line, so each contributes $|U(3,q)|/(q^3+1)=M_0$ isometries. Consequently $C_2=(2q^2-q+1)M_0$. Substitution in the defect-one derivative gives
\[
 \frac{A_2+(1+q)(1-q^2)A_4+C_2}{M_0}=2-q.
\]
For the even center, each self-dual overlattice is obtained by adjoining $p^{-1}$ times the radical line $\langle v_2\rangle$ and a lift of one of the $q+1$ isotropic lines in the secondary hyperbolic quotient. In each reduction the images of $v_1,v_3$ span an isotropic line $L$, that of $v_2$ is zero, and $v_4$ has norm one perpendicular to $L$. For $\beta=(-2,0,0,2)$ there are $q+1$ isotropic planes $E_2$ containing $L$. If $v_1$ has nonzero image the first step is $L$; otherwise the first step is the unique line of $E_2$ perpendicular to $v_4$. The plane cannot be contained in $v_4^\perp$, whose Witt index is one. Thus there are $q+1$ compatible flags for each overlattice. The all-zero weight cannot represent the nonzero norm of the reduction of $v_4$. The correction of Corollary~\ref{cor:truncation} is $q(q+1)^2/(q+1)^2=q$. Adding gives $2$.

\end{proof}

We retain the compatible strict unramified quotient and framing functors, Grothendieck--Messing deformation equivalence for the polarized chain, regularity, natural conormal maps, and partial properness of Subsection~\ref{sec:actualDefect}. We first determine the degree of the mixed type-two partial curve on the generic fiber, and then calculate its special fiber and Lie degrees.

Write $e,f,z$ for a rational basis of the rank-three type-two residual special-homomorphism space with Gram pairings
\[
 h(e,e)=h(f,f)=0,\qquad h(e,f)=1,\qquad h(z,z)=p,\qquad z\perp e,f.
\]
The original rank-four ordered basis is $(e,p^{d-1}z,f,u)$, where $u$ is perpendicular to the residual space and has norm $p^{-1}$. Denote its Gram matrix by $B_{\rm pr}(d)$, $d\ge1$, so $B_{\rm pr}(1)=B_{\rm pr}$. The upper divisor $\mathcal Y_3(u)$ splits off a fixed complementary-signature canonical summand of polarization $p$; its actual integral generator is $pu$, of norm $p$ in the original form. For this section only, denote that generator by $w=pu$. The upper group on this divisor is $P'\times\EE_w$, where $P'$ has rank three and type two. Put
\[
 C^{\rm part}=\mathcal Z_2(e)\cap\mathcal Y_2(f)\subset\NN_3^{[(2)]},\qquad
 S=\mathcal Y_3(u)\cap\mathcal Z_3(e)\cap\mathcal Y_1(f)
       \subset\NN_4^{[(1,3)]}.
\]
These are ordinary partial common formal schemes; the long factor $\mathcal Z_1(p^{d-1}z)$ is not yet imposed. Both are proper $p$-adic with finite reduced generic fiber by Theorem~\ref{thm:actualPartialProper}. We will identify the entire special-fiber curve of $S$, not just its generic degree.

\subsection{The generic degree of the mixed hyperbolic pair}
\begin{lemma}[Generic degree one]\label{lem:primitiveGenericDegree}
In the compatible full height-zero quotient and framing setting of this section, the finite reduced generic fiber of $C^{\rm part}$ has degree one over $K=\operatorname{Frac}(R)$.
\end{lemma}
\begin{proof}
Use the correspondence $\NN_3^{[(0,2)]}$ between the type-two space and the principal space. On the principal space let $C_0$ be the common strict lift locus of $e$ and $f$, with the vectors transported by the fixed framing isogeny. The transport preserves the form because the principal polarization pulls back to the type-two polarization. The two lifts have unimodular hyperbolic Gram matrix. Its integral inverse gives a polarization-preserving projector, splitting off the fixed signature-$(0,2)$ canonical summand. The complement is the principally polarized rank-one moduli problem of signature $(1,0)$ with the induced framing. The fixed summand determines the complement's framing height, so the height-zero convention introduces no component multiplicity. Thus $C_0\simeq\operatorname{Spf}R$ by the unit splitting of \cite[Propositions 3.8--3.9]{CHLZ} and the rank-one canonical lifting description in \cite[Section 2.2]{LZ}.

We count geometric generic points of $C^{\rm part}$ through this correspondence. The generic-point count uses characteristic-zero finite etale $p$-torsion, using Lemma~\ref{lem:insert}. Equivalently, after a finite extension of $K$, the objects and the subgroups in question extend over the ring of integers by partial properness and the finite-flat closure of a subgroup. The lift tests are the source-divisibility tests of Proposition~\ref{prop:finiteinc}.

At a type-two point $P$ with $e$ strict and $f$ relaxed, write $u=pf=\lambda'_P(\lambda_P f)$ for the actual homomorphism, where $\lambda'_P\lambda_P=[p]$. Its restriction to $\EE[p]$ is contained in $\ker\lambda_P$. This restriction is nonzero: if it were zero then $f$ would lift strictly as well. The two strict lifts would split off a principally polarized rank-two summand, leaving a rank-one complement of type two, which is impossible. The image $L=u(\EE[p])$ is therefore a line in the two-dimensional Hermitian kernel over $\F_{p^2}$. It is isotropic by the polarization-kernel pairing computation preceding Theorem~\ref{thm:type2cycle} (here $h(f,f)=0$). There is exactly one isotropic line containing this image, namely $L$ itself. The quotient $\gamma:P\to P_0=P/L$ is principal, $e_0=\gamma e$ is a strict lift, and $\gamma u$ kills $\EE[p]$, so $f_0=p^{-1}\gamma u$ is a strict lift. The quotient with these lifts lies over $C_0$.

Conversely, fix the unique geometric generic point $P_0$ of $C_0$, with the actual lifts $e_0,f_0$. Write $\Lambda_0=T_p(P_0)$ as an $\OO_F$-lattice of rank three, with the unimodular Hermitian form induced by its principal polarization (after choosing the usual Tate twist). Under the rational identification given by $\gamma$, the lattice $\Lambda=T_p(P)$ must satisfy
\[
 p\Lambda_0\subset\Lambda\subset\Lambda_0,
 \qquad \dim_{\F_{p^2}}(\Lambda_0/\Lambda)=1.
\]
The pulled-back polarization is integral on $\Lambda$. Its dual lattice satisfies $\Lambda_0\subset\Lambda^{\#}\subset p^{-1}\Lambda_0$. Put $W=\Lambda_0/p\Lambda_0$ and $K_0=\Lambda/p\Lambda_0\subset W$. Then $K_0$ is a hyperplane and $p\Lambda^{\#}/p\Lambda_0=K_0^\perp$. Thus the type-two condition $p\Lambda^{\#}\subset\Lambda$ is exactly $K_0^\perp\subset K_0$. In that case the discriminant has length two, since the index of $\Lambda$ in the self-dual lattice $\Lambda_0$ has length one. Equivalently $K_0=\ell^\perp$ for an isotropic line $\ell\subset W$. Under $P_0[p](\overline K)=p^{-1}\Lambda_0/\Lambda_0\simeq W$, the kernel of the reverse isogeny $\delta$ with $\gamma\delta=[p]$ is $K_0$, of order $p^4$: $\deg[p]=p^6$ and $\deg\gamma=p^2$.

The strict $e$ condition is that $\delta e_0$ factor through $[p]$ on $\EE$, or equivalently $L_e=e_0(\EE[p])\subset K_0$. Here $L_e$ is a nonzero isotropic line, because the canonical hyperbolic summand is split and $h(e,e)=0$. Hence $\ell\subset L_e^\perp$. The radical of $L_e^\perp$ is $L_e$ and its quotient by $L_e$ is a nonsingular Hermitian line, which has no nonzero isotropic vector. Therefore $\ell=L_e$ and $K_0=L_e^\perp$ are forced.

For this unique $K_0$, quotient $P_0$ by its finite etale subgroup to obtain $\delta:P_0\to P$. Since $K_0$ is killed by $p$, multiplication by $p$ factors as $\gamma\delta$ and the other composite is also $[p]$. Put $\lambda_P=\gamma^\vee\lambda_0\gamma$. The lattice computation gives type two, and the strict $e$ lift is $p^{-1}\delta e_0$. The relaxed $f$ lift is $\gamma^\vee\lambda_0 f_0$, since $\gamma f=f_0$ in the rational category. These finite etale data extend after a finite extension of $K$: take the finite flat closure of $K_0$ in the $p$-torsion of the integral principal object. The coisotropy condition extends because the annihilator of this finite flat subgroup is finite flat and its inclusion in the subgroup can be checked on the generic fiber of its flat Hopf algebra over a DVR. In the resulting quotient, the integral polarization is $\lambda_P=\gamma^\vee\lambda_0\gamma$. More explicitly the map $\delta\lambda_0^{-1}\delta^\vee$ kills $P^\vee[p]$: over the generic fiber the image of $P^\vee[p]$ under $\lambda_0^{-1}\delta^\vee$ is $K_0^\perp\subset K_0$, and this vanishing extends by finite flatness. Source divisibility therefore gives an integral complementary map $\lambda'_P=p^{-1}\delta\lambda_0^{-1}\delta^\vee$, with $\lambda'_P\lambda_P=[p]$ and $\lambda_P\lambda'_P=[p]$. The degree of $\lambda_P$ is $p^4$, so this is type two. Likewise $\delta e_0$ kills $\EE[p]$ integrally by flatness, and the relaxed lift extends by its displayed formula. The signature and strictness follow after inverting $p$ on the free Lie eigenspaces, and hence integrally, as in Lemma~\ref{lem:insert}. Use the fixed framing isogeny from the type-two framing object to the principal one and the quotient isogenies to define the reverse framing. The two degrees agree with their respective framing degrees, so no additional height or component choices are introduced. The lift tests just verified hold on the generic fiber. Conversely the principal quotient recovered from this object is the original $P_0$: its kernel is the unique line forced by $pf$ in the forward construction. Thus the reverse and forward constructions are inverse on geometric generic points, in the full compatible moduli convention.

There is consequently exactly one geometric generic point. By the finite reduced generic-fiber property of Theorem~\ref{thm:actualPartialProper}, the finite generic algebra is a finite product of separable extensions of $K$. Its geometric point count is its degree. Thus it is $K$, as claimed.
\end{proof}

\subsection{A local criterion for the special-fiber curve}
\begin{lemma}[Ordinary multiple point from a two-jet bound]\label{lem:twojet}
Let $(A,\mathfrak m,k)$ be a complete Noetherian local $k$-algebra of dimension one, with $k$ algebraically closed. Suppose the corresponding local curve has at least $r$ distinct one-dimensional irreducible components through its closed point. Suppose there are elements $z_1,\ldots,z_r$ generating $\mathfrak m$ and
\[
 z_i z_j\in\mathfrak m^3\qquad(i\ne j).
\]
Then $A$ is isomorphic to
\[
 k[[z_1,\ldots,z_r]]/(z_i z_j:i\ne j),
\]
where the isomorphism need not preserve the initially chosen parameters. Its branches are smooth, its normalization is a product of $r$ formal power series rings, and its normalization defect is $r-1$. The assertion also applies to the completion of a finite-type curve at a closed point, with the component lower bound checked before completion.
\end{lemma}
\begin{proof}
There is a graded surjection $k[Z_1,\ldots,Z_r]/(Z_iZ_j:i\ne j)\twoheadrightarrow\operatorname{gr}_{\mathfrak m}A$. The ring on the left is the reduced union of the $r$ coordinate axes and has multiplicity $r$. Associativity of multiplicities gives $e(A)\ge r$, since there are at least $r$ distinct one-dimensional minimal primes, each contributing at least one. Distinct minimal primes before completion give distinct minimal primes after completion by flatness and going down. Consequently equality holds. A nonzero homogeneous ideal in the reduced axis ring is nonzero on at least one axis and its quotient has multiplicity at most $r-1$. Thus the graded surjection is an isomorphism. In particular $A$ is reduced (take initial forms of a putative nonzero nilpotent) and has no embedded component. There are exactly $r$ branches and each has multiplicity one, hence is regular. Their tangent lines are the distinct axes of the graded ring: the tangent cone of a finite union is the union of the tangent cones, as follows by taking initial forms of products of the component ideals. Let $A^\nu=\prod_{i=1}^r k[[u_i]]$ be the normalization. The image of $A$ lies in the subring $A'=k+\prod_i(u_i)$, where the constant terms agree. The distinct independent tangent directions show that $\mathfrak m/\mathfrak m^2\to\bigoplus_i(u_i)/(u_i^2)$ is an isomorphism. Products and powers of these generators then give surjections in each positive graded degree of the maximal-ideal filtration of $A'$. Successive approximation, using completeness of $A$, proves $A=A'$. This is the claimed axis ring and $\dim_k(A^\nu/A)=r-1$.
\end{proof}

\subsection{The mixed hyperbolic partial curve at type two}
\begin{proposition}[The partial hyperbolic curve]\label{prop:mixedHyperbolicCurve}
Assume the model-specific lattice, quotient and deformation comparisons in (G4)(a), in the setting (G1)--(G2). Then the special fiber of $C^{\rm part}$ is a smooth projective rational curve $C$. Its geometric points, in the covariant Dieudonn\'e convention of Subsection~\ref{sec:cyclic}, are the following two-component lattices (write $R_k=W(k)$ for an algebraically closed geometric residue field):
\begin{equation}\label{eq:pairCurveLattices}
\begin{array}{c|cc}
 & M_0&M_1\\ \hline
 c\in k &\langle e,pf,p^{-1}z+c f\rangle&\langle e,pf,z\rangle\\
 \infty &\langle e,f,z\rangle&\langle e,pf,z\rangle .
\end{array}
\end{equation}
Here $c$ in a lattice means any integral lift of the residue parameter, and angle brackets denote $R_k$-spans. The locus $C_X$ where the two forward maps on the relevant polarization-kernel character space have a common kernel line meets this partial curve only at $\infty$. The entire formal scheme $C^{\rm part}$ is reduced, with one horizontal component $\operatorname{Spf}R$ meeting $C$ at $c=0$; the completed local ring there is isomorphic to $R[[t]]/(pt)$. At every other point the completed local ring is $k[[t]]$ over the corresponding geometric residue field.
\end{proposition}
\begin{proof}
Use the rational coordinates of the fixed canonical source $\EE^3$, in which the maps from component one to zero are semilinear units and those in the reverse direction are $p$ times semilinear units. The cross-component pairing matrix in the rational basis $(e,f,z)$ is the hyperbolic plane plus $(p)$. At a partial common point the strict lift of $e$ puts $e$ in both lattices. The polarized lift of $f$ says exactly that the $e$-coordinate of every vector in each lattice is integral. The polarization paired with $e$ also makes every $f$-coordinate integral. Since the polarization kernel is killed by $p$, the polarized lift of $f$ puts $pf$ in both lattices. Consequently each lattice is of the form
\[
\begin{gathered}
 M_i=R_ke\oplus R_kp^{a_i}f\oplus R_k(p^{b_i}z+c_i f),\\
 a_i\in\{0,1\},\quad b_i\in\Z,\quad c_i\in R_k/p^{a_i}R_k.
\end{gathered}
\]
The determinant valuation of the cross-component pairing is two, so $a_0+b_0+a_1+b_1=1$. The signature condition $\dim M_0/VM_1=1$ gives $(a_1+b_1)-(a_0+b_0)=1$. Hence $b_0=-a_0$ and $b_1=1-a_1$. The unit semilinear maps from component one to zero give $a_1\ge a_0$. If both are zero, the principal hyperbolic plane splits off and the remaining pairing has elementary exponent two, contradicting the type-two condition. If $(a_0,a_1)=(0,1)$, the two bases are $(e,f,z)$ and $(e,pf,z+c_1 f)$; the pairing modulo $p$ has rank two when $c_1\ne0$, whereas type two requires rank one. Thus $c_1=0$. If $(a_0,a_1)=(1,1)$, the unit semilinear inclusions force $c_1=0$, and there is no restriction on $c_0=c$. The two cross-pairing matrices, in the displayed ordered bases, are
\[
 C_c=\begin{pmatrix}0&p&0\\p&0&0\\c&0&1\end{pmatrix},\qquad
 C_\infty=\begin{pmatrix}0&p&0\\1&0&0\\0&0&p\end{pmatrix}.
\]
In each case they are integral of determinant valuation two and rank one modulo $p$, and the semilinear inclusions in both directions hold. This verifies the polarization, signature and all lift conditions; the fixed rational framing supplies the corresponding height-zero objects. Conversely the preceding necessary conditions give every possibility.

The source lattice $L_0=\langle e,pf,z\rangle$ is fixed in both components. Its form is $p$ times a unimodular ternary form. The lattices of \eqref{eq:pairCurveLattices} arise from adjoining $p^{-1}$ times a line in $\langle\overline{pf},\bar z\rangle$ on component zero, with component one unchanged. These points form an actual family: on the fixed source $\EE^3$ in characteristic $p$, take the universal order-$p$ additive subgroup in the indicated two-dimensional subspace of its Frobenius kernel. The latter is the direct product of three $\alpha_p$ groups. Quotient by this subgroup, which is isotropic for the source polarization; the descended polarization has type two and the signature follows from the indicated component lengths. The integral $e$ lifts, and the adjoint of $f$ on the source factors through the quotient because it pairs only with $e$ and kills the chosen subgroup. These conditions hold on the reduced parameter scheme: containment and vanishing of finite locally free group morphisms can be checked fiberwise on a reduced base. The quotient and rational framing construction therefore gives a morphism $\mathbb P^1_k\to (C^{\rm part})_k$ with the geometric-point classification above. This also proves the support dimension one everywhere: the proper map is bijective on geometric points by the fixed-framing lattice classification, hence finite and radicial onto the reduced support. There are no other points. In particular its reduced support is an integral curve of genus zero after normalization (a finite purely inseparable map of smooth curves over a perfect field preserves genus).

We check the scheme structure, using split characteristic-$p$ infinitesimal thickenings with the fixed residue crystals. At a finite $c$ write $g=pf$ and $B=p^{-1}z+c f$ in the upper component-zero basis. The Hodge hyperplane is $\langle e,g\rangle$, and the other Hodge line is $\langle z+c^{1/p}g\rangle$, up to the chosen semilinear convention. The lift of $e$ forces a deformed hyperplane to contain $e$, while the polarized lift of $f$ forces its other Hodge line into $\langle g,z\rangle$. Thus the hyperplane is $\langle e,g+sB\rangle$ and the line has nonzero $z$ coefficient. Isotropy for $C_c$ modulo $p$ forces $s=0$. There is at most one tangent parameter. At $\infty$ the Hodge flags are $\langle e,z\rangle$ and $\langle g\rangle$; write their deformations as $\langle e,z+s f\rangle$ and $\langle g+t z\rangle$. The complementary polarization $pC_\infty^{-1}$ sends the functional $f^*-s z^*$ to $-s z$ modulo $p$ in component one. Its filtration condition forces $s=0$. This is an equality on split infinitesimal thickenings, not just on perfect-field points. In particular the relative tangent dimension is at most one everywhere. Since the special-fiber support has dimension one, its actual completed local rings are regular of dimension one. The special fiber is therefore smooth and reduced, and the preceding normalization/genus argument makes it a projective line.

On $R_k/(p^2)$ the strict lift of $e$ requires it to lie in the component-zero filtration, so polarization compatibility requires its pairing with the component-one Hodge line to vanish. At a finite $c\ne0$ that pairing is $p$ times a unit modulo $p^2$, because the latter line reduces to $z+c^{1/p}g$ and the $e$-row of $C_c$ is $(0,p,0)$. At infinity it is again $p$ times a unit, by $C_\infty$ and the line $g$. Hence there is no $R_k/(p^2)$-point above any of these points. A completed local ring with special fiber $k[[t]]$ is a quotient of $R_k[[t]]$ by an ideal contained in $(p)$. If the ideal is contained in $p(p,t)R_k[[t]]$, sending $t$ to zero modulo $p^2$ gives an $R_k/(p^2)$-point. Otherwise some element is $p$ times a unit. We conclude that $p=0$ at all the indicated completed local rings.

The generic fiber has degree one by Lemma~\ref{lem:primitiveGenericDegree}, so its unique $K$-point has a specialization by properness. That specialization must be $c=0$, since otherwise its extension to $R$ would give an excluded $R/(p^2)$-point. At $c=0$ the complete local ring is again a quotient of $R[[t]]$ with ideal contained in $(p)$. The ideal is nonzero: a formally smooth relative one-dimensional local ring here would give a positive-dimensional rigid tube, contrary to finite generic fiber. The ring has dimension one; as the common scheme of two Cartier divisors in the regular three-dimensional ambient, it is a complete intersection and Cohen--Macaulay. Its ideal in the regular two-dimensional ring $R[[t]]$ is principal (by the depth formula for a height-one Cohen--Macaulay quotient). The vertical generic length is one, already proved away from $0$, so the generator has exactly one factor $p$. The horizontal generic fiber is reduced of degree one; the unique remaining factor is the ideal of the horizontal section, generated by $t-t_0$, $t_0\in pR$. This follows also by factoring in the regular local UFD, since any other factor not associated to $p$ would give another horizontal generic component or a higher generic length. Changing parameter gives $R[[t]]/(pt)$. Thus the entire partial scheme is reduced, as asserted.

Finally, in the finite $c$ case the character subspaces of the polarization kernel are the left and right radicals of $C_c$ modulo $p$, respectively $\langle e,g\rangle$ and $\langle g,e-c z\rangle$. The two forward semilinear operators have rank two there (the latter generators map to $g$ and to $e$ plus a multiple of $g$). At infinity the radicals are $\langle e,z\rangle$ and $\langle g,z\rangle$. The forward maps kill $g$ and send $z$ to $z$, so both have the same one-dimensional kernel. This proves the common-kernel statement.
\end{proof}

\subsection{The rank-four partial scheme over the exceptional point}
The map $S\to C^{\rm part}$ is the ordinary polarized subgroup functor: the upper group is $P'\times\EE_w$, and the lower quotient uses a balanced isotropic order-$p^2$ subgroup $L$ of $\ker\lambda_{P'}\times\EE_w[p]$. Its additional condition $\mathcal Y_1(f)$ is exactly annihilation of the image of $pf$ on $\EE[p]$ by $L$ (the dual quotient criterion of Proposition~\ref{prop:finiteinc}).

\begin{theorem}[The partial flag curve and its scheme structure]\label{thm:crossPartialFlagCurve}
Under (G1)--(G2) and (G4)(a)--(b), over $C^{\rm part}\setminus\{\infty\}$ the map $S\to C^{\rm part}$ is an isomorphism. Over $\infty$ the special fiber of $S$ has a central rational curve $C_*$ and $p+1$ rational curves $C_b$ indexed by the isotropic lines of the two-dimensional finite Hermitian space on $(z,w)$. Each $C_b$ meets $C_*$ at its corresponding parameter and nowhere else. The closure $C_{\rm main}$ of $C\setminus\{\infty\}$ is isomorphic to $C$ and meets $C_*$ at its $z$-parameter. All these meetings are ordinary nodes; there are no further components, embedded points or multiplicities. The full partial scheme is reduced, has the unique horizontal section above $c=0$, and is a complete intersection of the three indicated Cartier divisors.
\end{theorem}
\begin{proof}
For finite $c$, the image of $pf$ on $\EE[p]$ is a balanced isotropic order-$p^2$ subgroup of the residual polarization kernel, with nonzero lines in both characters. The forward operators are invertible on the three-dimensional character space of the full kernel, by Proposition~\ref{prop:mixedHyperbolicCurve} and the canonical summand. Any isotropic balanced subgroup perpendicular to the image must equal it: two distinct such subgroups would have independent lines in both characters, by invertibility of the forward maps, giving a totally isotropic subgroup of order $p^4$ in a perfect kernel of order $p^6$. The same assertion on the generic fiber is the Witt-index-one property of the ternary Hermitian kernel. On the open where the image of $pf$ is a closed immersion, quotient by that image gives a section of the actual forgetful functor, since it is isotropic and $f$ then lifts strictly at the lower level. For the special-fiber relative tangent test, the lower lattices on the residual part are $\langle e,f,p^{-1}z\rangle$ and $\langle e,f,z\rangle$. The fixed canonical summand is unchanged. The image of the upper Hodge line spans the lower line $z$, fixing it; the image of the upper hyperplane contains $e,w$. The lower polarization forces the hyperplane containing these vectors to annihilate $z$; the annihilator is exactly $\langle e,f,w\rangle$, so it too is fixed. The tangent fiber is zero. Properness, the singleton geometric fibers and unramifiedness therefore give a closed immersion on this open, and the section gives an isomorphism. Equivalently one can apply the finite subgroup algebraization and the finite unramified radicial criterion on each complete affine chart. This argument uses no presumed reducedness of $S$.

At $\infty$, set $g=pf$. The upper component bases are $(e,f,z,w)$ and $(e,g,z,w)$. Write $T=\langle z,w\rangle_k$ in each of the two character spaces of the polarization kernel. In the distinguished target component its kernel is $\langle e\rangle\oplus T$, and in the source component it is $\langle g\rangle\oplus T$. The forward maps kill $g$ and act on $T$ by the two Frobenius twists; the reverse maps vanish. The kernel pairing pairs $e$ with $g$ and is the standard pairing on $T$. The image of $pf$ on the kernel has only the line $g$ in the source character, the target character image being zero. Thus annihilation of this image forces the target line of $L$ to lie in $T$. Write the two lines as $L_0,L_1$ in target and source order. There are exactly two kinds of configurations:
\begin{align}
 &L_1=\langle g\rangle,\quad L_0=\langle b\rangle,\quad [b]\in\mathbb P(T);\label{eq:crossCentralLines}\\
 &\begin{gathered}L_0=\langle b\rangle,\quad L_1=\langle a+\lambda g\rangle,\quad \lambda\in k,\\
  a\in T,\ [a]\text{ isotropic},\quad [b]=[a^{(p)}]=[a^{(1/p)}].\end{gathered}\label{eq:crossLeafLines}
\end{align}
Indeed if the projection of $L_1$ to $T$ is nonzero, the forward inclusions determine $L_0$, and isotropy is the binary Hermitian equation; the $p+1$ isotropic lines are defined over $\F_{p^2}$. Conversely all configurations satisfy stability and isotropy. The point $\lambda=\infty$ on a leaf gives $L_1=\langle g\rangle$ and is its central attachment. The quotient signature follows from the balanced component lengths.

These are actual reduced parameter curves, not just a collection of point parameters. To see this, the upper residual group at infinity splits as the fixed rank-two group on $(e,f)$ and the two canonical factors on $T$ (one is $w$). The kernel on $(e,f)$ has the two additive character lines, one of them $g$. The kernel on $T$ is $\EE^2[p]$. On the central curve first quotient by the fixed order-$p$ subgroup of character line $g$, and then by the varying order-$p$ subgroup $H_b$ of the canonical Frobenius kernel $\alpha_p^2$. This gives the family over the projective line of subgroups. On a leaf first quotient by the fixed subgroup $H_b$ and then by a varying order-$p$ subgroup of the two-dimensional additive subgroup on the source-character lines $\langle a,g\rangle$ modulo $H_b$. The latter is a fixed copy of $\alpha_p^2$: the forward maps on $a$ are killed in the quotient, as are all maps on $g$. These constructions give actual subgroup families over the projective lines, including the attachment points, by the height-one additive subgroup construction. Isotropy and the specified lift conditions hold on the reduced family by their fiberwise verification; the signature and framing follow from the polarized quotient functor. Their image comprises exactly the indicated reduced fiber. The parameterizations on the reduced components have inverses: after the fixed quotient, the variable subgroup is a subgroup of a fixed $\alpha_p^2$, and its Lie line recovers it. For clarity, over a reduced base an order-$p$ finite locally free subgroup with all fibers additive in a fixed $\alpha_p^2$ has a Lie line subbundle of the constant two-space. This follows by taking the cotangent matrix at the identity, whose rank is constant on a reduced base; the resulting line defines its additive subgroup. The two subgroups agree because the inclusion conditions are fiberwise equalities of finite locally free Hopf algebras over a reduced base. The same argument works on the central family after removing the fixed character subgroup. Thus the actual reduced exceptional components are projective lines, and the parameters here are subgroup parameters, not assumed separable coordinates deduced from perfect-field Dieudonn\'e data alone.

It remains to check reducedness and the junctions. We give necessary equations in the universal split characteristic-$p$ two-jet; write $A$ for the special-fiber local ring at the point and $\mathfrak m$ for its maximal ideal. On the split thickening $A/\mathfrak m^3\to k$ the ideal $J=\mathfrak m/\mathfrak m^3$ has $J^3=0$. The formulas $\gamma_2(x)=x^2/2$ and $\gamma_j(x)=0$ for $j\ge3$ give divided powers on $J$, since $2$ is invertible and every product of three elements of $J$ vanishes. This also covers $p=3$. The fixed upper crystal at infinity has flags $F_0=\langle e,z,w\rangle$ and $F_1=\langle g+t z\rangle$, by the calculation in Proposition~\ref{prop:mixedHyperbolicCurve} and the fixed summand. In the following calculations all pairing and isogeny matrices on that split thickening are their fixed crystalline matrices modulo $p$. Necessity of the equations suffices, by the ordinary-node criterion of Lemma~\ref{lem:twojet}. 

On the central curve choose a lift $b$ and a complementary vector $d_0$ in $T$, set $B=p^{-1}b$, and write $c_0=b^{(1/p)}$ for its inverse Frobenius line in the other component (residue notation only). The lower lattices have bases $(e,f,B,d_0)$ and $(e,f,z,w)$. The first flag at the point is $\langle e,f,d_0\rangle$ and the second is $\langle c_0\rangle$, by the semilinear maps. Compatibility with the upper hyperplane forces the deformed first flag to contain $e,d_0$, hence it is $\langle e,d_0,f+sB\rangle$. The polarized lift of $f$ forces the second line into $\langle f,z,w\rangle$; its pairing with $e$ excludes its $f$ coordinate. Write it $\langle c_0+r c_0'\rangle$ for a complementary vector $c_0'\in T$. The upper component-one map sends $g$ to zero and $z$ to $z$, so compatibility requires $t z$ in this line. If $c_0\not\parallel z$ this gives $t=0$; if $c_0=z$ it gives $tr=0$. In the basis $(f,z,w)$ of the lower component-one subspace, the variable line and the image of the upper line are represented by the columns
\[
 \begin{pmatrix}0\\ (c_0+r c_0')_z\\ (c_0+r c_0')_w\end{pmatrix},
 \qquad
 \begin{pmatrix}0\\t\\0\end{pmatrix}.
\]
Their $2\times2$ minors vanish. Thus if the first line specializes to $z$, we may use $c_0'=w$ and the only nontrivial minor is $tr$ (up to sign). Otherwise the coefficient of $t$ in one of these minors is a unit. In the pairing with the lower component-zero flag, its fixed generators $e,d_0$ pair trivially with the variable line modulo $p$. The remaining row, from $f+sB$, restricts on $\langle z,w\rangle$ to $s(b_z,b_w)$ in the fixed crystal. Pairing with $f+sB$ gives the exact relation on the two-jet
\[
 s\, b^T(c_0+r c_0')=0.
\]
If $b$ is nonisotropic the coefficient of $s$ is a unit, so $s=0$. At an isotropic $b$, its constant term is zero and the coefficient of $r$ is a unit, giving $sr=0$. Consequently the only possibilities with two tangent parameters on the central component are $b=z$ (parameters $t,r$ with $tr=0$) and the $p+1$ isotropic parameters (parameters $s,r$ with $sr=0$). All other central points have at most one parameter.

On a leaf away from its attachment use the notation of \eqref{eq:crossLeafLines} and lift $a,b$ with $b^Ta=0$; this is possible for the two orthogonal residue lines. Use lower bases $(e,f,B,d_0)$ and $(e,g,H,a')$, with $B=p^{-1}b$, $H=p^{-1}(a+\lambda g)$ and $a'$ a complement to $a$ in $T$. At the point the lower hyperplane contains $e,d_0$ and a line of the form $B+\mu f$, while the lower Hodge line is $\langle g\rangle$. These descriptions follow from $V$ on the two lattices; in particular $p f=g$ gives the latter line. In a deformation the upper hyperplane requires the lower hyperplane to be $\langle e,d_0,B+s f\rangle$ (with $s$ centered at its point value). The image of the upper line $g+t z$ has unit $g$ coefficient in the lower lattice, so determines the lower line. Its pairing with $B+s f$ is $t b^T z$ modulo $p$ (using the actual images of $z$ and $g$). This coefficient is nonzero: an isotropic line $b$ in the standard binary form has both coordinates nonzero. Thus $t=0$. Only the single hyperplane parameter remains. This proves the tangent bound at every noncentral point of a leaf.

The reduced closure of the main curve is a nonconstant proper curve over $C$ and must meet the exceptional fiber; away from the exceptional fiber it is already isomorphic to $C$. Its reduced irreducible component has finite fibers over $C$, since it is a nonconstant map of integral curves, and is birational. Thus it is isomorphic to the normal curve $C$. At every central point except $b=z$ and the isotropic attachments the tangent bound one excludes another component. At an isotropic attachment the two distinct exceptional components already occur; the two-jet node bound and the multiplicity argument in Lemma~\ref{lem:twojet} exclude any third component there. At a noncentral leaf point the tangent bound also excludes another component. Hence the main curve attaches at $b=z$. The two-jet node bounds now apply at every indicated attachment, yielding the actual node rings; all other points of the special fiber have dimension one and tangent bound one and are smooth. This proves reducedness of the entire special fiber, not only of its point-set parameterization. On the exceptional fiber the completed local rings of the entire partial formal scheme are killed by $p$ already, because they lie over the neighborhood of $\infty$ on $C^{\rm part}$ where Proposition~\ref{prop:mixedHyperbolicCurve} proves $p=0$. Thus there is no additional mixed-characteristic thickening at the nodes or other exceptional points. Away from the exceptional fiber the scheme is the previously proved isomorphic open of $C^{\rm part}$. This proves reducedness and the claimed horizontal section. The actual common scheme has dimension one in the regular formal space of dimension four; its three Cartier equations therefore form a regular sequence. Their partial Koszul product is its structure sheaf.
\end{proof}

\paragraph{Completed local rings and multiplicities.}
For clarity, the conclusions of Theorem~\ref{thm:crossPartialFlagCurve} give the following list at geometric closed points, with $R_k=W(k)$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Point of the partial scheme & Completed local ring\\
\midrule
Horizontal section meeting $C_{\rm main}$ & $R_k[[u]]/(pu)$\\
$C_{\rm main}\cap C_*$ & $k[[u,v]]/(uv)$\\
$C_*\cap C_b$ for each of the $p+1$ leaves & $k[[u,v]]/(uv)$\\
Other closed points of the special fiber & $k[[u]]$\\
\bottomrule
\end{tabular}
\end{center}
At a vertical junction let $\mathfrak m$ be the maximal ideal of the completed ring. The two parameters in (G4)(b) span $\mathfrak m/\mathfrak m^2$ and hence generate $\mathfrak m$. Their product vanishes in $\mathfrak m^2/\mathfrak m^3$. The two reduced branches give the reverse multiplicity bound $e\ge 2$, so Lemma~\ref{lem:twojet} gives the displayed isomorphism after a possible change of parameters. The equality $p=0$ near the exceptional fiber follows by pullback from $C^{\rm part}$. At the horizontal junction, the isomorphism over finite $c$ instead transports the mixed-characteristic ring of Proposition~\ref{prop:mixedHyperbolicCurve}. Every minimal prime in the table has generic length one. This explains the coefficients used in the next intersection calculation.

\subsection{Lie degrees and the complete arithmetic equality}
Let $\mathcal L$ denote the distinguished Lie quotient line of the type-one lower group on $S$. It is the inverse of the natural conormal line of the final $\mathcal Z_1$ divisor on its zero locus, up to the constant source factor (Lemma~\ref{lem:conormal}).
\begin{lemma}[Degrees on the three kinds of vertical components]\label{lem:crossLieDegrees}
Under the bundle and framing comparisons of (G4)(c) on the preceding curve, one has
\[
\begin{gathered}
 \deg(\mathcal L|_{C_{\rm main}})=0,\qquad
 \deg(\mathcal L|_{C_*})=-p,\\
 \deg(\mathcal L|_{C_b})=1\quad\text{for each of the $p+1$ leaves}.
\end{gathered}
\]
\end{lemma}
\begin{proof}
On the main curve $L$ lies in the residual kernel and $f$ lifts strictly to the lower residual group; both are closed conditions that hold on the dense open already computed, hence on the reduced curve. Together with $e$ this splits a principally polarized canonical hyperbolic plane at the lower residual group. The remaining residual factor is principal of rank one with fixed framing, thus the fixed rank-one moduli object, and the $w$ factor remains canonical. Its distinguished Lie line is constant. This proves the first degree, including at the attachment.

On the central curve the fixed quotient of the $(e,f)$ block by the source-character subgroup gives a canonical principally polarized hyperbolic plane of complementary signature, as is seen from its two lattices both equal to $\langle e,f\rangle$. The other factor is the family $Q=\EE^2/H$ where $H\subset\ker F_{\EE^2}$ is the tautological additive order-$p$ subgroup on the projective line. Here $F$ is relative Frobenius over this characteristic-$p$ curve. The isogeny $\gamma:\EE^2\to Q$ factors Frobenius as $F=\delta\gamma$ with $\delta:Q\to(\EE^2)^{(p)}$. The kernel of $\delta$ is $(\ker F)/H$, additive of order $p$, with the same Lie character as the original $H$, opposite to the distinguished character. Consequently the differential of $\delta$ is injective on the distinguished Lie line, with rank one on every geometric fiber. Naturality gives $F_Q=\gamma^{(p)}\delta$. Since the differential of relative Frobenius is zero, the image of this Lie line lies in the kernel of $\operatorname{Lie}(\gamma^{(p)})$ in the distinguished character, which is exactly $\operatorname{Lie}(H^{(p)})$ by the tangent exact sequence of the kernel. It is the Frobenius pullback of the tautological line $\operatorname{Lie}(H)=\OO(-1)$ in the constant source Lie space, with the character changed by Frobenius. Since both lines have rank one and the map is nonzero in every fiber, this is an isomorphism of line bundles. Its degree is $-p$. The fixed hyperbolic plane contributes no distinguished Lie factor.

On a leaf, first quotient the fixed upper group by the fixed $H_b$. This yields a constant intermediate group whose distinguished Lie space has rank two: its component-zero lattice was enlarged by one and component one was unchanged. The remaining subgroup of order $p$ varies in the fixed additive two-space described in the preceding proof. Its Lie line is tautological $\OO(-1)$, and lies in the distinguished Lie two-space of the intermediate group. For the last quotient the target distinguished Lie rank is one; the kernel of the differential is precisely the Lie of the kernel subgroup. The differential is therefore fiberwise surjective in this character and realizes the lower Lie line as the quotient of the constant two-space by that tautological line. Its degree is $+1$. The inverse subgroup parameterizations in Theorem~\ref{thm:crossPartialFlagCurve} ensure that these are degrees on the actual reduced components, without an unaccounted purely inseparable degree.
\end{proof}

\begin{theorem}[The primitive cross-sign geometric value and the defect-one identity]\label{thm:primitiveCrossAllDefects}
Assume (G1)--(G2) and (G4). Then for every $d\ge1$,
\begin{equation}\label{eq:primitiveCrossAllDefects}
 \boxed{I_4(B_{\rm pr}(d))=d+1.}
\end{equation}
At $d=1$ this equals $\mathcal A_4(B_{\rm pr})=2$ by Proposition~\ref{prop:primitiveAnalytic}. The geometric defect increment is one starting at $d=1$.
\end{theorem}
\begin{proof}
The three fixed factors give $\OO_S$ by Theorem~\ref{thm:crossPartialFlagCurve}. The proper one-dimensional partial scheme is reduced with the described horizontal section and vertical components. In its coherent group its structure sheaf class is the sum of the structure sheaf classes of those components modulo finite-support classes (by restriction to the components or normalization and finite-support devissage). The remaining Cartier resolution, on any finite-support coefficient, has Euler characteristic zero: its two locally free terms have equal rank and their restrictions to each closed point have the same length. Thus those terms do not affect the top supported Euler characteristic. This argument does not assert equality of the ordinary final schemes with a disjoint union.

The vector $z$ lifts at the upper group at every geometric point of the vertical curve, by \eqref{eq:pairCurveLattices}, and hence at the lower group by composition. Since each vertical component is reduced, the closed lift condition holds on the entire component. This is true also for $p^{d-1}z$. The final restricted Cartier differential is therefore zero there, and the two terms are the structure sheaf and the inverse distinguished Lie line, by the natural conormal identification. Riemann--Roch on each smooth projective curve gives contribution $\deg\mathcal L$. The sum of all vertical contributions is consequently
\[
                 0-p+(p+1)=1.
\]
On the horizontal section, which lies in the open where $L$ is the image of $pf$, both $e$ and $f$ lift strictly to the lower residual principal group. They split the unimodular hyperbolic canonical plane, leaving the rank-one principal complement of fixed signature and framing, together with the fixed modular $w$ summand. The remaining vector $p^{d-1}z$ is orthogonal to these canonical factors and has norm valuation $2d-1$. Its lift condition on the horizontal section is precisely the rank-one hyperspecial special cycle, of length $d$ by the rank-one case of the known local Kudla--Rapoport formula (or its integral-overlattice formula, as in the rank-one normalization in Subsection~\ref{sec:cyclic}). The rank-one moduli base and the horizontal section are both $\operatorname{Spf}R$ with the same structural map; thus no ramification factor is introduced. Adding the horizontal and vertical contributions gives $d+1$. At $d=1$, Proposition~\ref{prop:primitiveAnalytic} gives the independent analytic value $2$, establishing the defect-one equality. The separate $-p$ and $p+1$ terms show why disregarding exceptional positive-dimensional fibers would give the wrong intersection number.
\end{proof}

\section{The unit-cross initial value}\label{sec:unitCrossMain}
\subsection{Unit-cross density evaluation}\label{sec:integralBaseElimination}
Put $B(C)=\left(\begin{smallmatrix}0&C\\C^*&0\end{smallmatrix}\right)$, for a permutation matrix $C$ of size two.

We compute the unit-cross analytic value independently of the Fourier reduction. The calculation also applies to the unit antidiagonal cross matching. Put $B=B(C)$ for $C=I_2$ or $C=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$. Then $D=pB$, $d=1$, and the secondary form on $L/pL$ is the nonsingular split four-dimensional Hermitian form $B\bmod p$. Write $M_0^{\rm count}=q^3(q^2-1)(q+1)$ for the normalization count of Subsection~\ref{sec:extremeanalytic}, to avoid confusing it with a short lattice.
\begin{theorem}[Unit-cross analytic value]\label{thm:lastRankFourAnalytic}
For both unit cross matchings in rank four,
\[
 \boxed{\mathcal A_4(B)=2.}
\]
The geometric evaluation is independent of this finite density calculation.
\end{theorem}
\begin{proof}
Use the defect-one polynomial of Theorem~\ref{thm:height3analytic} and the center expansion of Corollary~\ref{cor:truncation}. In the original lattice the reduced modular Gram is zero, so a map to the three-dimensional nonsingular modular space has image either zero or an isotropic line. The zero map contributes to $A_4$. For a nonzero map its kernel $K$ is a hyperplane containing $v_1$. Its perpendicular for the secondary form is a line in $v_1^\perp$. There are $q^3+q^2+1$ isotropic lines and $q^4-q^3$ nonisotropic lines in this three-dimensional degenerate space: quotient its radical $\langle v_1\rangle$, and lift each line in the nonsingular plane in $q^2$ ways. The corresponding $h$ in the saturation formula is respectively four or three. The image line must equal the first standard flag line if $v_2$ or $v_3$ has nonzero image, because a three-dimensional nonsingular Hermitian space has Witt index one. Only for $K=\langle v_1,v_2,v_3\rangle$ can the image line be arbitrary among the $q^3+1$ choices; this exceptional kernel has isotropic perpendicular in both cross matchings. Counting nonzero linear maps to each fixed line gives
\[
 A_2=0,\quad A_3=(q^2-1)(q^4-q^3),\quad
 A_4=1+(q^2-1)(2q^3+q^2+1).
\]
The length-one integral extensions correspond to isotropic lines $\ell$ of the secondary form. In the extended lattice the reduced form has rank two and the secondary form on its two-dimensional radical is nonsingular. The modular map has exactly that radical as kernel: rank three would give reduced Gram rank three, and rank two must have nonsingular image. The original vectors in the nonsingular binary quotient are on one isotropic line with their coordinates proportional to $B(\ell,v_i)$ modulo $p$. Thus $v_1$ must be orthogonal to $\ell$, and the image of that binary line must be the first flag line unless $\ell\perp\langle v_1,v_2,v_3\rangle$. For a specified line image there are $q^3(q^2-1)$ embeddings of the nonsingular binary quotient into the three-dimensional modular space (count by the unitary group order and its transitive action on isotropic lines). The unique exceptional $\ell$ permits $q^3+1$ line images. Hence
\[
 C_2=q^3(q^2-1)(2q^3+q^2+1).
\]
The normalized main derivative is consequently
\[
 \frac{(1+q)A_3+(1+q)(1-q^2)A_4+C_2}{M_0^{\rm count}}=2-q.
\]

For the even center, every self-dual extension is given by an isotropic plane $L_0$ in the secondary form (there are $(q+1)(q^3+1)$). In its reduction the images $x_i$ of the original vectors span an isotropic plane $R$, with original reduction kernel $L_0$. Write $S=\langle x_1,x_2,x_3\rangle$, of dimension one or two. For the cut-free even weight $\beta_0=(-2,0,0,2)$ the flag consists of a line $E_1$ in an isotropic plane $E_2$, with $x_1\in E_1$, $x_2,x_3\in E_2$, $x_4\in E_1^\perp$. Its count is
\[
 1+q\,\mathbf1_{\dim S=1}+q^2\,\mathbf1_{x_1=0}.
\]
Indeed if $x_1\ne0$ the line is forced and the planes containing $S$ number one or $q+1$. All original images pair trivially with $x_1$. If $x_1=0$, each plane containing $S$ has exactly one line perpendicular to $x_4$, except for the plane $R$, which has $q^2+1$ such lines. Now $\dim S=1$ is equivalent to $L_0\subset\langle v_1,v_2,v_3\rangle$, or to $L_0$ containing its isotropic perpendicular line. There are $q+1$ such planes; there are also $q+1$ containing $v_1$. Therefore the total flag count for $\beta_0$ is $(q+1)^2(q^2+1)$. For the single-cut even weight $(0,0,0,0)$, $E_2=R$ is forced and $E_1$ is arbitrary in it, giving total $(q+1)(q^3+1)(q^2+1)$. With the signed coefficients of the center formula the contributions are
\[
\begin{gathered}
 \frac{q}{(q+1)^2}(q+1)^2(q^2+1)=q(q^2+1),\\
 -\frac{(q-1)q^3}{(q^3+1)(q^4-1)}(q+1)(q^3+1)(q^2+1)=-q^3.
\end{gathered}
\]
Their sum is $q$. Adding the main derivative gives exactly two. This is a uniform symbolic count, not an extrapolation from small residue fields. It uses no evaluation of the geometric side.
\end{proof}

\subsection{Two-anchor incidence and its equations}\label{sec:unitCrossGeometry}
We work with the full compatible height-zero PEL chain over $F_0=\Q_p$, $p>2$. We specify the two-anchor incidence problem and its coordinate equations first, prove its moduli interpretation by explicit subgroup reconstruction, and then classify the resulting scheme.

\subsubsection{A two-anchor presentation on the entire ordinary intersection}
Let $H=\left(\begin{smallmatrix}0&I_2\\ I_2&0\end{smallmatrix}\right)$, and let $(v_1,v_2,v_3,v_4)$ be a basis with this Gram matrix. Write $P=X_3$, $Q=X_1$, $G= P^\vee$ (with conjugate action), and $\gamma:P\to Q$ for the chain isogeny. Use the compatible polarizations $\lambda_P=\gamma^\vee\lambda_Q\gamma$, $\lambda_G\lambda_P=[p]$. The four factors are $\mathcal Z_3(v_1),\mathcal Z_1(v_2),\mathcal Y_1(v_3),\mathcal Y_3(v_4)$. Denote their actual ordinary common scheme by $Z$. Since $pH$ has all elementary exponents one, Proposition~\ref{prop:anchor} gives $p\OO_Z=0$, scheme-theoretically. In particular it suffices to work over arbitrary characteristic-$p$ test bases. Let $A=\EE^4$ with the fixed modular polarization $pH$ and write $A_-,A_+$ for the first and last two canonical factors. Use separate copies of this source when convenient, with the same coordinate basis $e_1,\ldots,e_4$. Put $s=\operatorname{diag}(1,1,p,p)$ and $t=\operatorname{diag}(p,p,1,1)$. Their adjoint relation for $H$ is $s^*=t$, and $s^*s=p$.

\begin{theorem}[Two constant-source anchors]\label{thm:unitCrossTwoAnchors}
In the stated quotient and framing setting, $Z$ represents pairs of isotropic finite locally free scalar-stable subgroups $J,J'\subset A[p]$, each of order $p^3$ and of character-coordinate ranks $(\rk U,\rk B)=(1,2)$, subject to
\begin{equation}\label{eq:unitCrossGroupConditions}
 J\subset (\EE_3[p])^\perp,\qquad J'\subset (\EE_1[p])^\perp,
 \qquad s(J^\perp)\subset J'.
\end{equation}
Here $\EE_i$ is the $i$th coordinate canonical factor, $\perp$ uses the fixed perfect modular-kernel pairing, and the last inclusion is an equality of the indicated containment functors on all test schemes. Equivalently its adjoint version is $t(J'^\perp)\subset J$. No flatness of either projected image is required.
\end{theorem}
\begin{proof}
The direct reconstruction of the actual constant-source kernels and their pairings is given in Theorem~\ref{thm:actualTwoAnchorAudit}. Its proof uses the statement here only to name the incidence functor, and does not assume its identification with the moduli problem.
\end{proof}
\begin{lemma}[Coordinate equations for projection containments]\label{lem:unitCrossProjection}
For scalar-stable subgroups in a constant kernel with the flat coordinates of the direct subgroup calculation below, and a fixed coordinate projection $r$ defined over $\F_p$, the containment $r(K)\subset K'$ is equivalent to $r(U_K)\subset U_{K'}$ and $r(B_K)\subset B_{K'}$. These are subbundle-map equations; the images themselves may have jumping ranks.
\end{lemma}
\begin{proof}
Necessity follows by the intersection and quotient maps. For sufficiency pass to the quotient by the additive kernel $\alpha_p(B_{K'})$. The map from $K$ kills $\alpha_p(B_K)$ by the second condition and thus gives a homomorphism from $\alpha_p(U_K)$. Its projection to the additive quotient factors through $\alpha_p(U_{K'})$ by the first condition. Compare it with the unique section describing $K'$ in that quotient, composed with $r:U_K\to U_{K'}$. The difference takes values in $\alpha_p(T/B_{K'})$, where $T$ denotes the original additive-coordinate space. A scalar-equivariant homomorphism between these two height-one additive groups is zero: it is linear by the primitive-polynomial calculation in the direct subgroup calculation in Subsection~\ref{sec:unitCrossAnchorAudit}, and the scalar characters are distinct. Thus the maps agree and the containment holds. This proof does not presume the projected image to be flat.
\end{proof}

Identify the two coordinate spaces of $A[p]$ with $k^4$, with bilinear pairing $H$. The first annihilator condition gives $U,B\subset V_0=\langle e_2,e_3,e_4\rangle$; the second gives $U',B'\subset\langle e_1,e_2,e_4\rangle$. Apply the fixed involution exchanging $e_1,e_3$ and $e_2,e_4$ to the primed coordinates, so both are now in $V_0$. Use projective coordinates
\[
 u=(a:b:c),\quad B=\ker(A_0 x_2+B_0 x_3+C_0 x_4),
\]
with primed copies, where $(a:b:c)$ parametrizes $U$ and $(A_0:B_0:C_0)$ parametrizes the annihilator row of the plane $B$ in $V_0$. In the next formulas use $A_0,B_0,C_0$ to distinguish the row coordinates from the canonical source and its subgroups. The restriction of the bilinear pairing to $V_0$ exchanges $e_2,e_4$ with radical $e_3$. The isotropy and the two Frobenius inclusions of Theorem~\ref{thm:rankThreeKernelAudit} give
\begin{equation}\label{eq:unitCrossIncidence1}
 \begin{gathered}
 cB_0=aB_0=cC_0-aA_0=0,\\
 A_0a^p+B_0b^p+C_0c^p=0,\qquad
 A_0^pa+B_0^pb+C_0^pc=0,
 \end{gathered}
\end{equation}
and the same equations with primes. The annihilator $B^\perp$ in the four-space is spanned by $e_3$ and $B_0 e_1+C_0 e_2+A_0 e_4$, interpreted locally with a normalized row. Projection to the first two coordinates followed by the primed exchange therefore gives the further equations
\begin{equation}\label{eq:unitCrossIncidence2}
 a'B_0=a'C_0=b'C_0-c'B_0=0,\qquad
 aB_0'=aC_0'=bC_0'-cB_0'=0.
\end{equation}
Indeed the first triple is the projected containment for the quotient coordinate of $J^\perp$; the second triple is the adjoint of the projected containment for its additive coordinate. Lemma~\ref{lem:unitCrossProjection} and the pairing theorem justify the equations scheme-theoretically, including at rank jumps. Thus \eqref{eq:unitCrossIncidence1}--\eqref{eq:unitCrossIncidence2} give a closed incidence presentation of $Z$ in a product of four projective planes.

\subsection{Canonical source kernels and polarized reconstruction}\label{sec:unitCrossAnchorAudit}
The following calculation establishes the subgroup profile required for $B_*$ directly in the fixed canonical source.

\subsubsection{The canonical kernel and its pairing}
Throughout this section $F_0=\Q_p$, $F/\Q_p$ is unramified quadratic, $p>2$, and $k$ is the algebraically closed residue field of the framing base. The fixed source $\EE$ of signature $(0,1)$ in \cite[Definition 3.4 and Section 3.2]{CHLZ} is the canonical height-one formal $\OO_F$-module, using the corresponding embedding of $\OO_F$ in its coefficient ring. Its $p$-divisible group has height two. The standard Lubin--Tate existence and uniqueness theorem \cite{LT65} permits the coordinate with $[p](X)=pX+X^{p^2}$; use the conjugate embedding if necessary to retain the signature. In this coordinate the Teichm\"uller action is linear by uniqueness of the endomorphism commuting with $[p]$ with specified linear coefficient. Let $\chi$ denote its faithful residue character.

\begin{lemma}[Explicit canonical $p$-kernel]\label{lem:LTcanonicalAudit}
After reduction to $k$, put $E=\EE[p]$, $y=x^p$, and $T=\ker(x\mapsto y)$. There is a presentation, in the indicated Lubin--Tate coordinate,
\begin{equation}\label{eq:LTcanonicalAudit}
 k[E]=k[x]/(x^{p^2}),\qquad \Delta y=y_1+y_2,\qquad
 \Delta x=x_1+x_2-C_p(y_1,y_2),
\end{equation}
where $C_p(X,Y)=((X+Y)^p-X^p-Y^p)/p$ is reduced modulo $p$ after taking the integer quotient. In particular $T=\alpha_p$ has character $\chi$, and $E/T=\alpha_p$ has character $\chi^p$. If $H$ is the split unitary Gram matrix on the four copies of $\EE$, the perfect pairing on $E^4$ induced by the principal source polarization with matrix $H$ pairs the additive kernel $T^4$ and its quotient by a fixed nonzero scalar times the bilinear matrix $H$ in their canonical coordinate bases. Replacing the polarization by its negative changes only the common scalar. These assertions persist after arbitrary characteristic-$p$ base change.
\end{lemma}
\begin{proof}
Write $r=p^2$. The first possible nonlinear homogeneous piece $P_r(X,Y)$ of the formal group law has degree $r$ by Teichm\"uller equivariance, and the next possible degree is $2r-1$. Comparison in degree $r$ in the identity $[p](\mathcal F(X,Y))=\mathcal F([p]X,[p]Y)$ gives
\[
 p(1-p^{r-1})P_r=X^r+Y^r-(X+Y)^r.
\]
For $0<i<p^2$, the valuation of $\binom{p^2}{i}$ is $2-\val_p(i)$: use $\binom{p^2}{i}=(p^2/i)\binom{p^2-1}{i-1}$ and reduce the last factor modulo $p$. Thus only exponents $i=pj$ survive division by $p$ and reduction. For $1\le j<p$, $p^{-1}\binom{p^2}{pj}\equiv p^{-1}\binom{p}{j}\pmod p$, by the same formula and Lucas' binomial congruence. Consequently $P_r\equiv-C_p(X^p,Y^p)\pmod p$. On the truncated tensor product all terms of degree at least $2r-1$ are zero. Taking the $p$-th power gives the primitive formula for $y$. This proves the actual Hopf presentation without an assumption about a Raynaud structure constant.

Let $e_0$ be the perfect alternating pairing on $E$ induced by the principal polarization of the canonical source. The norm-one subgroup of the scalar group preserves it by the Rosati relation. Its restriction to $T\times T$ is trivial: a pairing of additive height-one kernels corresponds by Cartier duality to a bilinear scalar, and simultaneous scaling by a norm-one element $\zeta$ with $\zeta^2\ne1$ forces that scalar to be zero. Since $|T|^2=|E|$, $T$ is its own annihilator. Thus the pairing of $T$ with $E/T$ is perfect and is a nonzero bilinear scalar in the displayed coordinates. For the source with matrix $H$, the principal polarization is the product source polarization composed with the integral endomorphism $H$; all its entries are zero or one. The cross pairing is therefore the same scalar times $H$. The additive kernels, quotient maps and pairings used in this proof are defined as group schemes, so the identities are preserved by any base change. The assertion concerns the perfect pairing on the kernel of the modular source polarization $p\lambda_H$ (up to sign); this is the usual $p$-kernel pairing associated to $\lambda_H$.
\end{proof}

\subsubsection{Finite subgroups of the required profile}
We give an independent proof for order $p^3$ subgroups, avoiding the general automatic-flatness argument. Write $E^r$ for a fixed canonical product over $k$, $r\ge2$, and use $x=(x_i)$ and $y=x^{[p]}$. For a rank-two subbundle $B$ of the additive coordinate space, $B^{[p]}$ is its coordinate Frobenius pullback, not an inverse Frobenius. Similarly write $U^{[p]}$ for a line subbundle.

\begin{theorem}[Order-$p^3$ subgroups with quotient signature one]\label{thm:rankThreeKernelAudit}
Let $A=\EE^r_k$. Over any characteristic-$p$ $k$-scheme, scalar-stable finite locally free subgroups $J\subset A[p]$ of order $p^3$ for which $A/J$ has signature $(1,r-1)$ are represented by pairs of locally direct summands
\[
 \rk U=1,\quad \rk B=2,\qquad U\subset B^{[p]},\quad U^{[p]}\subset B.
\]
More precisely $J\cap T^r=\alpha_p(B)$ and its image under $y$ is $\alpha_p(U)$, with exact finite flat quotient. Locally, if $u$ is a generator of $U$ and $q$ is a full-rank matrix with kernel $B$, the subgroup itself is given by the equations $y=u t$, $t^p=0$, $qx=0$ inside $E^r$ (with $t$ uniquely determined by $y$). For a modular principal-source pairing with matrix $H$ as in Lemma~\ref{lem:LTcanonicalAudit}, isotropy is exactly $\beta(B,U)=0$, where $\beta(b,u)=b^tHu$. All these claims include nonreduced test bases.
\end{theorem}
\begin{proof}
First work over an algebraically closed geometric field. Intersection with the additive kernel and image in its additive quotient are subspaces $B,U$ of dimensions $b,a$ with $a+b=3$. The quotient of $E^r$ by $\alpha_p(B)$ has coordinate algebra
\[
 k[X,y]/(y_i^p,\ X^{[p]}=q^{[p]}y),\qquad X=qx.
\]
Indeed after an invertible linear change of $x$-coordinates, the invariants under the translations in the $B$ directions are precisely the polynomials in the $p$-th powers of those coordinates and the remaining coordinates. The same proof works over a ring, with an adapted local basis: in a monomial of degree less than $p$ in a translated variable, the coefficient of its translation parameter detects every positive exponent by a unit; distinct monomials cannot cancel it. The quotient is a finite locally free additive-group torsor. A subgroup with these two flat coordinates induces a section over its image $\alpha_p(U)$; augmentation elements of the latter have zero $p$-th powers. Hence the power relation gives $U\subset B^{[p]}$, so $a\le b$. The only profiles for order $p^3$ are $(0,3)$ when this exists, or $(1,2)$. To identify the signature, use covariant Dieudonn\'e lattices over the geometric field. The two character lengths of the kernel are $b,a$, respectively, since the additive subgroup and quotient have opposite scalar characters. In the convention in which the complementary source has distinguished Lie dimension zero, the change in $\dim M_0/VM_1$ under the lattice extension is $b-a$: the index of $M_0$ increases by $b$ and the index of $VM_1$ increases by $a$, because $V$ is an injective semilinear map of the rational modules. Thus the required signature forces $(1,2)$. This also proves the converse signature assertion on fields; locally free Lie eigenspaces then give the required Kottwitz condition on the whole base. The strict $\Z_p$ action is automatic in the present absolutely unramified base.

We now establish the flat coordinates over an arbitrary test scheme, locally near a point of that scheme. Choose a coordinate projection $f:J\to E$ whose induced projection on the geometric line $U$ is nonzero. It is surjective on that fiber: a proper subgroup of the one-dimensional local group $E$ has order at most $p$, and the unique subgroup of order $p$ is $T$ (the only quotient ideal of the required colength in $k[x]/x^{p^2}$ is $(x^p)$). Its image would have zero $y$-coordinate, which is excluded. The finite group quotient theorem over fields makes this map finite faithfully flat of degree $p$. Lift an algebra-module basis of its fiber to the coordinate algebra of $J$. The induced map from $\OO_E^{\oplus p}$ to $\OO_J$ is an isomorphism after shrinking by the determinant test on finite locally free base modules of rank $p^3$. It is a module map over $\OO_E$, hence $f$ is finite locally free of degree $p$ over this neighborhood.

Let $K=\ker f$, of order $p$. Its geometric fiber is contained in $T^r$, because the projection on the quotient line is an isomorphism. Choose a coordinate $x_i$ which generates the coordinate algebra of this geometric additive line. The powers $1,x_i,\ldots,x_i^{p-1}$ are a basis of $\OO_K$ near the point by the same determinant test. They are Teichm\"uller eigenvectors of weights $1,\chi,\ldots,\chi^{p-1}$. None has weight $\chi^p$, so every $y_j=x_j^p$ restricts to zero on $K$ by the character projectors; this argument needs no reducedness of the base. Thus $K\subset T^r$ exactly. The homomorphism $y:J\to\alpha_p^r$ kills $K$, so by the fppf quotient property it factors through $f:J\to E$. Each component of this equivariant map from $E$ to $\alpha_p$ is a multiple of $y$ in its coordinate algebra: the character $\chi^p$ occurs exactly once among $1,x,\ldots,x^{p^2-1}$, and $y$ is primitive. The chosen component is $y$ itself, so the coefficient vector is a split line $U$, and the kernel of the factored map is $T$. Consequently $J\cap T^r=f^{-1}(T)$ is finite locally free of rank $p^2$ and $J/(J\cap T^r)=\alpha_p(U)$, with the displayed closed image. This proves flatness of both coordinates by a special order-$p$ kernel argument, not by the general constant-kernel flatness theorem.

A finite locally free subgroup of $\alpha_p^r$ whose geometric fiber is a two-plane is $\alpha_p(B)$ for a unique two-plane subbundle $B$: choose two coordinate projections which are an isomorphism on the fiber, use the equal-rank determinant test, and write the other coordinates as primitive polynomials in the two truncated variables. A primitive polynomial in the additive truncated algebra is linear over any base, since any monomial of total degree at least two admits a nontrivial split of its exponents with unit binomial coefficients and these tensor monomials cannot cancel. This proves the asserted subbundle description and also gives uniqueness on overlaps.

Use the quotient presentation above with this $B$. The section over the one-dimensional $\alpha_p(U)$ sends $y_i$ to $u_i t$ and $X_j$ to an augmentation polynomial in $t$ of weight $\chi$. As $t$ has weight $\chi^p$, no exponent in $1,\ldots,p-1$ has the required weight: it would have to be congruent to $p$ modulo $p^2-1$. Thus $X_j$ goes to zero. The power relation gives $q^{[p]}u=0$, and the coproduct of $X_j$ is $X_{j,1}+X_{j,2}-\sum_i q_{ji} C_p(y_{i,1},y_{i,2})$. Its vanishing on the section gives $q u^{[p]}=0$ since the coefficient of $t_1^{p-1}t_2$ in $C_p(t_1,t_2)$ is one. Conversely these two matrix conditions make precisely this section a Hopf-algebra map; its inverse image under the finite flat quotient by $\alpha_p(B)$ is a subgroup of the prescribed order. Both directions and uniqueness are functorial, including on nilpotent rings. This proves the first part of the theorem and the explicit equations.

Finally the perfect pairing of the two additive characters is $\beta$ up to the common unit of Lemma~\ref{lem:LTcanonicalAudit}. Necessity of $\beta(B,U)=0$ follows by restricting to $\alpha_p(B)$. If it holds, the pairing on $J\times J$ descends to $\alpha_p(U)\times\alpha_p(U)$, since $B$ annihilates $U$ on both sides. Norm-one scalar invariance forces this last bilinear pairing to be zero: the product character is $\chi^{2p}$, nontrivial on a norm-one generator for odd $p$. The argument is an identity of pairing morphisms, hence valid on the full base. The same argument for two subgroups, of any flat coordinate profiles, gives the two cross-orthogonality conditions. This latter observation does not presume flatness of arbitrary projected images.
\end{proof}

\subsubsection{Two-anchor reconstruction and framings}
We use the following bidual sign convention for the two-anchor reconstruction. If $\lambda$ denotes an alternating polarization under the usual bidual identification, write $\lambda^\vee=\epsilon\lambda$ with $\epsilon=-1$. In a signed bidual convention in which the adjoint polarization is symmetric, use $\epsilon=1$ consistently instead. The calculations below keep the indicated sign in the alternating convention; the equations for the group kernels, which are unchanged by a unit sign, are those of Subsection~\ref{sec:unitCrossGeometry}. We do not change the original four special homomorphisms or their Gram matrix. In particular a global sign of the second source polarization must not be read as a change of the four arithmetic factors.

\begin{theorem}[Direct PEL identification for the unit cross base]\label{thm:actualTwoAnchorAudit}
In the full compatible height-zero moduli functor of \cite[Definitions 3.1--3.6]{CHLZ}, with $F_0=\Q_p$, $N=4$, and fixed special-homomorphism basis of Gram $H$, the ordinary common intersection of the four cycles at weights $(-3,-1,1,3)$ is killed by $p$ and represents exactly the two-subgroup incidence of Theorem~\ref{thm:unitCrossTwoAnchors}. In particular it represents the projective equations \eqref{eq:unitCrossIncidence1}--\eqref{eq:unitCrossIncidence2} on arbitrary characteristic-$p$ test schemes. This identification uses standard finite flat quotient and framing theory, and the explicit subgroup calculation above; it does not require a natural conormal comparison or a reducedness assumption on the common scheme.
\end{theorem}
\begin{proof}
Use $P=X_3$, $Q=X_1$, $G=P^\vee$ with conjugate action, and $\gamma:P\to Q$. Write $\lambda_G=p\lambda_P^{-1}$. Let $v:A=\EE^4\dashrightarrow P$ denote the ordered rational source map in the fixed framing, let $s=\operatorname{diag}(1,1,p,p)$ and $t=\operatorname{diag}(p,p,1,1)$, and let $\lambda_H$ be the principal source polarization with matrix $H$. On a test object of the common scheme the weakest upper polarized lift $g'=\lambda_Pv$ exists: for each strict vector compose with the chain and polarizations, and for the smaller polarized vector compose with the dual chain map. All these compositions are integral; the fourth vector is already imposed there. From the defining Gram matrix and rigidity,
\[
 (g')^\vee\lambda_G g'=\epsilon p\lambda_H.
\]
The fixed framed rational map is an isogeny, so the corresponding rational inverse identity is
\[
 g'\lambda_H^{-1}(g')^\vee\lambda_G=\epsilon[p]_G.
\]
Every map on the left is integral. Thus the identity holds integrally (homomorphism modules of $p$-divisible groups are $p$-torsion-free, and rigidity applies across the nilpotent defining base). On the distinguished Lie quotient of $G$ the left factors through the zero distinguished eigenspace of $A$, whereas the right acts by $\epsilon p$ on a locally free line. Therefore $p=0$ on every common test object. This proves scheme-theoretic thickness one directly, without calling the general anchor theorem.

Over this characteristic-$p$ base, define the second integral map $g=\gamma v s:A\to Q$. The negative columns are integral at $Q$ by their strict conditions, and the positive columns after multiplication by $p$ are integral there by the polarized conditions and the complementary isogeny. The polarized chain relation gives
\[
 g^\vee\lambda_Q g=s^\vee\lambda_Hs=p\lambda_H,
 \qquad \gamma^\vee\lambda_Qg=g's.
\]
Here $s^\vee\lambda_Hs=p\lambda_H$ is the Hermitian computation $s^*Hs=pH$; $t$ is its adjoint relative to $H$ and $ts=p$. Both $g,g'$ are actual isogenies: their rational inverse identities make them integral maps with inverse up to $p$, and the standard finite flat isogeny theorem applies. Both targets have type one. Their kernel orders are $p^3$, by $\deg(p\lambda_H)=p^8$ and target polarization degree $p^2$. Their kernels are contained in $A[p]$ from the inverse identities. The two subgroups $J,J'$ are isotropic and their annihilators are the kernels of $\lambda_Qg,\lambda_Gg'$, respectively; this follows by Cartier duality for the source polarization and its descent, and its sign does not affect the annihilator. The required signature makes their coordinates have profile $(1,2)$ by Theorem~\ref{thm:rankThreeKernelAudit}. The first strict and the third polarized lift conditions say exactly that $\lambda_Gg'$ kills $\EE_1[p]$ and $\lambda_Qg$ kills $\EE_3[p]$, respectively: a morphism out of $\EE$ is divisible by $p$ if and only if it annihilates its full $p$-kernel, by the quotient property of $[p]$. Finally $\gamma^\vee\lambda_Qg=g's$ gives $s(J^\perp)\subset J'$. This gives all three containments in \eqref{eq:unitCrossGroupConditions}.

Conversely take such a pair, using the two source polarizations $p\lambda_H$ and $\epsilon p\lambda_H$. Quotient by $J,J'$ to obtain $g:A\to Q$ and $g':A\to G$. Isotropy makes the polarizations descend uniquely. Their kernels are $J^\perp/J$ and $J'^\perp/J'$ of order $p^2$, killed by $p$. The targets are formal (they are isogenous to the canonical source on every geometric fiber); their action, locally free Lie ranks and Kottwitz conditions follow from the quotient construction and the profile calculation. Set $P=G^\vee$ with conjugate action and complementary polarization $\lambda_P=p\lambda_G^{-1}$, of type three. By the third containment $g's$ kills $\ker(\lambda_Qg)=J^\perp$, so it descends directly to an integral map $\psi:Q^\vee\to G$ with $\psi\lambda_Qg=g's$. The factor map is an isogeny of height two: $g's$ has height seven and $\lambda_Qg$ height five. Put $\gamma=\psi^\vee$. We verify polarization compatibility rather than assuming it. The two source-form equations give in the rational isogeny category
\[
 (\psi\lambda_Q)^\vee\lambda_G(\psi\lambda_Q)=\epsilon p\lambda_Q,
 \qquad \psi^\vee\lambda_G\psi=p\lambda_Q^{-1}.
\]
In the second equality we used $\lambda_Q^\vee=\epsilon\lambda_Q$. Inverting gives $\psi\lambda_Q\psi^\vee=p\lambda_G^{-1}$, equivalently $\gamma^\vee\lambda_Q\gamma=\lambda_P$ under the natural bidual convention. These equalities are integral where the maps are integral; in particular $\ker\gamma\subset P[p]$ and the prescribed chain height is correct. This explicit sign check also works in the symmetric signed-bidual notation by using its consistent adjoints. The statement about kernel incidence does not depend on the choice.

It remains essential to recover the fixed framings, not merely a polarized chain up to rational isogeny. Let $v_0$ denote the original basis map into the type-three framing object, $\gamma_0$ its fixed framing isogeny to the type-one object, $g_0=\gamma_0v_0s$ and $g'_0=\lambda_{P_0}v_0$. These are fixed rational isogenies with exactly the two source forms just used, and each has height three by the determinant/degree computation. On the characteristic-$p$ test base define
\[
 \rho_Q=g_0g^{-1},\qquad \rho_G=g'_0(g')^{-1},\qquad
 \rho_P=(\rho_G^\vee)^{-1}.
\]
They have height zero, preserve the respective polarizations, and are defined over the full base on which the framing is required. The equality $\gamma_0^\vee\lambda_{Q_0}g_0=g'_0s$ shows that the reconstructed maps commute with the framing chain: substitute the two expressions for the framings in $\psi\lambda_Qg=g's$ and cancel the rational isogeny $\lambda_Qg$. Dualizing gives compatibility for $\gamma$. Thus this is an object of the precise height-zero moduli problem, not merely a lattice flag modulo an extra group action. The actual source maps have the prescribed framed columns. The second strict and fourth polarized lifts are immediate; the first and third follow from the two annihilator containments by the divisibility test just proved. The constructions are inverse up to the unique quotient identifications, commute with base change, and introduce no framing choices.

For the ordinary equations, use the explicit coordinate presentation of Theorem~\ref{thm:rankThreeKernelAudit}. The perfect pairing with $H$ gives the perpendicular coordinates without invoking general automatic flatness. In fact $J^\perp\cap T^4=\alpha_p(U^{\perp_0})$ by the exact surjection $J\to\alpha_p(U)$ and the perfect cross pairing. The quotient of $J^\perp$ by this intersection is finite locally free of order $p^2$. Its $y$-map lands in $\alpha_p(B^{\perp_0})$, since it annihilates $\alpha_p(B)$, and the induced map is a monomorphism of fppf sheaves, hence a finite closed immersion. Both groups have the same rank $p^2$, so it is an isomorphism by the equal-rank locally free algebra test. Thus the perpendicular coordinates are exactly $(B^{\perp_0},U^{\perp_0})$ on the full base, and the two cross-orthogonality conditions follow. A coordinate projection of any of these subgroups satisfies the criterion of Lemma~\ref{lem:unitCrossProjection}: alternatively, after quotienting the target additive coordinate, two scalar-equivariant sections with the same map on additive quotients differ by an additive homomorphism of the two distinct characters, and that homomorphism is zero. This last argument works for a source with higher-rank additive quotient, since primitive polynomials on a truncated additive algebra are linear. For $s$ on $A[p]$ the projection is onto the first two coordinates; its adjoint relative to $H$ is $t$. The containments are therefore precisely the equations obtained by annihilating the indicated coordinate directions and applying these two projections, namely \eqref{eq:unitCrossIncidence1}--\eqref{eq:unitCrossIncidence2}. All the arguments use actual finite flat group schemes and their universal quotients. No conclusion about scheme structure has been inferred just from geometric-field points.
\end{proof}

\subsection{A surface with two attached rational trees}\label{subsec:unitCrossSchemeGeometry}
Write $D=\langle e_3,e_4\rangle\subset V_0$ and denote by $S$ the locus $B=B'=D$, $U,U'\subset D$.
\begin{theorem}[A surface and two rational trees]\label{thm:unitCrossScheme}
The incidence scheme is reduced. Its only two-dimensional component is $S\simeq\mathbb P^1\times\mathbb P^1$. There are two disjoint connected one-dimensional trees $C_-,C_+$, each consisting of a core projective line with $p$ projective lines attached at distinct ordinary nodes. Each tree meets $S$ at just one reduced point, on its core line away from all its leaves. The attachment points on $S$, in the coordinates $(U,U')$, are $(e_3,e_4)$ and $(e_4,e_3)$. At a surface attachment the completed local ring is
\begin{equation}\label{eq:unitCrossSurfaceLineRing}
 k[[x,y,z]]/(zx,zy).
\end{equation}
The other singularities are precisely the $2p$ ordinary nodes on the trees. There are no other components, embedded structures or multiplicities.
\end{theorem}
\begin{proof}
First determine the geometric points. If $a\ne0$, isotropy gives $C_0\ne0$, and normalizing $a=C_0=1$ gives $c=A_0$, $B_0=0$, $A_0^p+A_0=0$. The cross conditions force $u'=e_4$ and the primed isotropy forces $B'=D$. These are the affine opens of $p$ projective leaves with $U=(a:b:A_0a)$ and fixed plane row $(A_0:0:1)$ at the $p$ distinct roots of $A_0^p+A_0$. The symmetric description holds if $a'\ne0$. If $a=a'=0$, both lines lie in $D$. For $c\ne0$ isotropy forces $B=D$; for $c=0$, $U=e_3$, the Frobenius equations give $B_0=0$ and the plane can vary as $(A_0:0:C_0)$. If $C_0\ne0$, the cross equations force $U'=e_4$ and $B'=D$. This is the first core line; its point $C_0=0$ lies in $S$. The other core is obtained by exchange of the primed and unprimed data. Thus all the indicated components have explicit closed immersions as projective lines or the product of lines, with the stated incidences on geometric points.

We verify that these are the whole schemes. The calculation for $a\ne0$ above was by unit-coordinate elimination and gives a reduced affine line even on the universal test ring, since $A_0^p+A_0$ has simple roots. On the core chart $C_0=b=1$ at points with $a=0$, isotropy gives $c=A_0a$. The cross equations give $c'=1$, $a'=0$, $b'=B_0$ in primed line coordinates (the condition $C_0=1$ forces $c'\ne0$ at these points). Primed isotropy gives $B'=D$. With $F=A_0^p+A_0$, the two remaining Frobenius equations become
\[
 B_0+Fa^p=0,\qquad B_0^p+Fa=0.
\]
Eliminating $B_0$ gives $Fa(1-F^{p-1}a^{p^2-1})=0$. At the core $a=0$ the last factor is a unit. Hence the actual local ideal is $(B_0,Fa)$ after the displayed eliminations; the other isotropy equations are automatic. It is a smooth curve when $F\ne0$ and a reduced node when $F=0$. Exchange the primes to obtain the same result on the other core.

On $S$ use $A_0=A_0'=1$, so $a=cC_0$ and $a'=c'C_0'$. The unprimed Frobenius equations are
\[
 B_0 b^p+c^p(C_0^p+C_0)=0,\qquad
 B_0^p b+c(C_0^p+C_0)=0.
\]
At a point with $c\ne0$, isotropy makes $B_0=0$ and the second equation forces $C_0=0$ near $S$ because $1+C_0^{p-1}$ is a unit there. At $c=0$ use $b=1$. If $b'\ne0$, the cross equation gives $C_0=(c'/b')B_0$, and the first Frobenius equation then forces $B_0=0$ (its other terms after dividing by $B_0$ vanish at the point). Thus $a=B_0=C_0=0$ near every point of $S$ except possibly $(e_3,e_4)$. The primed calculation gives the symmetric exception $(e_4,e_3)$. Away from the exceptions the actual equations leave the two independent line coordinates of $S$.

At the first exception normalize $b=c'=1$. The primed equations already force $B_0'=C_0'=a'=0$ near that point, as $c'$ is a unit. The other equations give $B_0=b'C_0$, $a=cC_0$. The remaining two Frobenius equations are
\[
 C_0(b'+c^p(1+C_0^{p-1}))=0,\qquad
 C_0(c(1+C_0^{p-1})+(b')^p C_0^{p-1})=0.
\]
They generate $(C_0b',C_0c)$ in the local ring: the coefficient matrix on these two generators has determinant a unit at $(b',c,C_0)=(0,0,0)$. Isotropy and the remaining cross equations add nothing. This gives \eqref{eq:unitCrossSurfaceLineRing}, and the primed exception is the same by symmetry. The listed charts cover all geometric points. They prove reducedness and the actual local rings, including absence of embedded associated points (the local ideals just obtained are intersections of the indicated reduced component ideals). The component descriptions and their gluing now follow from these local rings, not just from the point classification.
\end{proof}

\subsection{Supported Koszul gluing}\label{sec:unitCrossKoszulAudit}
We compute the supported class using the ordinary surface--curve attachment rings and normal cones; no general formal Fulton comparison is assumed.

\subsubsection{A mixed-dimensional Koszul gluing theorem}
Let $R$ be a complete DVR with algebraically closed residue field $k$. Let $X$ be a regular locally Noetherian formal $R$-scheme of algebraic dimension four along a proper ordinary $k$-scheme $Z$, cut out by four effective Cartier divisors $D_i$. All local calculations below can be made in the completed local rings at the closed points of $Z$. Write $E=\bigoplus_{i=1}^4\OO_X(-D_i)$ and let $K$ be the Koszul complex of its equation map to $\OO_X$, in degrees $-4,\ldots,0$. Suppose that $Z=S\cup C$ scheme-theoretically, where $S$ is a smooth proper surface and $C$ is a proper reduced nodal curve (possibly disconnected). Suppose that the intersection $A=S\cap C$ consists of finitely many reduced points, smooth on $C$, and that at each $P\in A$ the completed local ring, with its two component ideals, is
\[
 k[[x,y,z]]/(zx,zy),\qquad I_{S/Z}=(z),\qquad I_{C/Z}=(x,y).
\]
In particular the gluing identifies the residue fields and does not identify any higher infinitesimal neighborhoods. The immersions of $S$ and $C$ into $X$ are regular, of codimensions two and three respectively. This follows locally from regularity of the ambient and the smooth surface and nodal-curve presentations; at the attachments the argument is given below. Let
\[
\begin{gathered}
 N_S=N_{S/X},\quad N_C=N_{C/X},\\
 K_S=\ker(E|_S\to N_S^\vee),\quad K_C=\ker(E|_C\to N_C^\vee).
\end{gathered}
\]
The two maps are induced by the actual four equations. They need not be surjective at the attachment points.

\begin{theorem}[Gluing of the supported Koszul class]\label{thm:mixedKoszulGluing}
The sheaves $K_S$ and $K_C$ are locally free of ranks two and one. The respective conormal maps have zero-dimensional cokernels supported at $A$, of lengths one and two at each attachment. If $i_S,i_C$ denote the component inclusions into $Z$, then
\begin{align}
 H^0(K)&=\OO_Z,\qquad H^{-2}(K)\simeq i_{S*}\det K_S,\qquad H^{-j}(K)=0\quad(j\ge3),\label{eq:glueKoszulHomology}\\
 0&\longrightarrow H^{-1}(K)\longrightarrow i_{S*}K_S\oplus i_{C*}K_C\longrightarrow Q_A\longrightarrow0,\label{eq:glueKoszulHone}
\end{align}
where $Q_A$ has length one at each attachment and is zero elsewhere. All homology is supported on the ordinary scheme $Z$. In integral $G_0(Z)$ one consequently has
\begin{equation}\label{eq:glueKoszulGclass}
 \boxed{\ [K]_Z=i_{S*}\bigl([\OO_S]-[K_S]+[\det K_S]\bigr)+i_{C*}\bigl([\OO_C]-[K_C]\bigr).\ }
\end{equation}
In particular, with $\mathcal F=E^\vee$ and $a=\# A$,
\begin{equation}\label{eq:glueKoszulDegree}
 \boxed{\ \chi_X(K)=\deg_S c_2(\mathcal F|_S-N_S)+\deg_C c_1(\mathcal F|_C-N_C)-3a.\ }
\end{equation}
The formula uses only the actual regular component embeddings and the ordinary Koszul homology. There is no global algebraization, relative Fulton comparison or assumption that the union is a regular immersion.
\end{theorem}
\begin{proof}
Away from $A$, either $Z=S$ or $Z=C$ locally, with a regular immersion into the regular ambient. At a node of $C$, its completed ring is $k[[u,v]]/(uv)$. Lifts of $u,v$ and two parameters from the kernel of the surjection give a regular parameter system of the completed four-dimensional ambient. In the quotient by the two parameters the ideals of the two branches are $(u)$ and $(v)$: the corresponding regular one-dimensional quotients map onto the regular one-dimensional branch rings, so the maps are isomorphisms. Thus the remaining equation is $uv$, proving regular immersion there as well. In either pure-dimensional locus a generating list of the four Cartier equations is locally equivalent, by an invertible change of generators, to a regular sequence generating the common ideal and the necessary zero equations. Its Koszul homology is the exterior algebra of the excess kernel, canonically identified by reduction of cycles into $E$ on that component.

Now complete at an attachment point $P$. In the regular local ambient ring $T$, lift $x,y,z$ from the displayed common ring. Since its embedding dimension is three, some $f$ in the common ideal completes these lifts to a regular system of parameters of $T$. Put $T'=T/(f)$; it is a regular local ring of dimension three, with parameters $x,y,z$. The ideal of the surface in $T'$ is $(z)$: the regular two-dimensional quotient $T'/(z)$ surjects onto the regular two-dimensional completed surface ring, hence is equal to it. Likewise the ideal of the curve in $T'$ is $(x,y)$. Since $Z$ is their scheme-theoretic union, its ideal in $T'$ is $(z)\cap(x,y)=(zx,zy)$ (multiplication by $z$ is injective on $T'/(x,y)$). This proves at once the regular immersions of the two components in $T$ and the exact common ideal $(f,zx,zy)$. In particular we have not assumed that the regular parameter $f$ equals the uniformizer. The ambient may be ramified or semistable at the attachment. Three is the minimal number of generators of this ideal, as follows on reduction modulo $f$ and from the fact that $f$ is a regular parameter. Therefore the list of the four given equations is equivalent over $T$ to $(f,zx,zy,0)$ by an invertible matrix. Indeed a minimal generating triple may be extracted by a change of basis modulo the maximal ideal and Nakayama; two minimal triples differ by an invertible matrix, and the fourth generator can be subtracted off. The first Koszul factor resolves $T'$, so for local homology we may use the three-entry Koszul complex on $(zx,zy,0)$ over $T'$. Write $e$ for the dummy zero generator, and $r=(-y,x,0)$ in the three remaining coordinates.

The Koszul homology on $(zx,zy)$ is $T'/(zx,zy)$ in degree zero, $T'/(z)$ generated by $(-y,x)$ in degree minus one, and zero in lower degrees: $x,y$ is a regular sequence, $z$ is a nonzerodivisor, and the boundary in degree minus one is $z(-y,x)$. Tensoring with the exterior algebra on $e$ (zero differential) yields
\[
\begin{gathered}
 H^0=T'/(zx,zy),\qquad H^{-2}=\bigl(T'/(z)\bigr)r\wedge e,\\
 H^{-1}=\bigl(T'/(z)\bigr)r\oplus\bigl(T'/(zx,zy)\bigr)e.
\end{gathered}
\]
This calculation is over the actual ambient completed ring, not a replacement of the special-divisor equations by set-theoretic conditions on the special fiber.

On $S$ the conormal map for the generating list $(f,zx,zy,0)$ sends the generators to $(f,xz,yz,0)$ in the conormal basis $(f,z)$. Its cokernel is $k(P)$ and its kernel is free on $r,e$. On $C$ the conormal basis is $(f,x,y)$, and the image is generated by $f,zx,zy$. Its cokernel has length two (two copies of the residue field), and its kernel is free on $e$. These are sheaf kernels, not kernels of the maps on individual fibers at $P$. In particular the reduction of $r$ in $E|_S$ may vanish on the fiber at $P$ without destroying its role as a free generator of the sheaf kernel. This proves the assertions about ranks and cokernels by faithful flatness of completion.

For the global gluing use the natural maps from Koszul cycles to the restrictions of $E$, or of $\bigwedge^2 E$, on each component. Boundaries vanish under these maps because the equations vanish on both components. The maps on degree-minus-one homology land in the indicated conormal kernels. At $P$, the map to their direct sum is, in the local notation, the identity on the $T'/(z)$ summand generated by $r$, together with the usual inclusion of $T'/(zx,zy)$ into $T'/(z)\oplus T'/(x,y)$ on the $e$ summand. The latter has cokernel $k(P)$. Away from $A$ the maps are the exterior-algebra identifications of the regular sequence calculation. Hence they give \eqref{eq:glueKoszulHone}, without a global splitting of the local presentations. The natural map from degree-minus-two homology to $\bigwedge^2 E|_S$ identifies its image with $\bigwedge^2 K_S$: locally it sends $r\wedge e$ to the wedge of the two sheaf generators, and is an isomorphism onto that subsheaf. This is checked on completions and agrees with the pure-surface calculation away from $A$. It proves \eqref{eq:glueKoszulHomology}. The usual union sequence for $\OO_Z$ has the same length-one gluing term as \eqref{eq:glueKoszulHone}; the two cancel in the alternating class. This gives \eqref{eq:glueKoszulGclass} integrally.

For the numerical formula, surface Riemann--Roch gives $\chi(\OO_S-K_S+\det K_S)=\deg_S c_2(K_S)$: its rank and first Chern character vanish and its degree-two Chern character is $c_2(K_S)$. From the conormal exact sequence on $S$, the $K$-class of $K_S$ is $[E|_S]-[N_S^\vee]+\sum_{P\in A}[k(P)]$. Thus
\[
 c_2(K_S)=c_2(E|_S-N_S^\vee)-\sum_{P\in A}[P]
         =c_2(\mathcal F|_S-N_S)-\sum_{P\in A}[P].
\]
Here dualization preserves the second Chern class of a virtual bundle, and the zero-dimensional sheaves have only degree-two Chern character on the smooth surface. On the nodal curve, $\chi(\OO_C-K_C)=-\deg_C K_C$ by curve Riemann--Roch (or normalization). Its conormal sequence gives $\deg K_C=\deg c_1(E|_C-N_C^\vee)+2a$; length of a finite-support sheaf is its contribution to the degree. Thus its contribution is $\deg c_1(\mathcal F|_C-N_C)-2a$. Adding the two proves \eqref{eq:glueKoszulDegree}. All Euler characteristics of the ordinary homology sheaves are over $k$, hence are lengths over $R$ in the original convention. No result about global normal cones of formal schemes is invoked.
\end{proof}

\begin{lemma}[The complete reduced de Rham flag from cyclic isogenies]\label{lem:reducedDeRhamFlagAudit}
Assume the complete signed chain of rank $N$ has successive isogenies of order $p^2$, with cyclic composite $[p]$, and the signed targets all have signature $(1,N-1)$ in the distinguished convention (including the conjugated action on dual targets). On any reduced characteristic-$p$ test scheme the two de Rham component bundles of each vertex have rank $N$. In either component the composite of $j$ consecutive arrows has rank $N-j$ for $0\le j\le N$. These images are subbundles. Locally the cyclic diagram of either component is the standard diagram in which each arrow deletes its designated coordinate. For the filtration $\mathscr V_j$ at a reference vertex, the successive quotient $\mathscr V_{j-1}/\mathscr V_j$ identifies with the cokernel of the arrow from vertex $j$ to vertex $j-1$ under the intervening composite.
\end{lemma}
\begin{proof}
At a geometric point use covariant Dieudonn\'e lattices for a composite of $j$ arrows. Its kernel is killed by $p$ since it divides the full cyclic $[p]$, and its two component colengths $b_0,b_1$ sum to $2j$. The difference of the distinguished Lie dimensions of its two targets equals $b_0-b_1$: calculate the lengths of $M_0/VM_1$ before and after the lattice inclusion, using the equality of lengths before and after the injective semilinear $V$. The signatures are identical, hence $b_0=b_1=j$. Each component elementary colength is therefore realized by $j$ elementary factors of exponent one and the other factors of exponent zero. Reduction modulo $p$ gives rank $N-j$. On a reduced base, larger minors vanish, and suitable rank minors are units locally; the image and kernel are subbundles and the ranks are constant. For the cokernel identification, the composite from vertex $j-1$ to the reference vertex gives a surjection from the single-arrow cokernel onto $\mathscr V_{j-1}/\mathscr V_j$. Both are line bundles, so the map is an isomorphism. To see the simultaneous frame explicitly, at each arrow target choose a local lift of a generator of its cokernel line; transport it along the next $N-1$ arrows. At every vertex these transported generators, one from each of the preceding $N$ stages, generate the successive one-dimensional image quotients. Thus they form a basis. Each arrow sends them to the corresponding basis vectors of the next vertex except for the one killed by the full cyclic composite. This is the required frame. This proof concerns the bundle diagram on a reduced support; it does not prove flatness of any rank stratum on arbitrary nonreduced bases.
\end{proof}

\subsection{Tangent and conormal comparison}\label{sec:actualTangentAudit}
We verify the tangent and conormal comparison for the complete signed chain and use the actual quotient bundles on the unit-cross surface. The deformation inputs here are the standard strict unramified Grothendieck--Messing and rigidity statements.

\begin{lemma}[All-degree de Rham Chern relations]\label{lem:deRhamAllDegree}
For every vertex, $\operatorname{ch}(\mathscr D_j)=N$. In particular the graded lines of each complete filtration satisfy
\begin{equation}\label{eq:gradedPowerSums}
 \sum_{i=1}^{N} g_i^r=0\qquad (1\le r\le\dim Y),
 \qquad\prod_{i=1}^{N}(1+g_i)=1
 \quad\text{in }\mathrm{CH}^*(Y)_\Q .
\end{equation}
For a projective space $Y=\mathbb P^m_k$ with $m\ge2$, every graded line and every distinguished de Rham bundle is trivial.
\end{lemma}
\begin{proof}
For the de Rham evaluation of the $p$-divisible group's Dieudonn\'e crystal, the Frobenius and Verschiebung maps modulo $p$ have subbundle images and satisfy $\ker F=\operatorname{im}V$, $\ker V=\operatorname{im}F$ in the two Frobenius-related bundles. These are the usual exact Hodge and conjugate filtration sequences of crystalline Dieudonn\'e theory (see also \cite{CaisLau}). Restrict to the corresponding unramified eigenspaces. If $D$ is one eigenspace and $D'$ the Frobenius pullback of the other, the two short exact sequences give $[D]=[\operatorname{im}F]+[\operatorname{im}V]=[D']$ in $K_0(Y)$. The Frobenius pullbacks interchange the two embeddings. Applying this twice gives $[\mathscr D_j]=[F_Y^{2*}\mathscr D_j]$, where $F_Y$ is absolute Frobenius. For a smooth scheme the degree-$r$ Chern character of a Frobenius pullback is $p^r$ times the original class, by the splitting principle. Thus $(p^{2r}-1)\operatorname{ch}_r(\mathscr D_j)=0$ for $r>0$, and rationalization gives the asserted vanishing. Additivity along the complete line filtration yields the power sums; the Chern character or Newton identities give the total Chern relation. For $Y=\mathbb P^m$, put $g_i=a_i h$, $h=c_1(\OO(1))$, with $a_i\in\Z$. Since $h^2\ne0$ in rational Chow, the relation for $r=2$ gives $\sum_i a_i^2=0$ in $\Q$. All $a_i$ are zero. Each graded line is therefore trivial, since $\operatorname{Pic}(\mathbb P^m)=\Z$. Successive extensions of trivial line bundles split because $H^1(\mathbb P^m,\OO)=0$. Use the same argument at every vertex to obtain the last assertion.
\end{proof}

\subsubsection{Standard frames on the actual cyclic chain}
Let $R=W(k)$ with $k$ algebraically closed, and let $X=\NN_N^{[(1,3,\ldots,N-1)]}$ be the full compatible height-zero moduli problem of \cite[Definitions 3.1--3.3]{CHLZ}, with $N$ even. Include the conjugate-action duals in the order
\[
 X_{N-1}\longrightarrow X_{N-3}\longrightarrow\cdots\longrightarrow X_1
 \longrightarrow X_1^\vee\longrightarrow\cdots\longrightarrow X_{N-1}^\vee\longrightarrow X_{N-1}.
\]
The middle arrow is the polarization at type one and the last is the complementary polarization at type $N-1$. The arrows on the dual half are the duals in reverse order. Every arrow is an isogeny of height two (kernel order $p^2$), all the signed targets have signature $(1,N-1)$, and the full cyclic composite is $[p]$. The assertion about the composite at every cyclic starting vertex follows by cancellation in the rational isogeny category and torsion-freeness of the Hom modules. In using dualities we retain the alternating signs of Subsection~\ref{sec:unitCrossAnchorAudit}. They do not change the displayed composite.

Let $\mathscr D_j$ be the rank-$N$ de Rham component in the distinguished embedding, with quotient line $\mathscr L_j$, and number the vertices so that the arrow $A_j$ goes from $j$ to $j-1$ (cyclic indices). Its standard form will scale coordinate $j$ by $p$, with coordinate $N$ corresponding to the periodic arrow. The other embedding is determined by the perfect Cartier duality between a signed vertex and its paired vertex. In particular, a frame in the distinguished components at all signed vertices determines the dual frames in the other components: the arrow matrices in the other component are the dual arrow matrices, with the signs on the two alternating polarization arrows. There is no additional self-pairing condition on an individual distinguished component. Likewise the other Hodge filtration is the annihilator of the filtration at the paired vertex. This is why the full signed chain has the split rank-one quotient local model, rather than independent choices of two filtrations at each vertex.

\begin{lemma}[Cyclic birth frames over the actual base]\label{lem:actualBirthFrames}
Let $D_j$ be rank-$N$ bundles on a local base over $R$ with cyclic arrows $A_j$, whose cyclic composites are $p$. Suppose that on the geometric special fiber the composites of $r$ consecutive arrows have rank $N-r$ for $0\le r\le N$. Then, locally at every point of that fiber, the chain admits a frame with arrow $A_j$ diagonal, having entry $p$ at position $j$ and entry one elsewhere. This assertion applies over nonreduced and mixed-characteristic bases, and also to the evaluated chain crystal on a nilpotent divided-power thickening of such a base. For the actual signed PEL chain the rank hypotheses hold. The frame group $G$ of the standard distinguished chain is smooth over $R$, of relative dimension $N^2$; its special fiber is a split diagonal torus times a split unipotent radical (a semidirect product).
\end{lemma}
\begin{proof}
For the PEL rank assertion use the covariant Dieudonn\'e lattices at a geometric point, as in Lemma~\ref{lem:reducedDeRhamFlagAudit}. A composite of $r$ arrows has kernel killed by $p$ and height $2r$. If its two component colengths are $b_0,b_1$, the formula for the distinguished Lie dimension $\dim M_0/VM_1$ shows that the difference in Lie dimensions equals $b_0-b_1$. The source and target signatures are equal, so both colengths are $r$. The elementary factors are all zero or one, which gives the claimed reduction ranks.

The frame construction itself does not use constant rank on the nonreduced base. For each arrow $A_j$, choose a vector $e_{j-1,j}$ in its target $D_{j-1}$ lifting a generator of its one-dimensional cokernel at the geometric closed point. (The choices can be made over the residue field before any geometric extension.) Transport this vector along the next $N-1$ arrows, and use it in coordinate position $j$ at each successive vertex. At any vertex the $N$ transported vectors give bases of the successive one-dimensional image quotients of the decreasing filtration by preceding composites: the induced map from the single-arrow cokernel to the corresponding successive image quotient is surjective and is between one-dimensional vector spaces. Thus their reductions form a basis. Nakayama's lemma and the determinant test make them a basis of the actual bundle locally. All the transported vectors are mapped to the next vector by the corresponding arrow, except at the arrow $A_j$ returning to their birth vertex $j-1$, where the composite is exactly $p$. This gives the asserted diagonal matrices, integrally. The same construction applied to the evaluated crystals uses only the cyclic identities and the residue ranks and can be made to lift any specified standard frame on the original base: simply lift the $N$ birth vectors, then transport them. It therefore does not assume a rank-stratum flatness assertion for the evaluation on a thickening.

A chain endomorphism of the standard diagram is determined by the images of the $N$ birth vectors at their birth vertices. Conversely any such choices give a compatible endomorphism by transport, since the last equation for each vector is multiplication by $p$. Hence the endomorphism scheme is affine $N^2$-space, and its open subscheme where all vertex matrices are invertible is $G$. On the special fiber there is a basis of the endomorphism algebra given by the maps indexed by a birth coordinate and a target coordinate: the image is the transported target birth vector at the source birth vertex. The associated transport distances are $0,1,\ldots,N-1$. In compositions the distances add, and a distance at least $N$ gives zero by the cyclic relation. The positive-distance maps form a nilpotent ideal $J$ with $J^N=0$ and the quotient algebra is $k^N$, given by the diagonal coefficients. The diagonal torus splits the quotient of the unit group and the successive subgroups $1+J^r$ have vector-group quotients. This proves the claimed structure. For the original polarized diagram the companion frames and arrows are supplied by the duality just explained, so no further conditions cut down this split frame group.
\end{proof}

\subsubsection{A single-equation presentation of the split local model}
Write $M$ for the scheme of compatible rank-one quotients $q_j:D_j^{\mathrm{std}}\twoheadrightarrow L_j$ of the standard diagram. Denote the induced arrow between quotient lines by $s_j:L_j\to L_{j-1}$. Use $L_N=L_0$ and cyclic indices. There is a diagonal torus acting on the standard coordinates with character lines $\chi_i$, $1\le i\le N$.

\begin{proposition}[Quotient-line frames and the virtual tangent class]\label{prop:localModelOneEquation}
On the torsor of frames of all the quotient lines $L_j$, the local model is an open subscheme of
\begin{equation}\label{eq:actualOneEquation}
 \operatorname{Spec}R[b_1,\ldots,b_N,s_1,\ldots,s_N]/(s_1\cdots s_N-p).
\end{equation}
In the equivariant Grothendieck group of perfect complexes on the local model the virtual relative tangent class (restricted to the diagonal torus action) is
\begin{equation}\label{eq:actualLocalModelK}
 [T^{\rm vir}_{M/R}]=\sum_{i=1}^N[L_{i-1}\otimes\chi_i^{-1}]
   +\sum_{i=1}^N[L_{i-1}\otimes L_i^{-1}]-(N+1)[\OO].
\end{equation}
In particular $M$ is flat and regular over the stated DVR (regular as a total space), with relative dimension $N-1$. This computation is independent of the toric blowup presentation.
\end{proposition}
\begin{proof}
In the quotient-line frames write $q_j$ as a unimodular row. The condition is $q_{j-1}A_j=s_jq_j$. Let $b_i$ be the value of the $i$th coordinate vector on the row at its birth vertex $i-1$. For every arrow other than $A_i$, the relation for this coordinate says that its value at the next vertex is the preceding value times $s_j$. Hence its value at every vertex is determined by $b_i$ and the product of the $s_j$ along the intervening path. At $A_i$ the remaining equation is $p b_i=(\prod_j s_j)b_i$. The full cyclic compatibility of any unimodular row forces $\prod_j s_j=p$, including on rings with nilpotents, since the entries generate the unit ideal. Conversely this single equation ensures every remaining coordinate relation. Requiring all reconstructed rows to be unimodular is an open condition. This proves the scheme presentation, not just a bijection on fields.

The hypersurface is flat over $R$: reduction of monomials by $\prod s_j=p$ leaves a free $R$-basis consisting of monomials not divisible by $\prod s_j$. It is regular at geometric special-fiber points, since the equation is a regular parameter of the ambient regular local ring: if at least two $s_j$ vanish there, its linear term is $-p$; if one vanishes, the coefficient of that variable is a unit. The generic fiber is smooth. The quotient-line frame torsor is smooth and surjective with group $(\mathbb G_m)^N$, so flatness and regularity descend. The dimensions follow either from the presentation or the generic quotient model. In particular the usual compatible-quotient model is already the flat model in this rank-one case.

The variables $b_i$ are values on coordinate lines and have bundle type $\operatorname{Hom}(\chi_i,L_{i-1})$, and the variables $s_i$ have type $\operatorname{Hom}(L_i,L_{i-1})$. The equation is invariant under both the coordinate torus and the quotient-line frame torus: its target line is canonically trivial by the cyclic product. On the open hypersurface the virtual tangent class is the sum of the $2N$ variable lines minus this one equation line, by the regular hypersurface presentation in affine space. The relative tangent of the quotient-line frame torsor is the trivial rank-$N$ bundle, with trivial adjoint action since this frame group is a torus. Smooth cotangent transitivity therefore subtracts a further $N$ trivial lines. The indicated linearisations are intrinsic to the quotient maps and descend to the universal quotient lines on $M$. This proves \eqref{eq:actualLocalModelK} equivariantly; in particular it is not a formula just for the determinant of the ordinary tangent sheaf of the possibly singular special fiber.
\end{proof}

\subsubsection{Crystalline frame descent}
\begin{theorem}[Virtual tangent comparison on smooth ordinary supports]\label{thm:actualFullChainTangent}
In the complete odd PEL chain above, let $Y$ be any smooth ordinary finite-type $k$-scheme mapping to the special fiber of $X$. Let $G_i$ be the graded de Rham lines from the standard cyclic filtration, equivalently the single-arrow cokernel lines for the arrows $A_i$ with targets $i-1$. Then in integral $K_0(Y)$ one has
\begin{equation}\label{eq:actualFullChainK}
 \boxed{[T^{\rm vir}_{X/R}|_Y]=\sum_{i=1}^N[\mathscr L_{i-1}\otimes G_i^{-1}]
  +\sum_{i=1}^N[\mathscr L_{i-1}\otimes\mathscr L_i^{-1}]-(N+1)[\OO_Y].}
\end{equation}
Here the virtual tangent is the dual of the relative continuous cotangent complex, restricted to the ordinary support. The statement uses the standard Grothendieck--Messing deformation theorem for $p$-divisible groups, including morphisms, and the usual rigidity of quasi-isogenies; no additional PEL tangent descent hypothesis is required for this complete chain. In particular the Chern product from the actual tangent formula below holds on these supports.
\end{theorem}
\begin{proof}
The actual frame torsor $P\to X$ for the distinguished chain exists locally by Lemma~\ref{lem:actualBirthFrames}, with group $G$ as constructed there. It is formally smooth. A frame identifies the quotient lines and maps with the compatible quotient model $M$, giving the equivariant formal morphism $q:P\to\widehat M$ over $R$ (the target is the completion along its special fiber). We verify formal smoothness of this morphism for the actual moduli functor. It suffices to work locally on a nilpotent test base and a small square-zero thickening $S\subset S'$ compatible with the divided powers on the base. For $p>2$ a square-zero ideal has its zero higher divided powers, compatible with the canonical powers on multiples of $p$: if $pb$ is in the square-zero ideal, then $p^2b^2=0$, and the formula $p^r b^r/r!$ is zero for $r\ge2$ since $r-\val_p(r!)\ge2$. Equivalently one may use the usual small divided-power extensions in the formal smoothness test.

Given the old framed object over $S$ and a compatible point of $M$ over $S'$, evaluate the crystals of the old signed chain on the divided-power thickening. The maps still have full cyclic composite $p$, with the same residue ranks. Lift the old birth vectors in the evaluated bundles, and transport them as in Lemma~\ref{lem:actualBirthFrames}; this lifts its chain frame, without asserting that arbitrary pointwise frames already determine deformation classes. The prescribed quotient flags in that frame specify Hodge filtrations in the distinguished components. At each paired vertex the other Hodge filtration is specified by annihilation under duality. The two characters have complementary ranks, and the dual-arrow relations (with the alternating signs) make the other-component compatibilities automatic. Grothendieck--Messing theory now lifts all the groups, their endomorphisms, polarizations and arrows together: existence for the objects follows from the filtrations, and existence for each morphism is exactly preservation of the filtrations. The dual filtrations give the Cartier dual lifts at the paired vertices by compatibility of the crystal with duality. Full faithfulness gives uniqueness for the morphisms and hence all their composition and polarization identities. The isogeny degrees and kernel conditions are preserved: the lifted arrows have inverses up to $p$ given by the other cyclic composites, so are isogenies of the same locally constant height, with kernels killed by $p$. The lifted polarization at each original vertex and its complement satisfy their original identities by rigidity. The signature is the chosen filtration rank condition. The formal-group condition holds fiberwise and the framing quasi-isogenies extend uniquely on the nilpotent thickening of the framing base by rigidity of quasi-isogenies. Thus these are lifts of the actual framed PEL object in the full height-zero functor. This proves the formal lifting property for $q$. In the locally formally finite-type moduli setting it is formally smooth; the same argument gives the usual local-model diagram without imposing an additional tangent identification.

It is essential to compare the two relative tangent \emph{bundles} with their equivariance. For any ordinary test scheme in the characteristic-$p$ framed support use the split extension $S[\epsilon]$. By the crystal property the evaluated chain of the old object is the pullback of its old de Rham chain along the retraction. In a deformation with the local-model point fixed to its pullback, the possible lifted frames on that fixed crystal form a torsor under $\epsilon\operatorname{Lie}G$. Each such lift gives exactly one lifted object with its morphisms, by the preceding filtration argument. The constant lift supplies the origin. This identifies $T_{P/\widehat M}$ on the characteristic-$p$ framed support with the trivialized chain Lie algebra, functorially on the test scheme. A change of the old frame conjugates the infinitesimal frame parameter, so the identification is equivariant with the adjoint representation. The same representation and trivialized bundle describe $T_{P/X}$. It follows that their classes coincide equivariantly, not merely after forgetting the frame action. The split extension test determines locally free tangent bundles of the smooth maps even at points where the relative tangent sheaf of the ambient moduli is not locally free.

For the cotangent-class calculation use smooth transitivity for the two formally smooth maps. On ordinary supports this is the continuous version of the usual transitivity triangle: locally compute by completed smooth presentations and their conormal complexes; completion is flat on the finite conormal modules and the relative differentials for a formally smooth map are finite locally free. In the present diagram the local model is a local complete intersection by Proposition~\ref{prop:localModelOneEquation}, so the perfect relative complexes and transitivity also follow locally from the smooth presentations over that model and faithfully flat descent along the frame torsor. In particular their restrictions to the ordinary support are perfect and the two smooth tangent classes cancel there. This argument does not require algebraization of $X$ along the whole proper support. It gives the equivariant equality between $T^{\rm vir}_{X/R}$ pulled to the framed support and $q^*T^{\rm vir}_{M/R}$.

Finally restrict to the diagonal torus $T$ in the special-fiber group of Lemma~\ref{lem:actualBirthFrames} and use the torus reduction $P_Y/T\to Y$. Pullback on $K_0$ is injective (in fact an isomorphism) for this tower of affine bundles over the smooth base $Y$. One way to see the tower is to use the subgroups $T(1+J^r)$; their successive homogeneous fibers are vector spaces $J^r/J^{r+1}$, with affine transition maps. For an affine bundle torsor over a vector bundle, the projective bundle and localization formulas give homotopy invariance of coherent $G_0$, hence of $K_0$ here since all bases are regular. The associated character line $\chi_i$ is the graded line $G_i$: the birth vector of coordinate $i$ induces the basis of its single-arrow cokernel, with that diagonal character; the transported frame gives the same successive image quotient at a reference vertex. Thus on the torus reduction Proposition~\ref{prop:localModelOneEquation} gives the pullback of the right side of \eqref{eq:actualFullChainK}. Injectivity proves the equality on $Y$ itself. This is the required actual frame descent and independently verifies the target-vertex indexing.
\end{proof}

\begin{lemma}[Natural Cartier conormals in the complete signed problem]\label{lem:actualChainConormals}
For a nonzero special vector $v$ at any signed vertex $j$, let $D_j(v)$ denote its special Cartier divisor, in the signed convention. On $D_j(v)$ there is a natural isomorphism
\[
 \OO_X(D_j(v))|_{D_j(v)}\simeq \operatorname{Hom}(\operatorname{Fil}_0(\EE),\mathscr L_j)|_{D_j(v)}.
\]
Here $\operatorname{Fil}_0(\EE)$ is the fixed rank-one source Hodge component in the distinguished character. In particular on every ordinary support contained in the divisor the equation line is the actual signed Lie line up to a constant line. The identification is compatible with composition of lift maps along the chain.
\end{lemma}
\begin{proof}
This is the first-neighborhood obstruction construction of Howard \cite[Propositions 4.1 and 4.3]{Howard}, applied to the signed target at vertex $j$. We check why the chain and its polarization type do not change it. The homomorphism from the canonical source exists on the entire Cartier divisor by its defining functor. On the first infinitesimal neighborhood with ideal $I^2$, extend its crystalline realization by the divided-power property as in the square-zero argument above. For the opposite-signature source the only component of the map from the source filtration to the target Lie space is the map $\operatorname{Fil}_0(\EE)\to\mathscr L_j$. The target itself is already lifted on this neighborhood; no extra deformation of it is being sought. The special-cycle condition is exactly the existence of this single homomorphism lift, not the choice of new chain data. For a positive signed type use the conjugate-action dual target and the fixed transported framed homomorphism in \cite[Definition 3.6]{CHLZ}; it has the same source and signature convention. Thus the zero condition on the obstruction is exactly the closed subfunctor $D_j(v)$, by full faithfulness and the homomorphism criterion in Grothendieck--Messing theory. On formal charts this construction is compatible on all nilpotent test neighborhoods, giving a map of the actual first-neighborhood ideals. The section consequently generates $I/I^2$ as a map from the inverse of the obstruction line. The Cartier property is \cite[Proposition 3.7]{CHLZ}; both sides are invertible on the divisor, so the resulting surjection is an isomorphism. Dualizing gives the displayed equation line. Composition compatibility is the functoriality of the crystalline morphism followed by the corresponding map of Lie quotients. This verifies the relevant conormal comparison without assuming a global extension of a special-divisor section away from its own first neighborhood.
\end{proof}

\subsubsection{Bundle data on the central surface}
We return to the ordinary scheme $Z(B_*)$ of Theorem~\ref{thm:actualTwoAnchorAudit} and Theorem~\ref{thm:unitCrossScheme}. The following checks use only its two actual canonical source quotients, not the general Lie-line formula for arbitrary variable flags. Let $S=\mathbb P^1\times\mathbb P^1$ be its central surface, with classes $x,y$ of the two hyperplane bundles, and write the signed vertices in forward arrow order as $P,Q,Q^\vee,G$ as in Subsection~\ref{sec:unitCrossGeometry}. To avoid ambiguity, the notation $G$ for this particular signed group in this subsection is distinct from the frame group above. Split the fixed source into its two canonical two-dimensional factors $A_-,A_+$, paired by the cross matrix. On $S$ the subgroup $J$ is in $A_+[p]$ and contains its entire additive Frobenius kernel, with quotient the tautological additive line $U$ in the Frobenius-twisted constant factor. The primed subgroup $J'$ is the same construction in $A_-[p]$ with line $U'$. This is exactly the central-surface locus of the two-anchor equations (undo the exchange of the primed coordinates in the incidence presentation).

\begin{proposition}[Integral cancellation of the central-surface correction]\label{prop:actualSurfaceKCancel}
With $\mathcal F$ the sum of the four special-divisor equation lines on $Z(B_*)$, the actual virtual tangent formula gives
\begin{equation}\label{eq:actualSurfaceKCancel}
 \boxed{[\mathcal F|_S]-[T^{\rm vir}_{X/R}|_S]=[\OO_S]\quad\text{in }K_0(S).}
\end{equation}
On each smooth irreducible component of either nodal tree, the first Chern class of the same virtual difference has degree zero.
\end{proposition}
\begin{proof}
We first recompute the four Lie lines on $S$. Dividing $A_+$ by its entire Frobenius kernel gives $A_+^{(p)}$, of reversed signature. Dividing next by the additive line $U$ gives the strict distinguished line of $Q$ as the quotient of the constant rank-two distinguished Lie bundle by $U$. Indeed the kernel of the Lie map is exactly that line on fibers, and the source and target ranks give surjectivity on the distinguished quotient by the determinant test. This line is $\OO(1,0)$. The corresponding primed line of the strict target $G$ is $\OO(0,1)$. The conjugate dual of $A/J$ is $A/J^\perp$ (the kernel annihilator by Cartier duality), with annihilator on the opposite factor the additive line $K_-$ perpendicular to $U$ under the constant cross pairing. Thus $K_-$ is a tautological annihilator line of degree $-1$ in that parameter. The distinguished Lie line of $A_-/\alpha_p(K_-)$ is $K_-^{[p]}$. For clarity, factor the Frobenius of $A_-$ through this quotient: the kernel of the complementary map is in the original complementary character, so it injects on the distinguished Lie line. Naturality of Frobenius places its image in the kernel of the differential of the Frobenius-twisted first quotient, which is $K_-^{[p]}$; these are line bundles and the fiberwise injection gives equality. The full other factor is constant. The same argument for the primed quotient gives the fourth line. These arguments use actual finite-flat quotients and the elementary Lie kernel exactness, and give the four classes
\[
 (l_P,l_Q,l_{Q^\vee},l_G)=(-py,x,-px,y).
\]

The single-arrow cokernels are determined as follows. The polarization arrows $Q\to Q^\vee$ and $G\to P$ vanish identically on their Lie lines, since the Hom line bundles have respectively classes $-(p+1)x$ and $-(p+1)y$ and have no nonzero sections. Lemma~\ref{lem:actualBirthFrames} gives rank three on the distinguished de Rham components; the arrow cokernel is therefore exactly its target Lie line. For $P\to Q$ the actual source factorizations of Theorem~\ref{thm:actualTwoAnchorAudit} give the identity on the constant negative factor (after identifying the quotient by its full $p$-kernel via $[p]$), and on the positive factor the quotient from $A_+/K_+$ to $A_+/J$, where $K_+$ is the additive annihilator line of the primed parameter. Indeed the identity obtained from the dual source relation is $\gamma\lambda_G g'=gt$ up to the unit polarization sign, with $t$ the adjoint diagonal matrix, equal to $p$ on the negative factor and to one on the positive factor. This is an identity of actual homomorphisms from the fixed source and gives the stated factorization after its quotient; the sign has no effect on the cokernel. The quotient on the positive factor passes through $A_+^{(p)}$. The second step is a factor of the Frobenius of $A_+^{(p)}$, and is invertible on its distinguished de Rham component. To see the latter without a convention for the semilinear matrices, at a geometric point this Frobenius has height two and changes distinguished Lie dimension from two to zero. By the same component-colength computation as in Lemma~\ref{lem:actualBirthFrames}, its distinguished colength is zero and its other colength is two. Every factor of it is consequently invertible on the distinguished component, and the fiberwise determinant test gives the bundle assertion. Thus the cokernel of the cross arrow is that of the first step into the fixed $A_+^{(p)}$ and depends only on the primed parameter. Similarly the cokernel of $Q^\vee\to G$ depends only on the unprimed parameter. In particular the four cokernel classes, paired with their \emph{target} Lie classes, have the form $(-py,by,-px,ax)$.

For a de Rham eigenspace bundle on a smooth characteristic-$p$ support, the Frobenius and Verschiebung exact Hodge/conjugate sequences give $[D]=[F_Y^{2*}D]$ in $K_0(Y)$, as in Lemma~\ref{lem:deRhamAllDegree}. Hence $(p^2-1)c_1(D)=0$. The standard filtration on $S$ gives $\sum g_i=c_1(D)=0$ in $\operatorname{Pic}(S)$, which is torsion free. It follows that $a=b=p$. Thus the complete target-paired list is
\[
 (l,g)=(-py,-py),\ (x,py),\ (-px,-px),\ (y,px).
\]
Unlike a calculation of determinants alone, this list determines all the terms of \eqref{eq:actualFullChainK} on $S$ because $\operatorname{Pic}(S)=\Z^2$.

Put $A=[\OO(1,0)]$, $B=[\OO(0,1)]$ in $K_0(S)$ and $u=A-1$, $v=B-1$. The projective bundle formula gives $u^2=v^2=0$. In particular $A^r=1+ru$, $B^r=1+rv$ for every integer $r$. The conormal comparison of Lemma~\ref{lem:actualChainConormals} gives
\[
 [\mathcal F|_S]=A+B+A^{-p}+B^{-p}=4+(1-p)(u+v).
\]
By \eqref{eq:actualFullChainK}, with the target-cokernel indexing above, the actual virtual tangent class is
\[
 2+AB^{-p}+BA^{-p}+AB^p+BA^p+A^{-(p+1)}+B^{-(p+1)}-5
   =3+(1-p)(u+v).
\]
Here the two constant variable lines come from the polarization-arrow cokernels, and the four quotient-arrow lines come from the ratios of adjacent Lie lines. Subtraction proves \eqref{eq:actualSurfaceKCancel} integrally. In particular both Chern corrections vanish; this is independent of the logarithmic second-Chern calculation of a separate second-Chern expansion.

On a smooth component of a nodal tree, the sum of the first Chern classes of the cyclic quotient-arrow ratios is zero. The sum of the graded cokernel classes is the first Chern class of a de Rham component, of degree zero by the same Frobenius determinant identity. Thus the first Chern class in \eqref{eq:actualFullChainK} has degree equal to the sum of the Lie-line degrees. The four divisor lines have exactly that sum by Lemma~\ref{lem:actualChainConormals}. This proves the curve assertion, with no claim that a singular curve's ordinary tangent sheaf is a vector bundle.
\end{proof}

\begin{theorem}[Unit-cross initial value]\label{thm:actualUnitCrossInitialValue}
In the standard absolutely unramified height-zero PEL model of \cite{CHLZ}, for the unit-cross matrix $B_*$, the ordinary two-anchor calculation of Subsection~\ref{sec:unitCrossAnchorAudit} and the direct supported Koszul calculation of Subsection~\ref{sec:unitCrossKoszulAudit} give
\[
 \boxed{I_4(B_*)=2=\mathcal A_4(B_*).}
\]
In this proof neither a separate full-chain tangent descent assumption nor a separate natural Cartier-conormal assumption is needed. No general Fourier reduction, lower-generator arithmetic comparison or formal Fulton comparison is used to prove this particular value.
\end{theorem}
\begin{proof}
The actual common scheme is the ordinary characteristic-$p$ scheme of Theorem~\ref{thm:actualTwoAnchorAudit}, with the surface, two nodal rational trees and two attachment rings of Theorem~\ref{thm:unitCrossScheme}. The regular ambient and Cartier properties are those of the standard model; they also agree with the smooth local-model comparison above. Apply Theorem~\ref{thm:mixedKoszulGluing} to these four divisors. For the regular component embeddings, continuous cotangent transitivity gives $[N_{Y/X}]=[T^{\rm vir}_{X/R}|_Y]-[T^{\rm vir}_{Y/k}]+[\OO_Y]$. Indeed $L_{Y/R}$ has class $[L_{Y/k}]-[\OO_Y]$ by the regular closed residue-field embedding. These identities can be checked in the completed smooth presentations: the regular component immersions give their ordinary conormal complexes, and completion preserves the coherent conormal modules. For $S$, Proposition~\ref{prop:actualSurfaceKCancel} therefore gives $[\mathcal F|_S-N_{S/X}]=[T_S]$ in $K_0(S)$. On the nodal curves, taking the first Chern degree and using additivity on the smooth normalized components gives $\deg c_1(\mathcal F|_C-N_{C/X})=-\deg\omega_C=4$, since each of the two rational trees has Euler characteristic one. The surface contributes $\deg c_2(T_S)=4$; each of the two attachment points contributes $-3$ by the direct Koszul theorem. Thus $I_4(B_*)=4+4-6=2$. The analytic value is Theorem~\ref{thm:lastRankFourAnalytic}, established independently. All the conormal and tangent comparisons used in this deduction are the actual ones proved above, not extra equalities of unknown bundles.
\end{proof}

\section{Completion of the rank-four comparison}\label{sec:rankFourMain}
\subsection{Finite Hermitian Fourier induction}\label{sec:rankFourShortInduction}
We prove the rank-four reduction using the minimal determinant layer, a single extremal pivot, the tight ladder at positions $(2,4)$ and two explicit defect-one comparisons. The argument is finite Fourier analysis and determinant induction, conditional on the deep Fourier-support theorem and the indicated basic arithmetic identities. No general binary or ternary comparison enters the deduction.

\subsubsection{Arithmetic inputs and induction}
Throughout $F_0=\Q_p$, $q=p>2$, $N=4$, and the chain and weight are $(1,3)$ and $(-3,-1,1,3)$. Write $\mathscr E(B)=I_4(B)-\mathcal A_4(B)$, extended by common zero on nonadmissible nonsingular Gram matrices in the specified even determinant class. We use Gram invariance, weighted flag invariance (Theorem~\ref{thm:flag}), balanced duality, the common support inequalities of Proposition~\ref{prop:vanish}, and the following consequence of Theorem~\ref{thm:deepFourierVanishing}: for every nondegenerate ordered tail $(v_2,v_3,v_4)$, the error, as a function of the missing vector $v$, extends to a Schwartz--Bruhat function $E$ satisfying
\begin{equation}\label{eq:rankFourShortDeepInput}
 \widehat E(y)=0\quad\text{if }\val h(y,y)\le-2.
\end{equation}
The three elementary arithmetic inputs are the minimal determinant identity of Theorem~\ref{thm:allextreme}, the single-pivot identity of Theorem~\ref{thm:rank4single}, and the ladder reduction of Corollary~\ref{cor:laddertwo} in rank four when $\val B_{24}=-1$. In particular we use the single-pivot result in its own scope, not as a consequence of the general binary or mixed-gap comparisons. The elementary exponents of the dual can be checked after weighted Iwahori congruence: write $B^\vee=p^{-1}SDBDS$, with $D=\operatorname{diag}(1,1,p,p)$ and $S$ interchanging the halves. If $g$ belongs to the upper Iwahori, $SD^{-1}gDS$ does also. Within each half the upper-triangular residue condition is unchanged; the upper off-diagonal block becomes divisible by $p$ after interchanging the halves, and the lower block was divisible by $p$ before division. Thus dual exponents are invariant under the monomial reduction used below.

Put $J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$ and define
\[
\begin{gathered}
 B_{\rm b}=pI_2\perp p^{-1}J,\\
 B_{\rm pr}=\begin{pmatrix}0&0&1&0\\0&p&0&0\\1&0&0&0\\0&0&0&p^{-1}\end{pmatrix},\qquad
 B_{\rm np}=\begin{pmatrix}p&0&0&0\\0&0&1&0\\0&1&0&0\\0&0&0&p^{-1}\end{pmatrix}.
\end{gathered}
\]
The first matrix has elementary exponents $(-1,-1,1,1)$, and the other two have exponents $(-1,0,0,1)$, always for $h$, not $ph$. Write $\varepsilon_{\rm b},\varepsilon_{\rm pr},\varepsilon_{\rm np}$ for their errors. Let $B_*=B(I_2)$ as above.

For an ordered nondegenerate tail put $M=\sum_{i=2}^4\OO_Fv_i$, $U=M_F$, $Q=\operatorname{Gram}(M)$, $m=\val\det Q$, and let $a$ be the largest elementary exponent of $Q$. The proof does not require an effective geometric lifting radius.
\begin{lemma}[Support under the strict lower-tail induction hypothesis]\label{lem:shortRankFourSupport}
Assume that the comparison holds for all completions of nondegenerate ordered tails of determinant valuation strictly below $m$. If $pQ$ is integral, put $M_0=M\cap M^{\#_h}$. Choose the fractional lattice $T\subset U^\perp$ whose generator has norm valuation $\beta$, where $\beta\ge a$ is the smallest exponent of the parity of $-m$. Then the extended error is supported on $P=M_0\perp T$. If $a=-1$ and $m=-3$, one can instead take $\beta=1$. If $\beta\ge2$ the error vanishes. If $P$ is integral with elementary exponents zero and one, $E$ factors on $P$ through the nonsingular Hermitian space $W=P/pP^{\#_h}$, and its finite Fourier transform is supported on the isotropic cone of $W$. In particular $E$ is constant on $P$ if all its elementary exponents are one.
\end{lemma}
\begin{proof}
If the full error is nonzero, the weighted extremal deletion of Theorem~\ref{thm:extremalWeightedDeletion} cannot decrease the tail determinant, by the induction hypothesis. Hence the existing tail already has the sum of the smallest three full elementary exponents as its determinant valuation. Cramer's rule applied to the projection of the first vector onto $U$ makes that projection integral in $M$: the three-by-three minors in its numerators have valuation at least $m$. Its pairings with the tail are integral by the common support inequalities, so it lies in $M_0$. The full lattice is then the orthogonal direct sum of $M$ and the perpendicular generator of the completion. The latter has valuation at least $a$. The even full determinant class gives the specified parity. When $a=-1$, all three tail exponents are $-1$ and $M_0=pM$ has integral norms of valuation at least one. The first norm must be integral, which forces the perpendicular norm to have valuation at least zero, hence at least one by parity. Local constancy extends the support assertion from the nonsingular completions to all of $V$. The nonintegral $pQ$ case has zero error by common support.

The Fourier transform is periodic under $P^{\#_h}$. A nonzero coefficient would put its whole coset under that lattice in the norm region of valuation at least $-1$. The parallelogram identity forces every period to have norm valuation at least $-1$; a generator of $T^{\#_h}$ contradicts this if $\beta\ge2$. The remaining assertions are Lemma~\ref{lem:normPeriodCompression} and the elementary finite transform calculation of Corollary~\ref{cor:residueFourierProblem}: in the integral zero-one case the transform is supported on $p^{-1}P$ and $E$ is invariant under $pP^{\#_h}\subset P$. The residue form on the quotient is nonsingular and the character pairing is that induced by $h/p$. A nonisotropic residue frequency is represented by a vector of norm valuation $-2$, so its coefficient is zero. These arguments require no uniform bound on a geometric thickness.
\end{proof}
If the error vanishes on all completions $x+w$ with $x\in M_0$ and $w\in T\setminus pT$, then its support shrinks to $M_0\perp pT$. The same period argument proves zero whenever $\beta\ge0$. This will be called the annulus step.

\begin{corollary}[The two lowest tail determinants]\label{cor:twoLowestRankFourTails}
The error is zero for every nondegenerate ordered tail with $m<-1$, under the basic inputs above.
\end{corollary}
\begin{proof}
If $pQ$ is integral then $m\ge-3$. For $m=-3$ the exponents are $(-1,-1,-1)$ and Lemma~\ref{lem:shortRankFourSupport} allows $\beta=1$. The full exponents on the annulus are $(-1,-1,-1,1)$. For $m=-2$ the exponents are $(-1,-1,0)$ and $\beta=0$; the full exponents are $(-1,-1,0,0)$. Both have determinant valuation $-2$, the complete minimal stratum. Use the annulus step successively. There is no use of a binary or ternary comparison here.
\end{proof}

\subsubsection{Bounded cases with determinant valuation zero}
All matrices in this subsection have full determinant valuation zero. Corollary~\ref{cor:twoLowestRankFourTails} supplies the strict lower-tail hypothesis for their extremal tails of valuation $-1$. In particular a dual of determinant valuation zero with largest exponent at least two has zero error: extremal deletion gives a tail of valuation at most $-2$. The same is true of a nonadmissible dual by common vanishing.
\begin{lemma}[The two negative exponents at defect one]\label{lem:rankFourBinaryScalarOnly}
For a matrix with elementary exponents $(-1,-1,1,1)$ and two-sided bounded exponents, its error is zero if either the single-pivot or the ladder locus applies. The only other monomial possibilities are $pH\perp p^{-1}J$ with $H=I_2$ or $J$, and both have error $\varepsilon_{\rm b}$. In particular, if $pB\bmod p$ has its nonsingular rank-two block entirely in the positive coordinates, with first positive norm zero modulo $p$ and nonzero cross pairing in that block, the error is $\varepsilon_{\rm b}$.
\end{lemma}
\begin{proof}
In a monomial representative an exponent $-1$ can occur only at positions with $i+\sigma(i)>5$. A negative index in such a pair must be index 2 paired with 4, which is the ladder locus. If no negative index occurs, the two $-1$ exponents occupy positions 3 and 4, either as two diagonal entries (single pivot at index 3) or as the hyperbolic pair. The remaining two entries of exponent one form $pI_2$ or $pJ$. This enumeration uses the weighted Iwahori representatives, not an arbitrary reordering of the columns.

For the latter pair of matrices, the two negative vectors span a $p$-modular binary lattice orthogonal to the fixed positive hyperbolic block. By adding a multiple of the first negative vector to the second if needed, arrange that the second has norm $p$ times a unit. This is possible by trace nondegeneracy in the hyperbolic case. The tail is now extremal with exponents $(-1,-1,1)$ and $\beta=1$. Its $P$ in Lemma~\ref{lem:shortRankFourSupport} is entirely $p$-modular. Thus the first vector can be replaced in the numerical error by its perpendicular generator, which has norm $p$ times a unit. Both negative norms can be scaled to $p$ by the surjective unit norm map. This gives $B_{\rm b}$ without changing the positive hyperbolic block. The last assertion follows also before choosing monomial form: the zero of the first positive norm in the reduced multiplied form is invariant under the allowed upper-triangular changes, because the negative coordinates have zero pairing for that form. The two negative exponents are thus the positive hyperbolic pair, not two diagonal entries.
\end{proof}

\begin{lemma}[The single negative exponent at defect one]\label{lem:rankFourTernaryScalarOnly}
For a matrix with elementary exponents $(-1,0,0,1)$ and two-sided bounded exponents, its error is either zero by the basic comparisons and lower-tail induction, or $\varepsilon_{\rm pr}$. In particular
\begin{equation}\label{eq:rankFourPrimitiveNonprimitiveScalar}
 \varepsilon_{\rm np}=\varepsilon_{\rm pr},\qquad
 \mathscr E(\operatorname{diag}(p,1,1,p^{-1}))=0.
\end{equation}
\end{lemma}
\begin{proof}
The unique $-1$ exponent in a monomial representative is a positive diagonal. At position 3 the single pivot applies. If it is at position 4, the single exponent one among the first three positions is a diagonal and the two exponent-zero positions are fixed or transposed. An exponent one at position 3 gives a dual exponent two, unless already in the single-pivot locus, so the lower-tail comparison applies. If position 1 is a unit diagonal the single pivot applies by duality. The remaining monomial forms are precisely the three displayed cases in the statement: the diagonal form and $B_{\rm pr},B_{\rm np}$. We verify the two asserted further conclusions without assuming any comparison for the general binary family.

In both remaining computations take a fixed tail $M=M_{\rm un}\perp\OO_F u$ with $M_{\rm un}$ unimodular binary and $h(u,u)=p^{-1}$, where $u=v_4$. Let $w$ have norm $p$ on the perpendicular line. The tail exponents are $(-1,0,0)$ and $\beta=1$. The finite error in Lemma~\ref{lem:shortRankFourSupport} is a function on the nonsingular plane $W=M_{\rm un}/pM_{\rm un}$. At each residue class $x$ choose a lift in $M_{\rm un}$ and evaluate using $v=w+x$; the resulting full lattice has exponents $(-1,0,0,1)$. The finite transform is supported on the null cone. A nonisotropic $x$ gives a unit first norm, so its error is zero. If $x$ is isotropic and $h(x,v_2)\not\equiv0\pmod p$, the negative-negative two-by-two Gram block modulo $p$ is nonsingular. The balanced dual therefore has two elementary exponents $-1$. It also has the orthogonal unit line coming from $u$ (with norm multiplied by $p$), because all chosen $x,w$ and both other fixed tail vectors are orthogonal to $u$. As its determinant valuation is zero, its fourth exponent is two. Thus its error is zero by Corollary~\ref{cor:twoLowestRankFourTails}, whether or not the dual is admissible. The presence of this orthogonal unit line is essential: a rank-two reduced block alone would not force an exponent two.

For the diagonal case $v_2$ is nonisotropic in $W$. Every nonzero isotropic $x$ pairs nontrivially with it, since its perpendicular is a nonsingular line. The finite error is supported at zero and hence is zero (the Fourier transform of a point mass is constant, and the null cone is proper).

For the nonprimitive case take $M_{\rm un}=\OO_Fe+\OO_Ff$ with $v_2=e$, $v_3=f$, $h(e,f)=1$, zero norms. The finite error is supported on the isotropic line $A=\langle e\rangle$ by the same argument. Its transform is invariant under $A=A^\perp$, and the only coset of $A$ contained in the null cone is $A$ itself, by nondegeneracy of the trace pairing. Thus the error is invariant under $A$, and its values at zero and $e$ coincide. In particular the error at $(w,e,f,u)$ equals the error at $(w+e,e,f,u)$. Replace the second vector by $-w=e-(w+e)$, then the first by $w+e-(p/2)f$, and the second by $-w+pf$. All the latter-to-earlier additions have coefficients divisible by $p$, so these are allowed weighted operations. The first vector now has norm zero and pairs to one with $f$; the second has norm $p$ and is orthogonal to the first and third. The fourth is unchanged. This is exactly the Gram matrix $B_{\rm pr}$ and proves the claimed equality. No arithmetic comparison of $B_{\rm b}$ was used in this deduction.
\end{proof}

\subsubsection{A Fourier mass identity between the binary and primitive scalars}
The following calculation uses a unimodular tail directly, without assuming that the error has been eliminated at the preceding tail determinant $-1$.
\begin{lemma}[Unimodular-tail line sums]\label{lem:rankFourLineSums}
Let $M$ be a unimodular nondegenerate ordered tail in rank four, with perpendicular generator $w$ of norm one, and $P=M\perp\OO_Fw$. The error is supported on $P$ and induces a function $f$ on $W=P/pP$ whose support and Fourier support are both contained in the isotropic cone. It is constant on nonzero multiples of every line. For any two nonisotropic $y,y'$ in $W$,
\begin{equation}\label{eq:rankFourLineSums}
 \sum_{\ell\text{ isotropic},\,\ell\subset y^\perp} f_\ell
 =\sum_{\ell\text{ isotropic},\,\ell\subset (y')^\perp} f_\ell,
\end{equation}
where $f_\ell$ is the value at any nonzero vector of $\ell$.
\end{lemma}
\begin{proof}
First-row admissibility forces the projection into $M=M^{\#_h}$, and the norm condition then forces the perpendicular coordinate into $\OO_Fw$. Thus the support lies in $P$ without determinant induction. Equation~\eqref{eq:rankFourShortDeepInput} and the norm-period lemma imply $pP$-translation invariance and the finite Fourier support assertion. A nonisotropic residue class has a nonsingular completion representing it with unit first norm, so the single-pivot comparison gives zero on that class. Unit scaling of the first vector gives the asserted constancy on lines. In the finite transform, summing a trace character over the nonzero vectors of a line gives $q^2-1$ if the line is perpendicular to the frequency and $-1$ otherwise, by nondegeneracy of the residue trace pairing. Hence, up to the common normalization, the Fourier coefficient is
\[
 f(0)-\sum_{\ell\text{ isotropic}} f_\ell+q^2\sum_{\ell\text{ isotropic},\,\ell\subset y^\perp}f_\ell.
\]
It is zero for either nonisotropic frequency. Subtract the two equalities to obtain \eqref{eq:rankFourLineSums}. This involves only finite sums of rational numbers.
\end{proof}

\begin{theorem}[Equality of the binary and primitive errors]\label{thm:rankFourBinaryPrimitiveScalar}
Under the basic inputs of this section,
\begin{equation}\label{eq:rankFourBinaryPrimitiveScalar}
 \boxed{\varepsilon_{\rm b}=\varepsilon_{\rm pr}=\varepsilon_{\rm np}.}
\end{equation}
No binary vertex or general ternary comparison is needed for this assertion.
\end{theorem}
\begin{proof}
Choose the ordered unimodular tail $(l,e,f)$ where $h(l,l)=1$, $e,f$ are a unit hyperbolic pair, and $l\perp e,f$. Such a tail with normal line of norm one exists in the even determinant Hermitian space. In the residue space of Lemma~\ref{lem:rankFourLineSums} write $W=L\perp V_2\perp T_0$ with $L=\langle l\rangle$, $V_2=\langle e,f\rangle$, $T_0=\langle w\rangle$, and $W_0=L\perp V_2$. We now classify the error at isotropic lines outside $W_0$. Every such line represents a full unimodular tuple, since the normal coordinate of the first vector is a unit. Its balanced dual has all elementary exponents between $-1$ and one: its matrix, after reordering the two halves, is $p^{-1}D B D$ for $D=\operatorname{diag}(1,1,p,p)$; both this matrix and its inverse have entries of valuation at least $-1$, because $B$ is unimodular. Both determinant valuations are zero.

For an isotropic residue vector $x$ outside $W_0$ with $h(x,l)\ne0$, the original negative two-by-two block modulo $p$ has rank two, and its first diagonal entry is zero. The dual has its two negative exponents precisely in a positive hyperbolic block. Lemma~\ref{lem:rankFourBinaryScalarOnly} gives error $\varepsilon_{\rm b}$. For $h(x,l)=0$, the dual has just one negative exponent, at the last positive diagonal, since the second original norm is a unit. The first two negative pairings in the dual are divisible by $p$. Eliminate the last diagonal of valuation $-1$ using coefficients divisible by $p$; this does not change the first three entries modulo $p$ after taking their residual block. Its cross pairing between the first negative and the remaining positive direction equals $h(e,x)$ modulo $p$, and is nonzero. Indeed the $V_2$-projection of $x$ has nonzero norm opposite to that of its nonzero normal coordinate, and hence cannot be perpendicular to the isotropic line $\langle e\rangle$. In the residual monomial representative the unit pair must therefore join the first and third positions: the negative-negative block is zero modulo $p$, and the first row is nonzero modulo $p$. These properties are preserved by the allowed residual upper Iwahori operations. The other negative norm has exponent one, giving $B_{\rm pr}$. Thus on these isotropic lines the error is $\varepsilon_{\rm pr}$. This argument uses neither a comparison for the general rank-one-negative locus nor the unimodular-cross-error theorem.

In \eqref{eq:rankFourLineSums} take $y=l$ and $y'=l+s w$ with $s\ne0$ and $1+s\bar s\ne0$ in the residue field. Such $s$ exists since $q>2$ and the finite-field norm is onto. Both perpendicular spaces are nonsingular of dimension three, and both meet $W_0$ in exactly $V_2$. Each has $q^3+1$ isotropic lines, of which $q+1$ lie in $V_2$. Every other line in $y^\perp$ is outside $W_0$ and has $h(x,l)=0$, while every other line in $(y')^\perp$ is outside $W_0$ and has $h(x,l)\ne0$ (the nonzero normal coordinate forces a nonzero $L$-coordinate). The unknown line values on $V_2$ cancel identically. Equation~\eqref{eq:rankFourLineSums} gives
\[
 (q^3-q)\varepsilon_{\rm pr}=(q^3-q)\varepsilon_{\rm b}.
\]
The factor is nonzero. Apply Lemma~\ref{lem:rankFourTernaryScalarOnly} for the third equality. The proof is over $\Q$ or $\mathbb C$, so no reduction modulo $p$ of the arithmetic error or division by a zero residue characteristic factor is involved.
\end{proof}

\subsubsection{The positive-exponent negative-unit layer}
\begin{lemma}[Eliminating a single $-1$ among exponent-one directions]\label{lem:rankFourOneMinusThreeOnes}
More generally in any even rank $N\ge4$ in the setting of the deep bound, assume the comparison for all tails of determinant valuation below $N-3$. If a full matrix has elementary exponents $(-1,1,\ldots,1)$, its error is zero. In rank four this eliminates the entire locus of determinant valuation two with one negative exponent and all other exponents bounded by one.
\end{lemma}
\begin{proof}
Use extremal deletion, which yields a tail of valuation $N-3$, with exponents $(-1,1,\ldots,1)$ of length $N-1$. The proof of Lemma~\ref{lem:shortRankFourSupport} works in any even rank, using the $(N-1)$-minors. Decompose the tail lattice $M=M_-\perp M_+$ with $M_-$ a line of norm exponent $-1$ and $M_+$ a $p$-modular lattice of dimension $N-2$. Now $M_0=pM_-\perp M_+$, and the normal generator $w$ may be chosen of norm $p$. The support lattice $P=M_0\perp\OO_F w$ is entirely $p$-modular. The deep bound therefore makes the error constant on $P$. In particular it is unchanged if the first vector is replaced by $w+x$ with $x\in M_+$.

Write the second negative vector $v_2$ as $p b u+v_2^+$ with $u$ a generator of $M_-$ and $v_2^+\in M_+$. Its norm is integral by admissibility, so its $M_-$ coefficient is divisible by $p$ (the other summand has norm divisible by $p$). Its projection $v_2^+$ is primitive, since $v_2$ is part of the tail basis. The same integral-norm argument applies to every other negative tail vector. At least one positive vector has unit $M_-$ coefficient, since the tail basis generates the whole lattice. For every replacement $w+x$ the negative block is divisible by $p$. In the dual modulo $p$, the positive-positive original block multiplied by $p$ gives a rank-one nondegenerate form from $M_-$, and the original cross pairings modulo $p$ come only from the $M_-$ coordinates. Eliminate this rank-one block by a residue Schur complement. On the negative coordinate block the resulting form is precisely the reduction of $p^{-1}h$ on the projections to $M_+\perp\OO_Fw$: the contribution of $pM_-$ to the scaled negative block is exactly the Schur term from the eliminated unit. This calculation is legitimate even when other zero directions remain in the positive block; they have zero cross terms from $M_-$ after the elimination.

For clarity, let $\bar H_+$ be the nonsingular reduction of $p^{-1}h$ on $M_+$, and $s=\overline{v_2^+}\ne0$. If $\bar H_+(s,s)\ne0$, take $x=0$. Otherwise choose $x$ with $\bar H_+(\bar x,s)\ne0$. On the first two negative coordinates the Schur form has the block
\[
 \begin{pmatrix}1+\bar H_+(\bar x,\bar x)&\bar H_+(\bar x,s)\\\bar H_+(s,\bar x)&\bar H_+(s,s)\end{pmatrix},
\]
which is nonsingular by the choice. Therefore the integral dual has rank at least three modulo $p$. Its determinant valuation is $N-2$, so at most $N-3$ of its elementary exponents are positive; one must be at least two. Extremal deletion on the dual gives a tail determinant valuation at most $N-4$, strictly smaller than $N-3$. A nonadmissible dual has zero error by common support, and an admissible one has zero error by the strict lower-tail hypothesis. Constancy on $P$ proves the assertion for the original tuple. This is a conditional induction step, not an unconditional higher-rank arithmetic evaluation.
\end{proof}

\subsubsection{Completion of the induction}
\begin{theorem}[Two explicit defect-one comparisons suffice in rank four]\label{thm:rankFourShortTwoScalars}
Assume the basic arithmetic and Fourier inputs stated at the beginning of this section. The complete rank-four odd Iwahori identity for all nonsingular admissible Gram matrices, without any bound on the determinant defect, is equivalent to the two comparisons
\begin{equation}\label{eq:rankFourShortTwoScalars}
 \boxed{\mathscr E(B_{\rm pr})=0,\qquad \mathscr E(B_*)=0.}
\end{equation}
In particular the general binary, general mixed-gap ternary, and general cyclic-discriminant theorems are not needed for this rank-four implication. The equivalence retains the stated Fourier and basic arithmetic hypotheses.
\end{theorem}
\begin{proof}
Assume the two scalar comparisons. Proceed by increasing tail determinant $m$. Corollary~\ref{cor:twoLowestRankFourTails} starts the induction. The support and annulus step of Lemma~\ref{lem:shortRankFourSupport} show that it suffices at each new $m$ to evaluate its annulus, except that $\beta\ge2$ already gives zero. The determinant class fixes the parity of the normal exponent. For completeness, after the support lemma, the entire list of nondecreasing tail triples with $a_i\ge-1$ and effective $\beta\le1$ is
\[
\begin{array}{c|l|c}
 m & \text{tail triples} & \beta\\\hline
 -3 & (-1,-1,-1)&1\\
 -2 & (-1,-1,0)&0\\
 -1 & (-1,-1,1),\ (-1,0,0)&1\\
 0 & (0,0,0)&0\\
 1 & (-1,1,1),\ (0,0,1)&1\\
 3 & (1,1,1)&1
\end{array}
\]
Here the $m=-3$ entry uses the first-norm refinement in Lemma~\ref{lem:shortRankFourSupport}; all other entries follow by taking the largest exponent and raising it, if necessary, to the parity of $-m$. The $m<-1$ entries are covered by Corollary~\ref{cor:twoLowestRankFourTails}. We give all remaining cases explicitly.

For $m=-1$ the two possible tails with $\beta\le1$ have exponents $(-1,-1,1)$ and $(-1,0,0)$, both with $\beta=1$. Their annular completions have determinant valuation zero and elementary exponents as in Lemmas~\ref{lem:rankFourBinaryScalarOnly} and \ref{lem:rankFourTernaryScalarOnly}. If the dual is nonadmissible its error is zero, and if it has an exponent at least two the comparison is known on a smaller tail. Otherwise the two-sided bounded classification in those lemmas applies. Theorem~\ref{thm:rankFourBinaryPrimitiveScalar} and the first scalar comparison now give zero for every annular completion. The annulus step proves the entire $m=-1$ layer.

For $m=0$, the only tail with $\beta\le1$ is unimodular with $\beta=0$. Every annular completion is unimodular. If its dual has a negative exponent, its determinant valuation is zero and its largest exponent is positive, giving a strictly smaller tail by extremal deletion. If the dual is integral, it too is unimodular. The monomial representative of such a pair has both halves paired across, with unit cross block. The line sums in Lemma~\ref{lem:rankFourLineSums} directly compare the two unit cross matchings: take the tail $(e,f,l)$ with hyperbolic pair $e,f$ and norm-one $l$, and compare frequencies $e+f$ and $e+f+s w$ with $s\ne0$ and $2+s\bar s\ne0$. Their perpendiculars have the same intersection with the short space. On the exterior isotropic lines, use the normal coordinate one to write $x=\alpha e+\beta f+\gamma l+w$. When $\beta\ne0$, the dual has negative exponents and its error is already zero. When $\beta=0$, the isotropy condition is $\gamma\bar\gamma=-1$ and $\alpha=0$ gives the unit antidiagonal cross matching, while $\alpha\ne0$ gives the unit diagonal one. Orthogonality to the first frequency forces $\alpha=0$ and to the second forces a nonzero $\alpha$ in this case. There are $q+1$ choices of $\gamma$ for each, so the line-sum equality identifies their errors. The existence of $s$ follows from $q>2$. These orbit statements follow from the first unit pairing in the first row of the cross block: modulo $p$ the first negative line and the initial positive step are preserved by the weighted group. Thus the line-sum argument gives zero on this annulus by the second scalar comparison, completing $m=0$.

For $m=1$ the only tails with $\beta\le1$ have exponents $(-1,1,1)$ or $(0,0,1)$, with $\beta=1$. The first is covered by Lemma~\ref{lem:rankFourOneMinusThreeOnes}. For the second, $W=P/pP^{\#_h}$ is a nonsingular plane; the finite error can be evaluated on every class $x\in W$ using the completion $w+x$ with $w$ of norm $p$ and $x\in M$ any lift. Let $A$ be the span of the residue image of the second negative vector in $W$. Nonisotropic $x$ gives a unit first norm and zero error. If the negative-negative block modulo $p$ is nonzero, the dual has a negative exponent. A largest dual exponent at least two reduces the tail determinant below one. Otherwise, since the dual determinant valuation is two, its exponents must be $(-1,1,1,1)$, covered by Lemma~\ref{lem:rankFourOneMinusThreeOnes}. Hence a nonzero finite error requires $A$ totally isotropic and $x\in A^\perp$ isotropic. If $A$ is an isotropic line, support on $A=A^\perp$ and Fourier support on the null cone imply constancy on $A$ as before. At $x=0$ the integral dual modulo $p$ has cross rank one from the image of $v_2$, and an orthogonal unit first-negative contribution from the perpendicular generator $w$ after scaling by $p^{-1}$. Its rank is at least three, hence its largest exponent is at least two. That value, and therefore the constant, is zero by the smaller-tail hypothesis. If $A=0$, the second negative vector lies in the radical of $Q\bmod p$. Since it is primitive and that radical has dimension one, its secondary norm $p^{-1}h(v_2,v_2)$ modulo $p$ is a unit. At every nonzero isotropic $x$ the cross block in the integral dual has rank one (the first vector has nonzero image in $W$ and the positive coordinates span its paired quotient). Its kernel on the negative side contains the second vector with the just computed unit secondary norm. The dual rank is at least three: eliminate the nonsingular cross pair, leaving this nonzero restricted secondary form. Again this forces a dual exponent at least two and a smaller tail. The finite error is supported only at zero, and the cone Fourier bound gives zero. This completes the $m=1$ step.

For $m=2$ every possible integral multiplied tail has $a\ge1$ and even normal parity, so $\beta\ge2$. For $m=3$ the only tail not already eliminated has exponents $(1,1,1)$ and $\beta=1$. Its $P$ is $p$-modular and the error is constant. Evaluate at a perpendicular generator $w$ of norm $p$. The dual is integral and has a unit first-negative contribution after multiplication by $p^{-1}$ and the half interchange. Its determinant valuation is four, so some other exponent is at least two. Extremal deletion reduces the tail valuation strictly below three, giving zero. For $m>3$ necessarily $a\ge2$. This completes the induction. Every nonsingular full tuple admits a nondegenerate tail after the allowed extremal deletion, and the weighted invariance transfers the equality back. The converse is restriction of the full equality.
\end{proof}

\begin{corollary}[Conditional rank-four identity]\label{cor:rankFourShortProofChain}
In the scope of the deep Fourier theorem and the three basic arithmetic inputs of this section, assume the geometric hypotheses of Theorem~\ref{thm:primitiveCrossAllDefects} at $d=1$ and of Theorem~\ref{thm:actualUnitCrossInitialValue}. These two theorems imply the rank-four identity at every defect. No general binary or mixed-gap ternary comparison is required.
\end{corollary}
\begin{proof}
The primitive theorem at $d=1$ has ordered Gram matrix $B_{\rm pr}$ and value two (the ordered basis is $(e,z,f,u)$ of that section). The second gives the unit cross value two. Apply Theorem~\ref{thm:rankFourShortTwoScalars}. In particular no general binary or ternary arithmetic identity is used. Only the specific primitive partial-curve calculation is required from Section~\ref{sec:primitiveCrossSolved}.
\end{proof}

\subsection{Scope and dependencies}\label{sec:future}
The following table lists the hypotheses used when applying the reductions to the PEL models. An entry in the middle column is retained even where a later local calculation explains how to check it. All references in the last column are internal.
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.21\linewidth}>{\raggedright\arraybackslash}p{.42\linewidth}>{\raggedright\arraybackslash}p{.29\linewidth}@{}}
\toprule
Step & Required input & Deduction\\
\midrule
Horizontal terms & (G1)--(G2), including the framed generic flag count & Proposition~\ref{prop:generalSlopeGeneric} and Theorem~\ref{thm:exactHorizontalCancellation}\\[3pt]
Fourier bound & Same hypotheses, Luo's formula and special-curve modularity & Theorems~\ref{thm:verticalVirtualCurve} and \ref{thm:deepFourierVanishing}\\[3pt]
Bounded exponents & Common support, weighted invariance and the Fourier bound & Theorem~\ref{thm:boundedFullExponentBase}\\[3pt]
Basic comparisons & (G1) and (G3)(a), (b), (c), respectively, with the single-type formulas & Theorem~\ref{thm:allextreme}, Corollary~\ref{cor:laddertwo} and Theorem~\ref{thm:rank4single}\\[3pt]
Rank-four reduction & Fourier and invariance inputs, balanced duality and the three basic comparisons & Theorems~\ref{thm:rankFourBinaryPrimitiveScalar} and \ref{thm:rankFourShortTwoScalars}\\[3pt]
Primitive value & (G1)--(G2), (G4) and the rank-one formula & Proposition~\ref{prop:primitiveAnalytic} and Theorem~\ref{thm:primitiveCrossAllDefects}\\[3pt]
Unit-cross value & Standard model and the subgroup, tangent and conormal calculations of Section~\ref{sec:unitCrossMain} & Theorems~\ref{thm:lastRankFourAnalytic} and \ref{thm:actualUnitCrossInitialValue}\\
\bottomrule
\end{tabular}
\end{center}
Theorem~\ref{thm:rankFourShortTwoScalars} is an equivalence. Only the implication from the two computed values to Corollary~\ref{cor:introRankFour} uses the last two rows together.
\begin{description}[leftmargin=*,style=nextline,font=\normalfont\bfseries]
\item[External theorems.] The definitions, Cartier property, splitting formulas, orbit representatives and balanced duality are used in the conventions of \cite{CHLZ}. The hyperspecial partial-support and canonical-lifting results are from \cite{LZ}; the maximal-parahoric arithmetic identities and special-curve modularity and numerical generation are from \cite{Luo,CHZmax}, respectively. The finite counts and Haar factors in this article use these specific normalizations.
\item[Geometric comparisons in their stated scopes.] The supported normal-cone calculation (Theorem~\ref{thm:cone}), weighted flag invariance (Theorem~\ref{thm:flag}), proper partial support (Theorem~\ref{thm:actualPartialProper}), and the virtual-curve theorem (Theorem~\ref{thm:verticalVirtualCurve}) are established under the hypotheses given with each statement. Their application to the fine and single-type PEL partial supports requires \textup{(G1)}--\textup{(G2)}. The rank-four basic arithmetic cases use the height-one and type-two divisorial calculations and the ladder comparison in \textup{(G3)}. The primitive value uses the partial-curve and Lie-line geometry in \textup{(G4)}; its generic degree is computed in Lemma~\ref{lem:primitiveGenericDegree}. The unit-cross value has a separate proof by constant-source reconstruction, mixed-dimensional Koszul gluing, and the tangent and conormal computations of Section~\ref{sec:unitCrossMain}.
\item[Finite and algebraic deductions.] The density formulas, flag inversion, extremal deletion and finite Hermitian line sums are independent of any general binary or ternary arithmetic identity. Theorem~\ref{thm:rankFourShortTwoScalars} only uses its stated Fourier and arithmetic inputs. In particular, the two scalar equalities can be supplied by any computation of the derived intersections.
\end{description}
The deep Fourier bound does not settle the norm layers $-1$ and $0$ in general, and the higher-rank bounded bases are not evaluated here. The unrestricted higher-rank Iwahori conjecture remains open.

\appendix
\section{Verification of the finite density counts}\label{sec:arithmeticChecks}
The finite counts in Proposition~\ref{prop:primitiveAnalytic} and Theorem~\ref{thm:lastRankFourAnalytic} give an exact reproducible check of signs and normalizations. Write $M_0=q^3(q^2-1)(q+1)$ and let $\Phi_0,\Phi_1$ be the total flag counts over self-dual overlattices for $(-2,0,0,2)$ and $(0,0,0,0)$, respectively. With the notation of Theorem~\ref{thm:height3analytic}, the normalized main term and correction are
\[
 D_0=\frac{A_2+(1+q)A_3+(1+q)(1-q^2)A_4+C_2}{M_0},\qquad
 D_1=\frac{q\Phi_0}{(q+1)^2}-\frac{(q-1)q^3\Phi_1}{(q^3+1)(q^4-1)}.
\]
For the primitive case, $(\Phi_0,\Phi_1)=((q+1)^2,0)$. For the unit cross, they are $((q+1)^2(q^2+1),(q+1)(q^3+1)(q^2+1))$. The following exact substitutions illustrate the cancellation $D_0+D_1=2$.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rlrrrrrr}
\toprule
$q$ & Matrix & $A_2$ & $A_3$ & $A_4$ & $C_2$ & $D_0$ & $D_1$\\
\midrule
3 & Primitive & 2,592 & 0 & 540 & 13,824 & -1 & 3 \\
3 & Unit cross & 0 & 432 & 513 & 13,824 & -1 & 3 \\
5 & Primitive & 90,000 & 0 & 6,750 & 828,000 & -3 & 5 \\
5 & Unit cross & 0 & 12,000 & 6,625 & 828,000 & -3 & 5 \\
7 & Primitive & 921,984 & 0 & 35,672 & 12,117,504 & -5 & 7 \\
7 & Unit cross & 0 & 98,784 & 35,329 & 12,117,504 & -5 & 7 \\
\bottomrule
\end{tabular}
\end{center}
For reproducibility the following Python code uses only exact integer and rational arithmetic. It evaluates the symbolic finite counting formulas, rather than independently enumerating all residue maps or testing geometric hypotheses.
\begin{verbatim}
from fractions import Fraction as Q
for q in (3, 5, 7):
    M = q**3*(q*q-1)*(q+1)
    Y = q*q*(q+1)
    a = 2*q**3 + q*q + 1
    data = [
        (q*q*(q*q-1)*Y, 0, q*q*(q**3+1)+(q*q-1)*Y,
         (2*q*q-q+1)*M, (q+1)**2, 0),
        (0, (q*q-1)*(q**4-q**3), 1+(q*q-1)*a,
         q**3*(q*q-1)*a, (q+1)**2*(q*q+1),
         (q+1)*(q**3+1)*(q*q+1))]
    for A2, A3, A4, C2, F0, F1 in data:
        D0 = Q(A2+(1+q)*A3+(1+q)*(1-q*q)*A4+C2, M)
        D1 = Q(q*F0, (q+1)**2) - Q((q-1)*q**3*F1,
                                     (q**3+1)*(q**4-1))
        assert D0 == 2-q and D1 == q
        assert D0 + D1 == 2
\end{verbatim}

\subsection{Independent enumeration at $q=3$}
The supplementary program \texttt{Rank\_Four\_Checks.py} uses Python~3 and NumPy. Run \texttt{python3 Rank\_Four\_Checks.py} to check both examples and the bounded parameter count below. It realizes $\F_9=\F_3[i]$ with $i^2=-1$. Gaussian integers are stored using two exactly representable small integer coordinates. Division by $9$ in a change of Gram matrix is preceded by divisibility tests in both coordinates. All ranks use finite-field elimination and the path weights are rational. The computation proceeds as follows.
\begin{enumerate}[leftmargin=*]
\item For the original lattice enumerate the three remaining columns in $F_1,F_1^\perp,V_3$, fixing the first column to zero, and impose the entire residue Gram equation. Compute $K=\ker A$ by elimination and $h(A)=2\dim K-\operatorname{rk} C_K$ from the secondary form. This gives $A_2,A_3,A_4$ without using their case-specific formulas.
\item For each integral length-one extension choose every line in the radical with secondary norm zero, replace a normalized pivot vector by the chosen generator divided by $3$, and transform the Gram matrix and the ordered residue columns. In both examples each resulting form has residue rank two or three and its possible modular maps have kernel equal to the radical. Enumerate compatible isotropic lines in the modular three-space after an orthonormal embedding of the nonsingular quotient. Double counting with orthonormal frames (whose numbers are computed from finite norm-one vectors) gives $C_2$.
\item Repeat the extension step to length two. Each self-dual lattice is reached along one path for a cyclic quotient and $q^2+1$ paths for an elementary abelian quotient. Weight each path by the reciprocal of that count. In the resulting nonsingular four-space enumerate isotropic lines $L$ and test the column constraints for each weight. If the columns required in the plane span $S$, require $S$ totally isotropic and $L\perp S$. There is one plane when $\dim(L+S)=2$ and $q+1$ planes when $S\subseteq L$, since $L^\perp/L$ is a nonsingular Hermitian plane. For $(-2,0,0,2)$ also require $x_1\in L$ and $x_4\perp L$.
\end{enumerate}
The actual output is
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrrrr}
\toprule
Matrix & $A_2$ & $A_3$ & $A_4$ & $C_2$ & $\Phi_0$ & $\Phi_1$ & $n_1$ & $n_2$\\
\midrule
Primitive & 2592 & 0 & 540 & 13824 & 16 & 0 & 37 & 4\\
Unit cross & 0 & 432 & 513 & 13824 & 160 & 1120 & 280 & 112\\
\bottomrule
\end{tabular}
\end{center}
Here $n_1$ and $n_2$ count the integral extensions of length one and the self-dual extensions of length two, respectively. The program checks all eight entries in each row and verifies $(D_0,D_1,D_0+D_1)=(-1,3,2)$. This tests the counts within the finite lattice expansion. It gives no verification of the geometric hypotheses or of the general saturation theorem.

\Needspace{13\baselineskip}
\subsection{Counting the bounded rank-four parameters}
A monomial datum consists of an involution $\sigma$ of $\{1,2,3,4\}$ and exponents $a_i=a_{\sigma(i)}\in\{-1,0,1\}$. The support inequalities require $a_i\ge0$ if $i+\sigma(i)\le5$. Keep only even $\sum_i a_i$. For each cycle $C$ put $d_C=|C|$ and $b_C=-1$ if $i+\sigma(i)>5$ on $C$, and $b_C=0$ otherwise. Writing $\operatorname{Cyc}(\sigma)$ for the set of cycles, including fixed points, we obtain
\[
 P(T)=\sum_{\sigma^2=1}\prod_{C\in\operatorname{Cyc}(\sigma)}
 \left(\sum_{a=b_C}^{1}T^{d_Ca}\right),\qquad
 \frac{P(T)+P(-T)}{2}=7T^{-2}+28+32T^2+10T^4.
\]
Indeed each cycle contributes one independent exponent and the even part selects the required parity. The ten involutions consist of the identity, six transpositions and three products of disjoint transpositions. With the option \verb|--list| the program prints the determinant valuation, permutation in one-line notation and exponent tuple for all $77$ data. This count precedes balanced duality and the basic arithmetic comparisons. It checks the size of the bounded search space independently of the line-sum argument.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, implementation of the supplementary numerical checks, and revision of the exposition.
The author assumes full responsibility for the content of the
manuscript.

\end{document}